\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[letterpaper,top=0.95in,bottom=0.98in,left=1in,right=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor,url}
\usepackage{enumitem}
\setlist{topsep=5pt plus 1pt minus 2pt,itemsep=3pt plus 1pt minus 1pt,parsep=0pt}
\definecolor{link}{HTML}{006064}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksopen=true]{hyperref}
\hypersetup{
  pdftitle={Nearly Settling the Approximation Complexity of Communication Complexity},
  pdfauthor={Serge Gaspers, Tao Zixu He, and Simon Mackenzie},
  pdfsubject={Protocol construction and hardness of approximation from an explicit truth table}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\NN}{\mathbb{N}}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\PP}{\mathsf{P}}
\newcommand{\NP}{\mathsf{NP}}

\newcommand{\QP}{\mathsf{QP}}

\newcommand{\BPQP}{\mathsf{BPQP}}

\newcommand{\YES}{\text{\normalfont\scshape yes}}
\newcommand{\NO}{\text{\normalfont\scshape no}}
\newcommand{\indic}[1]{\mathbf{1}[#1]}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\wt}[1]{\widetilde{#1}}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\aff}{aff}
\DeclareMathOperator{\DT}{DT}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\polylog}{polylog}
\newcommand{\op}{\mathrm{op}}

\title{\vspace{-2.5em}\bfseries Nearly Settling the Approximation Complexity\\of Communication Complexity}
\author{%
  Serge Gaspers\thanks{University of New South Wales} \and
  Tao Zixu He\thanks{University of Massachusetts Amherst} \and
  Simon Mackenzie\footnotemark[1]
}
\date{January 3, 2027\vspace{-1.2em}}

\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\maketitle

\begin{abstract}
Given the communication matrix of a total Boolean function $f$, can
we efficiently compute a quantity polynomially equivalent to its
deterministic communication complexity $D(f)$? The Log-Rank Conjecture
of Lov\'asz and Saks (1988) would give such a characterization via
the logarithm of the matrix's real rank.

We establish this consequence unconditionally. For a matrix with
$T$ entries, our deterministic algorithm constructs a protocol of
depth $O(D(f)^3)$ in $O(T)$ word operations. To our knowledge, this
is the first polynomial-time algorithm that constructs protocols of
depth polynomial in $D(f)$ for all total Boolean functions.

Conversely, suppose a deterministic polynomial-time algorithm returns
a number $A$ satisfying $D(f)\le A\le O(D(f)^{2-\varepsilon})$ for some
fixed $\varepsilon>0$ and every nonconstant $f$. Then $\NP\subseteq\QP$,
where $\QP$ denotes deterministic quasipolynomial time. Unless this
inclusion holds, the infimum of achievable exponents lies in $[2,3]$,
even for numerical estimates.

Previous work established $\NP$-hardness for every fixed additive
error. We extend this to every constant factor. For each fixed
$0<\delta<1$, it is $\NP$-hard to distinguish $2^L\times2^L$ matrices
with $D(f)\le\delta L$ from those with $D(f)=L+1$, the maximum possible
depth.
\end{abstract}
\vspace{-0.5em}
\begin{quotation}
\small\noindent\textbf{Use of AI.}\enspace
Astra~6.3 developed the proofs of the two hardness reductions, the
cubic-depth protocol construction and the limit on polynomial-time
reductions. Gemini Carbon contributed the analysis in
Section~\ref{sec:barriers} and drafted the manuscript and bibliography
under human direction. Astra~6.3 then rewrote that draft. OpenAI Codex
helped revise the exposition, simplify and correct proofs, check
references and formalize the results in Lean~4.

\smallskip\noindent\textbf{Formal verification.}\enspace
The \href{https://github.com/SimonWMackenzie/approximating-communication-complexity-lean/tree/1ae170e54aeaca206c014e714f4ca4440016f0f7}{Lean~4 proofs on GitHub} cover the
constructions, operation counts and implications for $3$-SAT in
Theorems~\ref{thm:intro-algo}--\ref{thm:intro-growing},
Corollary~\ref{cor:intro-char} and Proposition~\ref{thm:intro-barriers}.
The \href{https://github.com/SimonWMackenzie/approximating-communication-complexity-lean/blob/1ae170e54aeaca206c014e714f4ca4440016f0f7/SCOPE.md}{verification guide} lists the cost
models, external theorems and simulation assumptions. We use the
$\NP$-completeness of $3$-SAT to draw the complexity-class conclusions.
\end{quotation}

\newpage
\tableofcontents
\newpage

\section{Introduction}\label{sec:intro}

Alice knows $x$, Bob knows $y$, and both know a total Boolean function
$f$. How many bits must they exchange to compute $f(x,y)$? In the standard
model, the transcript determines who speaks next or, when
the protocol ends, what the answer is. Each bit depends only on the
transcript and the speaker's input. The \emph{depth} of a protocol
is its worst-case cost in bits. Let $D(f)$ be the minimum depth.

In 1979, Yao~\cite{yao79} asked how hard it is to compute communication
complexity from a truth table when the players alternate. Here, given
the full $m\times n$ communication matrix $M(x,y)=f(x,y)$, we ask how
closely we can approximate $D(M)=D(f)$ in time polynomial in $T=mn$.

Consider the real rank $r$ of $M$. Each complete transcript defines a
\emph{monochromatic rectangle}, a product of a row set and a column
set on which $M$ is constant. An optimal protocol partitions the
ones into at most $2^{D(M)}$ such rectangles. Their rank-one indicator
matrices sum to $M$, so $r\le2^{D(M)}$~\cite{ms82}. For $r\ge2$ the
Log-Rank Conjecture of Lov\'asz and Saks~\cite{ls88,ls93} asks whether
$D(M)\le O((\log r)^C)$ for some universal $C$. For $r\le1$ the ones
form at most one rectangle and two bits suffice.

We can compute $r$ by Gaussian elimination. Thus the conjecture
would give an efficiently computable estimate polynomially equivalent
to $D(M)$~\cite[p.~22:7]{ilo20}. We obtain such an estimate
unconditionally by constructing a protocol. The Log-Rank Conjecture
itself remains open. For partial functions, where some entries may be
unspecified, Ilango, Loff, and Oliveira~\cite{ilo20} rule out any such
estimate unless $\PP=\NP$.

How small an exponent $\alpha$ can a deterministic polynomial-time
algorithm achieve in a \emph{one-sided} estimate
\[
                         D(M)\le A(M)\le O(D(M)^\alpha)?
\]
The depth of our protocol gives $\alpha=3$. Even a numerical estimate
with $\alpha<2$ would put $\NP$ in deterministic quasipolynomial time
($\QP$). Thus the infimum $\alpha^*$ of achievable exponents lies in
$[2,3]$ unless $\NP\subseteq\QP$.

A simple benchmark is the \emph{index protocol}. The player with the
shorter index sends it and the other replies with the answer, at a
total cost of $1+\ceil{\log\min(m,n)}$ bits. Hence deciding $D(M)\le s$
is in $\NP$. Below this bound a depth-$s$ tree has at most $2^s$ leaves
and can be checked on the full table in polynomial time.
Hirahara, Ilango, and Loff~\cite{hil25} and Gaspers, He, and
Mackenzie~\cite{ghm26} independently proved $\NP$-completeness.
Their preprints appeared on arXiv in July and August 2025, respectively.
In the November 2026 revision of their paper, Gaspers, He, and Mackenzie
proved $\NP$-hardness for every fixed additive error. We extend this
to every constant factor.

\subsection{Main results}\label{sec:main-results}

All logarithms are binary except $\ln$. In asymptotic bounds we take
$\log x=\log_2\max\{2,x\}$. Quasipolynomial time means
$2^{O((\log n)^c)}$ for a fixed $c\ge1$ on inputs of length $n$.
We write $\QP$ for the deterministic class and $\BPQP$ for its
bounded-error randomized counterpart.

\begin{theorem}[A cubic-depth protocol in linear time]\label{thm:intro-algo}
Given an explicit Boolean matrix $M$ with $T$ entries, a deterministic
algorithm constructs a protocol for $M$ of depth $A(M)$ satisfying
\begin{equation}\label{eq:intro-cubic}
              D(M)\le A(M)\le O(D(M)^3).
\end{equation}
It returns a depth-zero protocol on constant matrices. Given also an
integer $s\ge1$, a threshold version either constructs a protocol of
depth $O(s^3)$ or correctly reports that $D(M)>s$.

Both versions take $O(T)$ operations on a word RAM with
$O(\log T)$-bit words, or $T\polylog T$ bit operations.
\end{theorem}

When $D(M)\le s$, the threshold algorithm must return a protocol.
It may also do so for larger depths.

Let $k$ be the smaller dimension after deleting repeated rows and
columns. The index protocol already meets the cubic bound when
$D(M)\ge(\log k)^{1/3}$. The challenge is to handle smaller depths.
On nonconstant $2^L\times2^L$ tables the shorter protocol gives a
factor $O(\min\{D(M)^2,L/D(M)\})=O(L^{2/3})$. Dividing its depth by
$L^{1/3}$ gives a \emph{two-sided} estimate, which may overestimate
or underestimate $D(M)$ by a factor of at most $O(L^{1/3})$.

When $D(M)\le s$, the randomized algorithm of
Proposition~\ref{prop:rand-refined} finds a deterministic protocol of
depth $O(s\log^2 r)$ with probability at least $2/3$. It never returns
an invalid protocol and takes polynomial time if $s^2\log r=O(\log T)$.

For $b\in\{0,1\}$ a \emph{$b$-rectangle} has all entries equal to $b$.
Let $C_b(M)$ be the minimum number needed to cover all $b$-entries.
A disjoint cover is a \emph{$b$-partition}, and $\Pi_b(M)$ is the
minimum size of such a partition.
In a fractional cover we assign
nonnegative weights to $b$-rectangles so that the weights at each
$b$-entry sum to at least one. Write $C_b^*(M)$ for the minimum total
weight. On a nonconstant table,
$C_b^*(M)\le C_b(M)\le\Pi_b(M)\le2^{D(M)-1}$ by the last bit of the
protocol (Lemma~\ref{lem:basic-bounds}).

We use full adjacency matrices, so distinct neighborhoods mean
distinct rows. A factorization $M=UV$ has \emph{width} $k$ if $U$
has $k$ columns and $V$ has $k$ rows.
\begin{theorem}[Hardness at maximum depth]\label{thm:intro-fixed}
Fix $0<\epsilon<1$. A deterministic polynomial-time reduction maps
a $3$-SAT formula $\varphi$ to the $2^L\times 2^L$ adjacency matrix $M$
of a regular bipartite graph of diameter four with distinct neighborhoods.
Here $L=\Theta(\log|\varphi|)$.
\begin{itemize}
\item If $\varphi$ is satisfiable, then $D(M)\le\epsilon L$.
\item If $\varphi$ is unsatisfiable, then $C_1^*(M)=2^L$ and $D(M)=L+1$.
\end{itemize}
In both cases the reduction supplies an integer factorization of $M$
of width at most $2^{\epsilon L}$. In particular,
$\rank_{\FF}M\le2^{\epsilon L}$ over every field $\FF$.
\end{theorem}

Thus it is $\NP$-complete to decide whether one can save even one bit
over the index protocol. For any fixed $a\ge1$, taking $\epsilon<a^{-2}$
separates the possible estimates in $[D(M)/a,aD(M)]$ in the two cases.
Taking $1-\epsilon>4c$ gives hardness for additive error $c\log T$
for every $0\le c<1/4$. The midpoint $1+L/2$ achieves error
$L/2=(\log T)/4$ on every nonconstant square table of this size.
Section~\ref{sec:fixed-gap} also reduces the Log-Rank Conjecture to
the graph class there with $C_1^*(M)=2^L$.

Can we let $1/\epsilon$ grow with the formula length while keeping the
reduction polynomial?
\begin{theorem}[Limits on polynomial-time reductions]\label{thm:intro-limit}
Suppose a deterministic polynomial-time reduction maps each $3$-SAT
formula $\varphi$ of length $n$ to an explicit Boolean matrix $M$ with
$T$ entries and an integer $s\ge1$. Suppose that for some function
$\rho(n)>1$ tending to infinity,
\[
 \begin{array}{ll}
  D(M)\le s & \text{if $\varphi$ is satisfiable},\\
  D(M)\ge\rho(n)s & \text{if $\varphi$ is unsatisfiable}.
 \end{array}
\]
Then $\PP=\NP$. The same conclusion holds under either of the following
variants.
\begin{enumerate}
\item The reduction supplies $s\ge0$ and still has $D(M)\le s$ on
satisfiable inputs. On unsatisfiable inputs, $D(M)>s$,
$s=o(\log n)$ as $n\to\infty$, and $D(M)-s\to\infty$ as $T\to\infty$.
\item The reduction supplies no threshold. For every satisfiable
$\varphi_+$ and unsatisfiable $\varphi_-$ of the same length $n$, their
output matrices satisfy $D(M_-)>D(M_+)$. The ratio
$D(M_-)/\max\{1,D(M_+)\}$ tends to infinity uniformly over such pairs
as $n\to\infty$.
\end{enumerate}
\end{theorem}

In quasipolynomial time we obtain a growing gap at equal rank.
The satisfiable case attains the rank lower bound even under
\emph{strict alternation}, where the players take turns sending one
bit each. In the unsatisfiable case the zeros force a long protocol.
\begin{theorem}[A growing gap for matrices of equal rank]\label{thm:intro-growing}
Fix $0<\eta<1/2$ and $p>1/(2\eta)$. A deterministic reduction running
in time $2^{O((\log n)^p)}$ maps each $3$-SAT formula $\varphi$ of
length $n$ to the $2^L\times2^L$ adjacency matrix $G$ of a connected,
balanced bipartite graph of diameter three with distinct neighborhoods.
For some $L=L(n)\to\infty$ and $r=r(n)$ independent of the choice of
$\varphi$ at length $n$, we have
\[
      \rank_{\FF}G=\Pi_1(G)=C_1(G)=C_1^*(G)=r
               \quad\text{over every field $\FF$.}
\]
The reduction supplies a factorization of width $r$ and a partition
of the $1$-entries into $r$ rectangles.
\begin{itemize}
\item If $\varphi$ is satisfiable, then
$D(G)=1+\ceil{\log r}\le L^{1/2+\eta}$. This depth is achievable even
with strict alternation and either designated first speaker.
\item If $\varphi$ is unsatisfiable, then
$D(G)\ge\log C_0^*(G)\ge(1-o(1))L$.
\end{itemize}
\end{theorem}

Theorem~\ref{thm:unrefined-growing} first gives the depth gap for
symmetric matrices with zero diagonal, before we fix the rank.
\begin{corollary}[Lower bound on the approximation exponent]\label{cor:intro-char}
Fix $0<c_1\le c_2$ with $c_2/c_1<2$ and constants $K_1,K_2>0$.
Suppose an algorithm running in time polynomial in $T$ returns a number
$\wt A(M)$ satisfying
\[
           K_1D(M)^{c_1}\le\wt A(M)\le K_2D(M)^{c_2}
\]
for every $T$-entry Boolean matrix $M$ with $D(M)$ sufficiently large.
The algorithm may also receive a factorization of width $\rank_{\RR}M$
and a minimum $1$-partition. A deterministic algorithm with this
guarantee implies $\NP\subseteq\QP$. A randomized algorithm that meets
the guarantee with probability at least $2/3$ on each such input implies
$\NP\subseteq\BPQP$.
\end{corollary}

Indeed, choose $\eta$ so that $(1/2+\eta)c_2<c_1$. The upper bound on
the estimate in the satisfiable case then grows more slowly than the
lower bound in the unsatisfiable case. In terms of $L=\tfrac12\log T$,
the same reduction excludes deterministic polynomial-time one-sided
factors $O(L^{1/2-\xi})$ and two-sided factors $O(L^{1/4-\xi})$ for
every fixed $\xi>0$ unless $\NP\subseteq\QP$. The corresponding upper
bounds are $O(L^{2/3})$ and $O(L^{1/3})$.

\subsection{What can rank and rectangle covers tell us?}\label{sec:pinned}

A quadratic Log-Rank bound would make a suitable multiple of
$\ceil{\log r}^2$ a one-sided estimate for $r\ge2$. It would give
$\alpha^*\le2$, with equality if $\NP\not\subseteq\QP$. Conversely,
proving $\alpha^*>2$ would rule out the quadratic bound under the
same assumptions. Pabbaraju~\cite{pab26} gives examples with
$D(M)=\Omega(\log^2\rank_{\RR}M)$. Corollary~\ref{cor:pab-sharp}
obtains this separation at maximum depth.

When $D(M)\le s$ we can check the rank bound $2^s$ efficiently.
Proposition~\ref{prop:det-two-cover} also constructs covers of both
colors in time $T^{O(s)}$, each of size at most $2^{B(s)}$ for
$B(s)=8s^2+76s+123+\ceil{\log s}$. How large can the depth be given
just these bounds? Define
\begin{equation}\label{eq:intro-dmax}
 D_{\max}(s)=
 \max\big\{D(M)\mid \rank_{\RR}M\le2^s,\
                   C_0(M),C_1(M)\le2^{B(s)}\big\},
\end{equation}
where the maximum ranges over Boolean matrices of arbitrary finite size.

In part~(2), two zeros \emph{conflict} if no zero rectangle contains
both. The \emph{conflict density} of a nonempty set $U$ of zeros is
the fraction of ordered pairs in $U^2$ that conflict. In part~(3),
$C_b(f)$ denotes the \emph{certificate complexity} of a Boolean
function. For each input of value $b$, count the fewest bits one must
fix to force that value, then maximize over those inputs. Write
$\deg(f)$ for the degree of its multilinear real polynomial and
$\DT(f)$ for the minimum worst-case depth of a decision tree for $f$.

\begin{proposition}[Consequences of bounds on rectangle covers]\label{thm:intro-barriers}
Let $s\ge1$ be an integer and take $B$ and $D_{\max}$ as above.
\begin{enumerate}
\item We have $\Omega(s^2)\le D_{\max}(s)\le O(s^3)$.
If a deterministic quasipolynomial-time reduction from $3$-SAT outputs
an explicit pair $(M,s)$ with $D(M)\le s$ on satisfiable inputs and
$D(M)>\max\{D_{\max}(s),s+1\}$ on unsatisfiable inputs, then
$\NP\subseteq\QP$.

\item Fix $0<\epsilon<1$ and $c_1,c_2>0$.
Unless $\NP\subseteq\QP$, neither of the following tasks admits a
deterministic $2^{\polylog T}$-time algorithm.
\begin{itemize}
\item On input $(M,s)$, certify $C_0^*(M)\le2^{c_1s^{2-\epsilon}}$
whenever $D(M)\le s$. Every certificate issued must be correct,
including on inputs with $D(M)>s$.
\item Given also $\varnothing\ne U\subseteq W\subseteq M^{-1}(0)$,
find an all-zero rectangle covering at least
$|U|\,2^{-c_2s^{2-\epsilon}}$ entries of $W$ whenever $D(M)\le s$
and the conflict density of $U$ is at most $2^{-c_1s^{1-\epsilon}}$.
\end{itemize}

\item Suppose that for some fixed $\beta\in[2,3]$ every Boolean matrix
of real rank $r$ satisfies
\[
 D(M)\le O\left((\log r)^{\beta-2}
                 \max_{b\in\{0,1\}}\log C_b(M)+\log^2 r\right).
\]
Then every Boolean function $f$ on $n\le\poly(d)$ variables with
$\deg(f)\le d$ and $C_0(f),C_1(f)\le O(d^2)$ satisfies
\[
                  \DT(f)\le O(d^\beta\log^{\beta-1}d).
\]
\end{enumerate}
\end{proposition}

Part~(3) concerns a specific inequality for all matrices. A better
approximation algorithm need not establish it. Section~\ref{sec:barriers}
proves the proposition and discusses this distinction.

\subsection{Proof overview}\label{sec:overview}

\paragraph{The fixed gap (Section~\ref{sec:fixed-gap}).}
The earlier reduction~\cite{ghm26} gained one bit per step while also
raising the cost on satisfiable inputs. We start from a graph that
needs few colors on satisfiable inputs ($\YES$) and has no large
independent set on unsatisfiable inputs ($\NO$)~\cite{zuckerman07}. Each player
holds blocks of vertices. Testing adjacency in one block requires
equality in others. In the $\YES$ case, exchanging colors leaves at
most one block to inspect. In the $\NO$ case, counting diagonal
entries of a zero rectangle in block order forces most coordinates
into small independent sets. A finite-field construction then raises
the fractional cover number to the number of rows, forcing maximum
depth.

\paragraph{The algorithm (Section~\ref{sec:algorithm}).}
If $D(M)\le s$, some leaf of an optimal protocol has mass at least
$2^{-s}$ under any given product distribution. Without knowing the
protocol, we find a monochromatic rectangle of mass at least
$2^{-O(s^2)}$ on each side. We compute correlations from a low-rank
factorization, use two averaging steps to limit the search and a row
basis to remove entries of the wrong color (Lemma~\ref{lem:sparse-clean}).
When the rank is large, we can reduce it by a constant factor by
restricting just the rows or just the columns. Identifying a suitable
restriction costs $O(s^2)$ bits per stage, and $O(s)$ stages suffice.
For linear time we build the factorization as we go. A failed search
certifies $D(M)>s$ or reveals how to enlarge the current basis
(Section~\ref{sec:linear-time}).

\paragraph{The reduction limit (Section~\ref{sec:limit}).}
A polynomial-size table has depth $O(\log n)$ on formulas of length
$n$, so a growing ratio forces $s=o(\log n)$ on unsatisfiable inputs.
Using affine bases over $\FF_2$, we extend a protocol on a sample to
a larger rectangle. If the table has high depth, some small sample
must already have high depth. We encode the sample's depth test as
a shorter $3$-CNF and recurse, first to certify unsatisfiability
and then to choose the samples deterministically.

\paragraph{The growing gap (Section~\ref{sec:growing-gap}).}
Sending every color now costs too much. We encode blocks by
polynomials and compute colors by shallow circuits. From a differing
color bit, the players follow a circuit path to a differing field
symbol~\cite{kw88} and rule out a block. Our verifier tests $m^s$
sums, one answer from each of $s$ lists of length $m$. Only $sm$
answers determine the sums, so we must control their correlations.
To fix the rank we use \emph{interlacing}, where one player selects
a coordinate of the other's tuple. Two applications with restricted
inputs give a partition and a triangular minor of matching size.

\subsection{Related work}\label{sec:related}

\paragraph{Computing depth and covers.}
On an $n$-variable truth table, dynamic programming over $3^n$
subcubes finds the minimum decision-tree depth in time polynomial
in $2^n$. For single-output circuits, $\NP$-hardness of the Minimum
Circuit Size Problem remains open~\cite{kc00}.

A cover of the ones by rectangles is an edge cover of a bipartite
graph by complete bipartite subgraphs. For hardness results
see~\cite{orlin77,jr93,chhk14}, and for connections to partitions
and protocols see~\cite{auy83,kn97}. Kushilevitz and Weinreb~\cite{kw09}
proved approximation hardness for $D(M)$ under cryptographic assumptions.
Theorem~\ref{thm:intro-fixed} settles the question of constant-factor
hardness raised in~\cite{hil25} and left open by both independent
$\NP$-completeness proofs~\cite{hil25,ghm26}.
Section~\ref{sec:limit} extends sample protocols by combining rectangles
from leaves to root~\cite[Lemma 6.2]{lc26}. Section~\ref{sec:growing-gap}
uses restricted interlacing~\cite{ms24,ghm26}.

\paragraph{Rank and sparse subgraphs.}
We turn rectangles into protocols by rank reduction~\cite{lovasz90,nw95}
(see also~\cite[Theorem 3.3]{ls09}).
Lov\'asz and Saks~\cite{ls93,pt17} joined conflicting entries by edges
to form a graph. Our search draws on independent-set algorithms of
Lovett~\cite{lovett26} and Song~\cite{song26}. We use Song's sparse
subgraph lemma~\cite[Lemma 4.5]{song26} in Sections~\ref{sec:rand-algo}
and~\ref{sec:barriers}. Halld\'orsson~\cite{hallnov26} obtains a
polynomial-time algorithm by applying Song's method to blocks.

Known upper bounds in terms of rank alone are larger than any fixed
power of $\log r$. Lovett~\cite{lovett16} bounded
$D(M)$ by $O(\sqrt r\log r)$, improved to $O(\sqrt r)$ by Sudakov
and Tomon~\cite{st24}. Song and Zhang obtained
$O(r^{1/3}\log^7 r)$~\cite{sz26a} and then $r^{o(1)}$~\cite{sz26b}.
Luo~\cite{luo26} proved the bound $\exp(O(\sqrt{\log r\log\log r}))$.
Pabbaraju~\cite{pab26} sharpened the near-quadratic separation of
G\"o\"os, Pitassi, and Watson~\cite{gpw18} to $\Omega(\log^2 r)$.

\paragraph{From graphs to communication.}
The tests in Sections~\ref{sec:fixed-gap} and~\ref{sec:growing-gap}
adapt Pabbaraju's construction~\cite[Section 3]{pab26} for the
Alon--Saks--Seymour problem (see also~\cite{hs12,blt14,goos15}).
The fixed-factor result starts from Zuckerman's
reduction~\cite{zuckerman07}. For an approximation algorithm for
the underlying clique problem, see Feige~\cite{feige04}. For the growing gap we use gap amplification
and parallel repetition~\cite{dinur07,ds14}, noisy long-code tests
for linear equations and tensoring~\cite{hastad01,khot01,khot03,kp06,pon08},
Manners's theorem on systems of linear forms~\cite{manners21},
the local-answer graph of Feige et al.~\cite{fglss96}, and small-bias
walks~\cite{aghp92}. The incidence argument adapts
Zuckerman's construction~\cite{zuckerman07} using the bound of Stevens
and de Zeeuw~\cite{sdz17}.

Independently, Halld\'orsson~\cite{hall26} gives a randomized reduction
to graphs on $n$ vertices for which the sum of the logarithms of the
$\YES$ coloring bound and the $\NO$ independence bound is below
$(\log n)^{1/2+\epsilon}$. Both approaches use multidimensional
arrays with few free answers and additive shifts to cover accepting
views. Our communication application needs a deterministic construction
in which each color bit has a shallow circuit. Knowing only the number
of colors would leave open the cost of locating a disagreement.

\paragraph{Decision trees and lifting.}
At a fixed input, call a set of bits sensitive if flipping them
changes $f$. The block sensitivity $\operatorname{bs}(f)$ is the
maximum number of disjoint sensitive sets at one input. Combining
$\DT(f)\le\operatorname{bs}(f)\deg(f)$~\cite{mid04} with
$\operatorname{bs}(f)\le2\deg(f)^2$~\cite{ns94} gives a cubic bound
(see also~\cite{tal13}). Another bound is
$\DT(f)\le\deg(f)\min\{C_0(f),C_1(f)\}$.
Following Chugh, Podder, and Sanyal~\cite{cps23}, we derive
Proposition~\ref{thm:intro-barriers}(3) using deterministic lifting
for the indexing function~\cite{gpw18,akk16}.

\section{Protocols, rectangles and rank}\label{sec:prelim}

Let $M$ be a Boolean matrix with nonempty finite row and column sets
$X$ and $Y$. Write $m=|X|$, $n=|Y|$, $T=mn$ and $N=m+n$. We use
$[k]=\{1,\ldots,k\}$ for $k\ge1$. Write $M[U,V]$ for the submatrix
on rows $U$ and columns $V$, with a dot denoting all indices on one
side. Write $\overline M$ for the entrywise complement. Unless a field
is specified, rank means real rank.

\subsection{Protocols and rectangle measures}

\begin{definition}[Protocol and depth]
A \emph{deterministic protocol} is a rooted binary tree with an output
bit at each leaf. Each internal node specifies a speaker and a function
from that speaker's input set ($X$ for Alice, $Y$ for Bob) to $\{0,1\}$.
The speaker sends the value of that function on their input, and the
players follow the corresponding edge. The protocol \emph{computes}
$M$ if every $(x,y)$ reaches a leaf labeled $M(x,y)$. Its \emph{depth}
is the maximum number of edges on a root-to-leaf path. We write
$D(M)$ for the minimum depth of a protocol computing $M$.
\end{definition}

In our convention the transcript determines when to stop and what to
output. Under \emph{strict alternation}, the players take turns with a
designated first speaker. Inserting dummy bits, including an initial
one if needed, at most doubles the depth. In the \emph{last-receiver}
convention the transcript determines when to stop, but only the last
receiver must know the answer. Announcing it costs at most one more bit.

\begin{definition}[Rectangles and covers]
A \emph{rectangle} is a product $U\times V\subseteq X\times Y$.
It is a \emph{$b$-rectangle} if all its entries equal $b$, and
\emph{monochromatic} if this holds for some $b\in\{0,1\}$.
Write $\mathcal R_b(M)$ for the family of $b$-rectangles and
$M^{-1}(b)$ for the set of entries equal to $b$.

The \emph{cover number} $C_b(M)$ is the fewest $b$-rectangles whose
union is $M^{-1}(b)$. Requiring them to be pairwise disjoint gives
the \emph{partition number} $\Pi_b(M)$. Allowing nonnegative weights
gives the \emph{fractional cover number}
\[
 C_b^*(M)=\min\left\{\sum_{R\in\mathcal R_b(M)}w_R\ \middle|\
    w_R\ge0,\quad
    \sum_{R\ni e}w_R\ge1\ \text{for every } e\in M^{-1}(b)\right\}.
\]
All three numbers are zero if $M^{-1}(b)$ is empty.
\end{definition}

We frequently lower-bound $C_b^*(M)$ by putting nonnegative weights
on the \emph{entries} of color $b$. If every $b$-rectangle has total
weight at most one, the sum of all entry weights is a lower bound.
Indeed, summing the weighted covering constraints proves this directly.
By linear programming duality, the best such lower bound equals $C_b^*(M)$.

\begin{definition}[Conflict graph and Hall ratio {\cite{ls93,pt17}}]
\label{def:conflict-graph}
For $W\subseteq M^{-1}(b)$, the \emph{conflict graph} $G_W$ has vertex
set $W$. Distinct entries $(x_1,y_1)$ and $(x_2,y_2)$ are adjacent
if $M(x_1,y_2)=1-b$ or $M(x_2,y_1)=1-b$.
Let $\alpha(G_W)$ be the size of a largest independent set. The
\emph{Hall ratio} for color $b$ is
\[
 \operatorname{Hall}_b(M)=
       \max_{\varnothing\ne W\subseteq M^{-1}(b)}
            \frac{|W|}{\alpha(G_W)},
\]
with value zero if there are no $b$-entries.
\end{definition}

A set of entries is independent in $G_W$ exactly when a single
$b$-rectangle contains it. In one direction this follows by checking
the two crossed entries. In the other direction, take the product
of all rows and all columns occurring in the independent set. Every
entry of this product is either in the set or a crossed entry, so it
has color $b$.

\begin{lemma}[Bounds from the last bit]\label{lem:basic-bounds}
For each $b\in\{0,1\}$,
\[
 \operatorname{Hall}_b(M)\le C_b^*(M)\le C_b(M)\le\Pi_b(M)\le2^{D(M)}.
\]
If $M$ is nonconstant, then over every field $\FF$,
\begin{equation}\label{eq:penultimate}
 \rank_{\FF}M\le\Pi_1(M)\le2^{D(M)-1}
 \qquad\text{and}\qquad
 C_b^*(M)\le C_b(M)\le\Pi_b(M)\le2^{D(M)-1}.
\end{equation}
In particular, $1\le1+\ceil{\log\rank_{\FF}M}\le D(M)$ in this case.
\end{lemma}

\begin{proof}
For nonempty $W\subseteq M^{-1}(b)$, put weight $1/\alpha(G_W)$ on
each entry of $W$ and zero elsewhere. Every $b$-rectangle has weight
at most one, proving the Hall ratio bound. An ordinary cover gives
a fractional cover, and a partition gives an ordinary cover.

Put $D=D(M)$ and take an optimal tree. The inputs reaching any node
form a rectangle. This holds at the root, and each bit restricts only
one side of the current rectangle. The leaves thus partition the table
into at most $2^D$ monochromatic rectangles.

For $D\ge1$, pad shorter paths with dummy bits, keeping the same answer
on all their descendants. Consider a node at depth $D-1$. If its two
leaves agree, the entire node rectangle has that color. If they differ,
the entries of either color form a single child rectangle. Thus each of
the $2^{D-1}$ nodes contributes at most one nonempty rectangle of a
given color. This proves the improved partition bound. Finally, $M$ is
the sum of the indicators of the rectangles in any $1$-partition. Each
nonempty indicator is an outer product of two nonzero Boolean vectors
and has rank one over every field. A nonconstant matrix contains at
least one $1$, so its rank is positive.
\end{proof}

\subsection{Removing repetitions and measuring time}\label{sec:models}

Keep one representative of each distinct row and column, giving a
reduced matrix $M'$. Restricting a protocol or a cover to representatives
can only make the task easier. Conversely, each player can replace
their own input by its representative without communicating. A
rectangle on $M'$ lifts by taking the inverse images of its two sides.
This preserves disjointness and fractional covering constraints.
Consequently $D$, $C_b$, $C_b^*$ and $\Pi_b$ are unchanged. Repeating
rows or columns does not change rank either.

If $\rank_{\FF}M=r$, fix $r$ columns spanning the column space of $M'$.
Two rows that agree on these columns agree everywhere. Hence $M'$ has
at most $2^r$ rows and, by transposition, at most $2^r$ columns. Its
number of entries $T'$ satisfies $T'\le\min\{T,2^{2r}\}$. If only one
row or one column remains, one player knows the answer and can send
it in one bit. A constant table needs no communication.

Unless we specify a different model, polynomial time on an explicit
table means $\poly(T)$ bit operations. For Theorem~\ref{thm:intro-algo},
we charge one word operation per entry inspected, even for a bit-packed
table. Random access, addition and index arithmetic on
$O(\log T)$-bit words cost one operation each. We count arithmetic
on longer rationals in bit operations. We read $s$ in binary without
leading zeros. If a prefix has value at least the depth of the index
protocol, we return that protocol. We also use it when $s^3$ exceeds
a fixed multiple of $\log T$. Otherwise each index needs
$O(\log T+s^3)=O(\log T)$ bits and fits in a constant number of words.
Simulating one word operation in the random-access bit model costs
at most $\polylog T$ bit operations.

\section{Constant-factor NP-hardness at maximum depth}\label{sec:fixed-gap}

We prove Theorem~\ref{thm:intro-fixed} in two steps. First we construct
a graph with a short adjacency protocol in the $\YES$ case and no
large independent set in the $\NO$ case. A finite-field incidence
construction then turns the independence bound into $C_1^*(M)=2^L$,
forcing $D(M)=L+1$. Throughout we may decrease $\epsilon$ to a
positive rational. We end by relating this class of graphs to the
Log-Rank Conjecture.

\subsection{From graph coloring to tests on ordered blocks}

We use Zuckerman's gap between chromatic number $\chi(G)$ and
independence number $\alpha(G)$. A \emph{fractional coloring}
assigns nonnegative weights to independent sets so that each vertex
is covered to weight at least one. Write $\chi_f(G)$ for the minimum
total weight. By averaging, some independent set contains at least a
$1/\chi_f(G)$ fraction of any remaining vertices. Greedy removal
therefore gives $\chi(G)\le\ceil{\chi_f(G)(1+\ln|V(G)|)}$.

\begin{lemma}[Coloring and independent sets {\cite{zuckerman07}}]
\label{lem:zuckerman-source}
Fix a rational $0<\eta<1/2$. A deterministic polynomial-time reduction
maps each $3$-SAT formula $\varphi$ to a simple graph $G$ on $N_0=2^R$
vertices. The parameter $R$ grows logarithmically with the bit length
of $\varphi$. The following bounds hold for satisfiable ($\YES$) and
unsatisfiable ($\NO$) formulas, respectively.
\[
  \YES:\ \log_2\chi(G)\le \eta R + O(\log R),
  \qquad\qquad
  \NO:\ \log_2\alpha(G)\le \eta R.
\]
\end{lemma}

\begin{proof}
We follow Zuckerman's proof of Theorem~1.2~\cite[p.~118]{zuckerman07}.
Let $C\ge1$ bound the degree constant in
the deterministic strong disperser of~\cite[Theorem 1.9]{zuckerman07}
at entropy rate $\eta$ and output rate parameter $1/2$. With
$\gamma=\eta/(3C)$, we apply the reduction
of~\cite[Theorem 7.1]{zuckerman07}, first reducing $3$-SAT to the
$\NP$-complete language in that theorem. This gives a constant $0<s<1$
and a polynomial-time construction of a graph $H$ on $m_H$ vertices.
If $\varphi$ is satisfiable, then $\chi_f(H)\le s^{-\gamma}$.
If $\varphi$ is unsatisfiable, then $\alpha(H)<s m_H$.

Fix a rational $\sigma\in(\sqrt{s},s^{1/3})$. Let $R$ grow logarithmically
with $|\varphi|$ through multiples of the denominator of $\eta$.
The disperser assigns each $x\in\{0,1\}^R$ a tuple
$(z_1(x),\ldots,z_{D_0}(x))\in[Q]^{D_0}$ of length
$D_0\le C R/\log_2(1/\sigma)$ over an alphabet of size
$Q\ge 2^{\eta R/2}$. For every set of $2^{\eta R}$ inputs, at least one
coordinate $t\in[D_0]$ takes at least $\sigma Q$ distinct values on the
set.

Take $R$ large enough that $\ceil{Q/m_H}\le\sigma Q/(s m_H)$,
possible since $m_H$ is polynomially bounded and $\sigma>s$.
Partition $[Q]$ as evenly as possible among the vertices of $H$.
On $\{0,1\}^R$ join two strings if in some coordinate their symbols
map to adjacent vertices of $H$.

In the $\NO$ case every $2^{\eta R}$ strings reach at least
$\sigma Q/\ceil{Q/m_H}\ge s m_H>\alpha(H)$ vertices in some
coordinate, hence contain an edge. In the $\YES$ case pull back
the product of $D_0$ optimal fractional colorings. Each product set
has independent preimage, and product weights cover every string
to weight at least one. Thus $\chi_f(G)\le s^{-\gamma D_0}\le2^{\eta R}$
since $\log_2(1/\sigma)\ge\frac13\log_2(1/s)$. Greedy removal gives
the stated bound.
\end{proof}

\paragraph{How the players use a coloring.}
Equal colors rule out adjacency, but different colors do not settle
it. We adapt the conflicting block tests of
Pabbaraju~\cite[Section 3]{pab26} to narrow the search to one block.

Arrange each player's tuple of vertices in $b$ blocks of size $b$.
Fix $1\le k\le b$. A block passes if at least $k$ pairs are adjacent
and the players'
vertices agree at certain positions outside the block, determined by
the adjacent pairs. Different blocks demand incompatible tests, even
if adjacency and equality are replaced by disagreement and agreement
of colors. Comparing colors thus leaves at most one block to check
using vertex names.

The order of blocks matters for the $\NO$ case. We recover a tuple
in an independent set one block at a time. Equality tests in earlier
blocks are free for this count, since we already know those entries.
We arrange for few tests in later blocks and use the following lemma
to recover individual coordinates.

\begin{lemma}[Coordinate isolation]\label{lem:coord-isolation}
Let $G=(V,E)$ be a simple graph and $S$ a nonempty finite index set.
Suppose no two tuples $x,y$ in a family $\mathcal F\subseteq V^S$
satisfy $\{x_u,y_u\}\in E$ for every $u\in S$. There is a map
$f:\mathcal F\to S$ with the following property. For each $u\in S$
and each $z\in V^{S\setminus\{u\}}$, the set
\[
  \big\{x_u : x\in\mathcal F,\ f(x)=u,\ x|_{S\setminus\{u\}}=z\big\}
\]
is an independent set in $G$, and therefore has size at most $\alpha(G)$.
\end{lemma}

\begin{proof}
Induct on $|S|$, the singleton case being immediate. Fix $v\in S$
and write $S'=S\setminus\{v\}$. For each $z\in V^{S'}$ let
$A_z=\{w:(z,w)\in\mathcal F\}$, writing the last coordinate for $v$.
Assign $(z,w)$ to $v$ if $w$ is isolated in $G[A_z]$. For each
$z$ these assigned values are independent.

Among the remaining tuples fix $w$. If two projections $z,z'$ were
adjacent throughout $S'$, take a neighbor $w^*$ of $w$ in $A_z$.
Then $(z,w^*)$ and $(z',w)$ would be adjacent throughout $S$.
Thus induction assigns these projections coordinates in $S'$.
Fixing all entries except the assigned one fixes $w$ as well,
so independence follows within that family.
\end{proof}

\begin{lemma}[Communication and independence in the intermediate graph]
\label{lem:ordered-blocks}
Fix a rational $0<\zeta<1/2$. A deterministic polynomial-time reduction
maps each $3$-SAT formula to the $2^l\times 2^l$ adjacency matrix $M_0$
of a simple graph on $2^l$ vertices, with $l\to\infty$ as the formula
length grows. Writing $\alpha(M_0)$ for the graph's independence number,
we have
\[
  \YES:\ D(M_0)\le\zeta l,
  \qquad\qquad
  \NO:\ \alpha(M_0)\le 2^{\zeta l}.
\]
In both cases the reduction also partitions the $1$-entries of $M_0$
explicitly into at most $2^{\zeta l}$ disjoint $1$-rectangles. In
particular, $\Pi_1(M_0)\le 2^{\zeta l}$.
\end{lemma}

\begin{proof}
Set $\tau=\zeta/8$ and $\eta=\zeta/4$. Apply
Lemma~\ref{lem:zuckerman-source} with parameter $\eta$ to obtain a graph
$G$ on $N_0=2^R$ vertices. Let $b\ge 2$ be an integer constant that we
will choose in terms of $\zeta$ alone. Put $d=b^2$ and $l=d R$. The
vertices of the new graph are the tuples $x\in V(G)^d$. Partition the
$d$ coordinates into $b$ blocks $B_1,\ldots,B_b$ of size $|B_i|=b$
and set $k=\ceil{\tau b}$.

\paragraph{Step 1. Choosing the permutations.}
For each ordered pair $(i,j)$ with $i\ne j$, choose a bijection
$\pi_{ij}:B_i\to[b]$. Write $m_{ij}(S)=\min_{u\in S}\pi_{ij}(u)$.
We need the following bound for every $i\in[b]$ and every
$S\subseteq B_i$ with $|S|\ge k$.
\begin{equation}\label{eq:min-sum}
  \sum_{j\ne i} m_{ij}(S) \le H_0 := \ceil{4b/\tau}.
\end{equation}
Here is a greedy construction that we will also use in
Section~\ref{sec:growing-gap}. More generally, consider the $k$-subsets
of an $m$-element set where $k/m\ge\tau>0$. Put $z=1+\tau/2$.
For a fixed $i$, build the $b-1$ orders successively. Give each
$k$-set $S$ weight $w(S)$ equal to $z$ raised to the sum of its
first ranks in the completed orders. Initially all weights are one.

Within the next order choose an unused element meeting the greatest
weight of sets still unhit in this order. It hits at least a
$\tau$ fraction of their weight by averaging, since all $k$ elements
of each such set are unused. After $a$ positions charge each unhit
set $2z^a w(S)$ and each hit set $z^{m_{ij}(S)}w(S)$. The total
charge cannot increase. On the previously unhit sets it changes
by a factor at most $z(2-\tau)/2\le1$. Thus completing an order
at most doubles the total weight.

Here $m=b$, so the final weight sum is at most
$\binom bk 2^{b-1}<4^b<z^{H_0}$, using
$H_0\ln z\ge4b/(2+\tau)>b\ln4$. This bounds each individual sum of
first ranks, and larger sets only decrease the minima. Repeat for
each $i$. All choices take constant time for fixed rational $\zeta$.
\paragraph{Step 2. The equality tests and the $\YES$ protocol.}
Set $h=\ceil{H_0/(\tau b)}=\Theta(1/\tau^2)$. For $1\le i<j\le b$ and
sets $S\subseteq B_i$, $S'\subseteq B_j$ of size at least $k$, define
\[
  W_{ij}(S) = \big\{v\in B_j : h\,\pi_{ji}(v) < m_{ij}(S)\big\},
  \qquad
  W_{ji}(S') = \big\{u\in B_i : \pi_{ij}(u) \le h\,m_{ji}(S')\big\}.
\]
Exactly one of $W_{ij}(S)\cap S'$ and $W_{ji}(S')\cap S$ is nonempty.
If $h\,m_{ji}(S')<m_{ij}(S)$, the minimizer of $\pi_{ji}$ on $S'$ lies
in $W_{ij}(S)\cap S'$, and no element of $S$ belongs to $W_{ji}(S')$.
If $m_{ij}(S)\le h\,m_{ji}(S')$, the minimizer of $\pi_{ij}$ on $S$
lies in the second intersection and the first is empty.

Set $W_i(S)=\bigcup_{j\ne i}W_{ij}(S)$. Shrinking $S$ can only increase
the minima $m_{ij}(S)$ and hence enlarge $W_i(S)$. The two thresholds
in the definition of $W_{ij}$ give different bounds on the total number
of equality tests and on the number in later blocks. By~\eqref{eq:min-sum},
\begin{equation}\label{eq:W-sizes}
  |W_i(S)| \le \sum_{j\ne i} h\,m_{ij}(S) \le h H_0,
  \qquad\text{and}\qquad
  \left|W_i(S)\cap \bigcup_{j>i} B_j\right|
  \le \sum_{j>i} \frac{m_{ij}(S)}{h} \le \frac{H_0}{h} \le \tau b.
\end{equation}

For $x,y\in V(G)^d$, define $M_0(x,y)=1$ if and only if some $i\in[b]$
and some $S\subseteq B_i$ with $|S|\ge k$ satisfy
\[
  \{x_u,y_u\}\in E(G)\ \text{for every }u\in S,
  \qquad\text{and}\qquad
  x_v = y_v\ \text{for every }v\in W_i(S).
\]
The matrix is symmetric with zero diagonal. Only one block can
pass, and in it we can take the full set
$S^*=\{u\in B_i:\{x_u,y_u\}\in E(G)\}$, since enlarging $S$ shrinks
$W_i(S)$.

Record $i$, $x|_{B_i}$, $S^*$ and $x|_{W_i(S^*)}$. Each record gives
a rectangle. Alice checks her listed values. Bob checks the common
values on $W_i(S^*)$ and verifies the exact adjacency set $S^*$
against the listed block. Thus grouping by the unique record partitions
the ones into at most $b\,2^bN_0^{b+hH_0}$ rectangles, without
computing a coloring.

For the $\YES$ protocol fix an optimal coloring $c$. Alice sends her
$d$ colors and Bob returns one agreement bit per coordinate. In each
block let $S_c$ be the positions with different colors. Retain the
block if $|S_c|\ge k$ and colors agree on $W_i(S_c)$. A passing
block survives since $S_c\supseteq S^*$. The intersection property
applied to color disagreements leaves at most one candidate.

If none remains, return zero. Otherwise Alice sends $x|_{B_i}$ and
Bob sends the adjacency bits specifying $S^*$. If $|S^*|<k$, return
zero. Else Alice sends $x|_{W_i(S^*)}$ and Bob announces the result
of the equality test. By Lemma~\ref{lem:zuckerman-source} the cost is
\[
  d\big(\ceil{\log_2\chi(G)}+1\big) + b(R+1) + h H_0 R + 1
  \le \eta d R + O(d\log R) + (b+h H_0)(R+1).
\]

\paragraph{Step 3. Counting independent sets in the $\NO$ case.}
Let $\mathcal A$ be a nonempty independent set for $M_0$. Fix $i$,
$S\subseteq B_i$ of size at least $k$, and values $\alpha$ on
$W_i(S)$. No two tuples in
$\mathcal F_{i,S,\alpha}=\{x|_S:x\in\mathcal A,\ x|_{W_i(S)}=\alpha\}$
are adjacent throughout $S$, since their originals would pass
block $i$. Fix the map $f_{i,S,\alpha}$ of
Lemma~\ref{lem:coord-isolation} for each such family.

For each $x\in\mathcal A$ start in each block with $S=B_i$.
While $|S|\ge k$, delete $u=f_{i,S,x|_{W_i(S)}}(x|_S)$ from $S$
and record $u$. These sequences give at most $b^d$ classes.
Within one class the $k-1$ survivors per block occupy at most
$\tau d$ positions. Let $S_i^{\rm fin}$ be the $k$ positions just
before the last deletion. Throughout the block,
$W_i(S)\subseteq W_i(S_i^{\rm fin})$. By~\eqref{eq:W-sizes} at
most $\tau b$ of the latter positions are in later blocks.

Specify the survivors and all these later positions in advance,
at most $N_0^{2\tau d}$ choices. Restore blocks in increasing order,
reversing deletions within each. When restoring $u$ we know
$x|_{W_i(S)}$ from earlier blocks and the recorded values, and
$x|_{S\setminus\{u\}}$ from survivors and previous restorations.
As the sequence tells us the assigned coordinate,
Lemma~\ref{lem:coord-isolation} leaves at most $\alpha(G)$ choices.
Consequently
\[
  \log_2|\mathcal A|
  \le d\log_2 b + 2\tau d R + d\log_2\alpha(G).
\]
In the $\NO$ case, $\log_2\alpha(G)\le\eta R$. Recall that
$2\tau+\eta=2(\zeta/8)+\zeta/4=\zeta/2$ and $l=b^2 R$. Since
$h H_0=O(b/\tau^3)=O_\zeta(b)$, we can fix $b=b(\zeta)$ large enough
that $(b+h H_0+2)/b^2<\zeta/2$. For sufficiently large $R$, all three
bounds now hold. The partition has size at most
$b 2^b 2^{(b+h H_0)R}\le 2^{\zeta l}$, the $\YES$ protocol has depth
at most $(\eta+\zeta/2)l+o(l)\le\zeta l$, and in the $\NO$ case
$\log_2\alpha(M_0)\le(\zeta/2+o(1))l<\zeta l$.
We can impose this fixed lower bound on $R$ in
Lemma~\ref{lem:zuckerman-source}. Since $b$ is constant and $R$ grows
logarithmically, enumerating the matrix entries and their records takes
polynomial time.
\end{proof}

\subsection{An incidence graph of maximum communication depth}

In the $\NO$ case the diagonal of any $0$-rectangle in $M_0$
indexes an independent set, so at most $2^{\zeta l}$ of the $2^l$
diagonal entries lie in it by Lemma~\ref{lem:ordered-blocks}. This
gives depth at least $(1-\zeta)l$. To reach the exact maximum we
build a graph whose ones can be weighted so that each row has
weight one and every $1$-rectangle has weight at most one.

\begin{lemma}[Finite-field incidence construction]
\label{lem:exact-field}
Let $M_0$ be the adjacency matrix of a simple graph on $2^l$ vertices,
where $l\ge1$. Choose an integer $b\ge 2$ with
$c:=\ceil{l/b}+2 < P:=2^b$, and put $L=l+2b+4$.
In deterministic time $\poly(2^L)$ one can construct the
$2^L\times 2^L$ adjacency matrix $F$ of a regular bipartite graph on
$2^L$ vertices with diameter four and distinct neighborhoods. For every
field $\FF$,
\[
  D(F) \le D(M_0) + 3b + 7
  \qquad\text{and}\qquad
  \rank_{\FF}F \le 8 P^3\big(4\rank_{\FF}M_0 + 13\big).
\]
Given an integer factorization of $M_0$ of width $r_0$, the construction
also gives an explicit integer factorization of $F$ of width
$8P^3(4r_0+13)$. If $2c\,\alpha(M_0)\le P$, then $C_1^*(F)=2^L$ and
consequently $D(F)=L+1$.
\end{lemma}

\begin{proof}
Construct $\FF_P$ by testing monic degree-$b$ binary polynomials
by trial division in $\poly(P)$ time. Make four copies of the graph
of $M_0$, joining every pair in different copies. Write $i=(v,a)$
for a label with $v\in\{0,1\}^l$ and $a\in[4]$. The new adjacency
matrix $M'_0$ has $\alpha(M'_0)=\alpha(M_0)$ since any independent
set lies in one copy. Its four diagonal blocks are copies of $M_0$
and the twelve other blocks are all ones, so the new factorization
has width $4r_0+12$, with the analogous rank bound over any field.

Encode $v$ in $c-2$ field elements $v^{(3)},\ldots,v^{(c)}$ by
zero padding. Choose distinct $\gamma_1,\ldots,\gamma_4\in\FF_P$
and set $p_i(X)=\gamma_a X^2+\sum_{r=3}^c v^{(r)}X^r$.
For distinct labels $p_i+p_j$ has degree between two and $c$.
Addition and subtraction coincide in characteristic two.

The $2^L$ vertices of $F$ are $(i,t,q,x,y)$ with side
$t\in\{0,1\}$, bit $q$ and $x,y\in\FF_P$. This vertex is adjacent
to $(j,s,q',m,d)$ exactly when
\begin{equation}\label{eq:field-incidence}
  t \ne s,
  \qquad
  q \oplus q' = M'_0(i,j),
  \qquad\text{and}\qquad
  y + d = x m + p_i(m) + p_j(x) \text{ in }\FF_P,
\end{equation}
where $\oplus$ is addition modulo two. These conditions are symmetric.
Each choice of $(j,m)$ determines one neighbor, so the graph is
$2^{l+2}P$-regular. Evaluating~\eqref{eq:field-incidence} on all
pairs takes $\poly(2^L)$ time.

\paragraph{Protocol and rank.}
Alice sends $(t,q,x)$, Bob sends $m$, and Alice replies with
$u=y+p_i(m)$. Bob can check the field equation. Exchange the two
copy indices in four bits. For equal indices run the $M_0$ protocol,
and otherwise take $M'_0(i,j)=1$. Bob announces the result, for
total cost at most $D(M_0)+3b+7$.

For each $(t,q,q',x,m,u)\in\{0,1\}^3\times\FF_P^3$ take rows
$(i,t,q,x,u+p_i(m))$ and columns $(j,1-t,q',m,u+xm+p_j(x))$.
These $8P^3$ blocks contain every one exactly once, since $u$ is
determined. Within each block the table is $M'_0$ for $q\ne q'$
and its complement otherwise. Complementing needs at most one extra
factor coordinate, by subtracting from the all-ones matrix.
Extend the factors by zero outside each block and concatenate,
padding to width $8P^3(4r_0+13)$. The same argument over $\FF$
gives the rank bound.

\paragraph{A lower bound on the fractional cover number.}
Give weight $1/P$ to each one with $i=j$ and zero to all others.
Every row has $P$ such neighbors, so the total weight is $2^L$.
It suffices to bound the weight of a $1$-rectangle $U\times V$
by one. Then the row cover gives equality, and
Lemma~\ref{lem:basic-bounds} forces $D(F)=L+1$.

Call a label $j$ active if it occurs on both sides of this rectangle,
say on $U_j\subseteq U$ and $V_j\subseteq V$. Only these products
contribute. Their endpoints have a common bit $q_j$ since
$M'_0(j,j)=0$. Active labels with the same bit form an independent
set by~\eqref{eq:field-incidence}. Hence there are at most
$2\alpha(M_0)$ active labels.

For each such $j$, the shifts $\tilde y=y+p_j(x)$ and
$\tilde d=d+p_j(m)$ reduce the equation on $U_j\times V_j$ to
$\tilde y+\tilde d=xm$. Two distinct rows have at most one common
column since subtraction gives
$(x_1+x_2)m=\tilde y_1+\tilde y_2$, and $m$ determines $\tilde d$.
Thus one side is a singleton and the other has size at most $P$.
This suffices for a single active label.

With another active label $i\ne j$ the latter bound improves to $c$.
By symmetry suppose $U_j$ is a singleton with coordinates $(x,y)$.
Take a row of $U_i$ with coordinates $(x',y')$. For every column in
$V_j$ add the two equations to eliminate $d$, obtaining
\begin{equation}\label{eq:poly-overlap}
  (p_i+p_j)(m) + (x+x')m + p_j(x)+p_j(x')+y+y' = 0 \quad\text{in }\FF_P.
\end{equation}
The leading term of $p_i+p_j$ has degree between two and $c$, so
\eqref{eq:poly-overlap} has at most $c$ roots. Each determines $d$
uniquely. Thus every contributing product has size at most $c$ and
the total weight is at most $2c\alpha(M_0)/P\le1$.

\paragraph{Distinct neighborhoods and diameter four.}
Fix two distinct vertices on side $t$ and a neighbor label $j$.
For equal labels $i=i'$ and different bits $q$, there is no shared
neighbor. If the bits agree too, subtraction leaves a nontrivial
linear or constant equation in $m$. If $i\ne i'$, the equation has
degree between two and $c$ by~\eqref{eq:poly-overlap}. Thus they
share fewer than their $P$ neighbors of label $j$. Vertices across
parts have disjoint nonempty neighborhoods.

To join opposite vertices $u_0,u_3$ in three steps, write
$u_j=(i_j,t_j,q_j,x_j,y_j)$ with $i_j=(v_j,a_j)$ and alternate
sides. Pick distinct $a',a''$ outside $\{a_0,a_3\}$ and set
$i_2=(v_0,a')$. Taking $i_1=i_2$ makes the three adjacency bits
$1,0,1$, while $i_1=(v_0,a'')$ gives $1,1,1$. Choose the parity
$q_0\oplus q_3$, fixing $q_1,q_2$.

Set $x_2=x_0$ and add the three field equations. The terms
$(x_0+x_2)x_1$ and $p_{i_1}(x_0)+p_{i_1}(x_2)$ cancel. Since
$i_0,i_2$ share their base vertex, the remaining equation is
\[
  (\gamma_{a_0}+\gamma_{a'})x_1^2 = y_0 + y_3 + x_0 x_3 + p_{i_2}(x_3) + p_{i_3}(x_0).
\]
Since $\gamma_{a_0}+\gamma_{a'}\ne 0$ and $x_1\mapsto x_1^2$ is a
bijection on $\FF_{2^b}$, there is a unique solution $x_1\in\FF_P$.
The first two edge equations then determine $y_1$ and $y_2$, and their
sum with the third equation ensures that the last edge also exists.
Thus every pair of vertices in opposite parts has distance at most $3$.
For two vertices in the same part, a first step to any neighbor gives
a walk of length at most $4$ to the other vertex. The vertices
$(i,t,0,x,y)$ and $(i,t,1,x,y)$ share no neighbor. They lie in the
same part, so their distance is even and must be four.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intro-fixed}]
Use $\zeta=\epsilon/16$ in Lemma~\ref{lem:ordered-blocks}.
The side indicators of the partition give integer factors of
width $r_0\le2^{\zeta l}$. Take $b=\ceil{2\zeta l}$ in
Lemma~\ref{lem:exact-field}, so $L=(1+4\zeta)l+O(1)$ and
$c\le\ceil{1/(2\zeta)}+2$. For large $l$ we have $c<P$ and in
the $\NO$ case $2c\alpha(M_0)\le2c\,2^{\zeta l}\le P$. Hence
$C_1^*(F)=2^L$ and $D(F)=L+1$. In the $\YES$ case
$D(F)\le7\zeta l+O(1)<\epsilon L$. In both cases the width is
at most $8P^3(4r_0+13)\le2^{7\zeta l+O(1)}\le2^{\epsilon L}$.
Pad bounded lengths with tautologies if needed. Since $L$ grows
logarithmically, writing $M=F$ and its factors takes polynomial time.
\end{proof}

\begin{remark}[Multiplicative and additive errors and exact decisions]
Fix $a\ge1$ and take $\epsilon<a^{-2}$ in Theorem~\ref{thm:intro-fixed}.
The allowed intervals in the two cases are then disjoint, so producing
any real estimate $\widehat D\in[D(M)/a,aD(M)]$ is $\NP$-hard.

For every fixed $0\le c<1/4$, choose $1-\epsilon>4c$. The gap exceeds
twice the allowed additive error $c\log_2 T$ for $T=2^{2L}$, so this
approximation is also $\NP$-hard. The constant $1/4$ is attained by
the estimate $1+L/2$, whose error is at most $L/2=(\log_2 T)/4$ on
every nonconstant $2^L\times 2^L$ matrix.

On regular bipartite graphs of diameter four, deciding $D(M)\le L$
and deciding $C_1^*(M)<2^L$ are both $\NP$-complete.
Theorem~\ref{thm:intro-fixed} gives hardness since
$C_1^*(M)\le2^{D(M)-1}$ by Lemma~\ref{lem:basic-bounds}.
The first problem has a protocol certificate with at most $2^L$
leaves. For the second an optimal basic feasible solution uses
at most $|M^{-1}(1)|$ positive weights, each with polynomial bit
length by Cramer's rule.
\end{remark}

\subsection{Subspace sampling and the Log-Rank Conjecture}

The incidence construction has a second application. To prove the
Log-Rank Conjecture, it would suffice to prove it for the regular
bipartite graphs of diameter four with distinct neighborhoods and
maximum fractional $1$-cover number. We first convert a large fractional
$0$-cover number into a graph with a small independence number. We then
apply Lemma~\ref{lem:exact-field} and use the rank-halving argument of
Nisan and Wigderson~\cite{nw95}.

\begin{lemma}[Sampling from the dual of a fractional $0$-cover]
\label{lem:subspace-sample}
Let $A$ be a Boolean matrix with $\rank_{\RR}A\le r$ for an integer
$r\ge 2$. For every integer $l\ge 1$ with $2^l\le C_0^*(A)$, there is a
simple graph on $2^l$ vertices whose adjacency matrix $M_0$ satisfies
\[
  \alpha(M_0) < 4r^2,
  \qquad
  \rank_{\RR}M_0 \le r^2 + 2r,
  \qquad\text{and}\qquad
  D(M_0) \le 2 D(A).
\]
More precisely, let $\nu$ be a distribution on $A^{-1}(0)$ assigning
mass at most $2^{-l}$ to each $0$-rectangle of $A$. Draw
$(x_1,y_1),\ldots,(x_{2^l},y_{2^l})$ independently from $\nu$. Join $i$
and $j$ if $A(x_i,y_j)=1$ or $A(x_j,y_i)=1$. With probability at least
$1-2^{-3r^2}$, the resulting graph satisfies all three bounds.
\end{lemma}

\begin{proof}
Normalize an optimal dual weighting for $C_0^*(A)$ to have total mass
one. Since $C_0^*(A)\ge 2^l$, this gives a distribution $\nu$ with the
required property.

We show that every $0$-rectangle lies in one of at most $2^{r^2}$
specified $0$-rectangles. We have $\rank_{\FF_2}A\le\rank_{\RR}A\le r$,
since any $k\times k$ minor of a $\{0,1\}$-matrix with odd determinant
is nonzero over $\RR$. Write $A(x,y)=\langle u_x,v_y\rangle_{\FF_2}$ with
$u_x,v_y\in\FF_2^r$. For a $0$-rectangle $R=X_0\times Y_0$, put
$U=\operatorname{span}_{\FF_2}\{u_x : x\in X_0\}\subseteq\FF_2^r$.
Each $v_y$ with $y\in Y_0$ is orthogonal to $U$. Thus $R$ lies in the
$0$-rectangle
\[
  R_U=\{x : u_x\in U\}\times\{y : v_y\in U^\perp\}.
\]
Every subspace $U\subseteq\FF_2^r$ has a generating set of at most
$r$ vectors in $\FF_2^r$.
Padding a generating list with zeros gives at most $(2^r)^r=2^{r^2}$
possible rectangles $R_U$, each of mass $\nu(R_U)\le 2^{-l}$.

Draw $2^l$ independent pairs $(x_i,y_i)\sim\nu$ and put
$B_{ij}=A(x_i,y_j)$. The adjacency matrix of the sampled graph is
$M_0=B+B^{\mathsf T}-B\circ B^{\mathsf T}$, where $\circ$ denotes the
entrywise product. It is symmetric with zero diagonal since
$A(x_i,y_i)=0$. Evaluating $A(x_i,y_j)$ and $A(x_j,y_i)$ with the
players' roles reversed for the second evaluation gives
$D(M_0)\le 2D(A)$. The matrix $B$ has rank at most $r$ even if some
rows or columns repeat. Expanding $B\circ B^{\mathsf T}$ in products
of rank-one summands gives $\rank_{\RR}M_0\le r+r+r^2$.

If $I\subseteq[2^l]$ is independent in $M_0$, then $A(x_i,y_j)=0$ for
all $i,j\in I$. Hence all $|I|$ draws lie in a single rectangle
$\{x_i:i\in I\}\times\{y_j:j\in I\}\subseteq R_U$ for some subspace
$U\subseteq\FF_2^r$. Set $a=4r^2\ge 16$, so that $a!\ge 2^a$. A union
bound over all $R_U$ and all choices of $a$ draws gives
\[
  \Pr\big[\alpha(M_0)\ge a\big]
  \le 2^{r^2}\binom{2^l}{a}\big(2^{-l}\big)^a
  \le \frac{2^{r^2}}{a!} \le 2^{r^2-4r^2} = 2^{-3r^2}. \qedhere
\]
\end{proof}

\begin{proposition}[The Log-Rank Conjecture at maximum fractional cover]
\label{prop:logrank-equiv}
The following two statements are equivalent.
\begin{enumerate}
\item There is an absolute constant $C$ such that
$D(A)\le C(1+\log_2\rank_{\RR}A)^C$ for every Boolean matrix $A$
(the Log-Rank Conjecture). For the zero matrix the bound is understood
to hold trivially.
\item There is an absolute constant $C'$ such that
$L\le C'(1+\log_2\rank_{\RR}F)^{C'}$ whenever $F$ is the adjacency
matrix of a regular bipartite graph on $2^L$ vertices with diameter
four and distinct neighborhoods and $C_1^*(F)=2^L$.
\end{enumerate}
\end{proposition}

\begin{proof}
The forward implication follows from $D(F)=L+1$ by
Lemma~\ref{lem:basic-bounds}. Conversely, assume (2) and let $A$
be nonconstant. Set $r=\max(2,\rank_{\RR}A)$ and $K=C_0^*(A)$.
After removing repetitions as in Section~\ref{sec:models}, at most
$2^r$ rows remain. Covering zeros by rows gives $l=\floor{\log_2 K}\le r$.

Suppose $l\ge 1$. Lemma~\ref{lem:subspace-sample} gives a graph on
$2^l$ vertices with $\alpha(M_0)<4r^2$ and $\rank_{\RR}M_0\le r^2+2r$.
Apply Lemma~\ref{lem:exact-field} with $b=\ceil{5\log_2(2r)}$. We have
$c=\ceil{l/b}+2\le r+2$ and
$2c\,\alpha(M_0)<8(r+2)r^2\le 32r^5\le 2^b=P$.
The resulting matrix $F$ satisfies $C_1^*(F)=2^L$ and
$\rank_{\RR}F\le r^{O(1)}$. By the second statement,
$\log_2 K<l+1\le L+1\le(\log_2 r)^{O(1)}$. For $l=0$, we already have
$\log_2 K<1$.

We use the rank argument of Nisan and Wigderson~\cite[Section 3]{nw95}.
Every nonempty submatrix $A'$ has a monochromatic rectangle of
relative area at least $\delta=(4rK)^{-1}$. Indeed, if at least
$1/(4r)$ of its entries are zero, restrict the fractional zero cover
and average. Otherwise at least half the rows have zero density at
most $1/(2r)$. In their complement choose at most $r+1$ spanning rows
and discard columns where any spanning row is nonzero. This loses at
most $(r+1)/(2r)\le3/4$ of the columns. All retained entries of $A'$
on those rows and the rows they span are one, giving relative area
at least $1/8\ge\delta$.

For such a rectangle $U\times V$ restrict the row space of $A'$ to
$V$. Its kernel has dimension $\rank A'-\rank A'[\cdot,V]$, and
the image of the rows in $U$ has dimension at most one. Thus
\[
 \rank A'[U,\cdot]+\rank A'[\cdot,V]\le\rank A'+1.
\]
Delete the rows or columns giving the smaller rank and repeat on
the remainder. Each deletion removes at least a $\delta$ fraction
of the current area, initially at most $2^{2r}$, so $O(r/\delta)$
steps suffice.

Each player sends the first deletion containing their index or a
null symbol. The earlier deletion identifies a subproblem containing
the input, at a cost of $O(\log_2(rK))$ bits. Its rank excess over
one has at least halved. After $O(\log_2 r)$ stages the rank is at
most one, so there is at most one distinct nonzero row and constant
communication suffices. The total is
$O(\log_2 r\cdot\log_2(rK))\le(\log_2 r)^{O(1)}$ bits.
\end{proof}

Applying Lemmas~\ref{lem:subspace-sample} and~\ref{lem:exact-field} to
Pabbaraju's graphs~\cite[Theorem 3]{pab26} gives an unconditional
quadratic separation between communication depth and log-rank within
this class.

\begin{corollary}[Quadratic separation at maximum depth]\label{cor:pab-sharp}
For infinitely many $L$, there is a regular bipartite graph on $2^L$
vertices with diameter four and distinct neighborhoods whose
$2^L\times 2^L$ adjacency matrix $F$ satisfies $C_1^*(F)=2^L$ and
$D(F)=L+1$. The same matrix satisfies
$\log_2\rank_{\FF}F=O(\sqrt{L})$ simultaneously over all fields $\FF$.
\end{corollary}

\begin{proof}
For infinitely many $n$, Pabbaraju~\cite[Theorem 3]{pab26} gives a
simple graph $G_n$ on $|V|=2^{\Theta(n^2)}$ vertices with
$\chi(G_n)=2^{\Omega(n^2)}$ whose edges partition into $2^{O(n)}$
bicliques. Taking both orientations of
each biclique gives a $\{0,1\}$-factorization of the adjacency matrix
$A$ of width $r=2^{O(n)}$ valid over every field $\FF$.

The diagonal entries of each $0$-rectangle of $A$ correspond to an
independent set. An optimal fractional $0$-cover therefore gives a
fractional coloring, and greedy removal gives
$\chi(G_n)\le\ceil{C_0^*(A)(1+\ln|V|)}$. Together with the row cover,
this implies $l:=\floor{\log_2 C_0^*(A)}=\Theta(n^2)$.

Choose a successful sample in Lemma~\ref{lem:subspace-sample}. Since
the factorization of $A$ is integral, the same expansion of
$M_0=B+B^{\mathsf T}-B\circ B^{\mathsf T}$ gives an integer factorization
of width $r^2+2r=2^{O(n)}$ valid over every field $\FF$.
Apply Lemma~\ref{lem:exact-field} with $b=\ceil{5\log_2(2r)}=O(n)$ as
in the preceding proof. We obtain $L=l+2b+4=\Theta(n^2)$,
$C_1^*(F)=2^L$, $D(F)=L+1$, and
$\log_2\rank_{\FF}F\le O(n)=O(\sqrt{L})$ over all fields $\FF$.
\end{proof}

\section{Constructing protocols of cubic depth}\label{sec:algorithm}

We prove Theorem~\ref{thm:intro-algo} in two steps. A large monochromatic
rectangle lets us reduce rank at modest communication cost
(Section~\ref{sec:factor-halving}). The difficulty is finding such a
rectangle quickly. We give a randomized search in Section~\ref{sec:rand-algo}
and a deterministic one in Sections~\ref{sec:search-setup}--\ref{sec:averaging}.
Section~\ref{sec:linear-time} shows how to learn the factorization
needed for the search in linear word time.
\subsection{Normalized factorizations, rank reduction, and polynomial time}
\label{sec:factor-halving}

If $D(M)\le s$ with $s\ge1$, then $\rank M\le2^s$ and
$\rank\overline M\le r:=2^s+1$ by Lemma~\ref{lem:basic-bounds}.
A \emph{factored input} gives $M(x,y)=u_x^{\mathsf T}v_y$ by two
lists of rational vectors of width $r_0\le2^s$ with $B$ bits per
coordinate. Appending a constant coordinate and negating one list
on the old coordinates gives a factorization of
$\overline M=\mathbf1\mathbf1^{\mathsf T}-M$ of width $r_0+1$.
\begin{lemma}[Factor normalization]\label{lem:norm-factor}
Given a Boolean matrix $R$ on $X\times Y$ with $|X||Y|\le T$ by rational
factors of width $r_1\ge1$ and coordinate bit length $B$, one can
compute in $(|X|+|Y|)\poly(r_1,B,\log T)$ bit operations a factorization
\begin{equation}\label{eq:norm-factor}
  R_{xy} = a_x^{\mathsf T} b_y,
  \qquad
  a_x\in\QQ^{r_1},\quad \|a_x\|_\infty\le 2,
  \qquad
  b_y\in\{0,1\}^{r_1}.
\end{equation}
All coordinates of the vectors $(a_x)_{x\in X}$ share an integer
denominator of $O(r_1\log r_1)$ bits.
\end{lemma}

\begin{proof}
Take $v=\rank R$. The zero case is immediate. By exact elimination
choose bases from the two lists. Their table of inner products has
rank $v$, since its rows and columns span all the others. It therefore
suffices to find an invertible $v\times v$ submatrix $R[I,J]$ in
this small table.

Write $R[x,J]=\alpha_x^{\mathsf T}R[I,J]$. If $|\alpha_{xi}|>2$,
replace row $i$ of the basis by $x$. Multilinearity shows that this
more than doubles $|\det R[I,J]|$, initially at least one and at most
$v^{v/2}$ by Hadamard's inequality. Thus $O(r_1\log r_1)$ scans
suffice. The final coefficients express the full rows as well, since
$J$ spans the column space. Their common denominator divides
$|\det R[I,J]|$. Pad $\alpha_x$ and $R[I,y]$ with zeros to width
$r_1$ to get~\eqref{eq:norm-factor}.
\end{proof}

For any product distribution, some leaf of a depth-$s$ protocol
has mass at least $2^{-s}$, hence at least that mass on each side.
To find a large rectangle of either color we search for zeros in
both $M$ and $\overline M$. We can afford a quadratic loss in the
exponent of the side mass.
\begin{lemma}[Deterministic two-sided rectangle search]\label{lem:two-sided-search}
Let $X,Y$ be nonempty finite sets with $|X||Y|\le T$, and let
$R\in\{0,1\}^{X\times Y}$ be given by normalized factor
lists~\eqref{eq:norm-factor} of width $r=2^s+1$ with a common row
denominator of $O(r\log r)$ bits as in Lemma~\ref{lem:norm-factor}.
Let $\mu_1$ on $X$ and $\mu_2$ on $Y$ be rational probability
distributions with common denominators of $O(\log T+s)$ bits.
For an explicit bound $b_s=O(s^2)$,
a deterministic algorithm uses
$(|X|+|Y|)\,2^{O(s^3)}\polylog T$ bit operations to do one of the following.
\begin{enumerate}
\item Find subsets $U\subseteq X$ and $V\subseteq Y$ such that
$R_{xy}=0$ for every $(x,y)\in U\times V$, with $\mu_1(U)\ge 2^{-b_s}$
and $\mu_2(V)\ge 2^{-b_s}$.
\item Certify that no $0$-rectangle $X^*\times Y^*$ of $R$ satisfies
both $\mu_1(X^*)\ge 2^{-s}$ and $\mu_2(Y^*)\ge 2^{-s}$.
\end{enumerate}
\end{lemma}

We prove this lemma in Sections~\ref{sec:search-setup}--\ref{sec:averaging}.
We first convert the search into a protocol by Lov\'asz's rank
argument~\cite{lovasz90,ls09}.
\begin{lemma}[Protocol assembly via rank reduction]\label{lem:rank-halving}
Assume Lemma~\ref{lem:two-sided-search}. Let $M$ be an $m\times n$
Boolean matrix ($T=mn$) given by a factorization of width at most $2^s$
and coordinate bit length $B$. A deterministic algorithm either
constructs a protocol for $M$ of depth $O(s(b_s+s))=O(s^3)$ or certifies
that $D(M)>s$. It uses $(m+n)\,2^{O(s^3)}\poly(B,\log T)$ bit operations.
\end{lemma}

\begin{proof}
Normalize the factors of $M$ and $\overline M$. Remove duplicate rows
by sorting their restrictions to the pivot columns, and similarly for
columns. Keep the representative maps. The reduced table $M'$ has
area $T'$ with $\ln T'<2^{s+1}$ by Section~\ref{sec:models}.

Consider a subproblem on $X_0\times Y_0$ of rank $v$. If $v<6$, Alice
can name her local row class in five bits, since there are at most
$2^v\le32$ classes, and Bob returns the answer. For $v\ge6$ consider a
monochromatic rectangle $U\times V$. Call $U\times Y_0$ and
$X_0\times V$ its row and column \emph{strips}. Restricting the row
space to $V$ maps the rows in $U$ to a space of dimension at most
one. As in the proof of Proposition~\ref{prop:logrank-equiv},
\[
  \rank M'[U,Y_0]+\rank M'[X_0,V]\le v+1.
\]
One strip therefore has rank at most $(v+1)/2\le3v/4$.

We now make an ordered list of \emph{proposals}, each a set of rows
or columns to delete. Start with the whole subproblem and continue
while the remaining table has rank at least six and greater than
$3v/4$. Apply Lemma~\ref{lem:two-sided-search} to both colors on the
remaining table with uniform side distributions. If both searches
fail, the leaf argument proves $D(M)>s$. Keep both failures for
Section~\ref{sec:linear-time} and stop.

Otherwise each side of the rectangle occupies a fraction at least
$\gamma=2^{-b_s}$ of its current side. Compute both strip ranks by
elimination on the factor lists in $(|X_0|+|Y_0|)\poly(r)$ operations.
Propose and delete a side whose strip has rank at most $3v/4$.
The remaining area drops by a factor at most $1-\gamma$, so the
number of proposals is $P\le1+\gamma^{-1}\ln T'\le1+2^{b_s+s+1}$.

Each player sends the first proposal containing their label, or a
null symbol. This costs $2\ceil{\log(P+1)}=O(b_s+s)$ bits. At the
earlier reported index neither label has yet been deleted, so the
players can recurse on that proposal's strip. If both symbols are
null, they recurse on the final remainder. Each child has rank at
most $3v/4$ or is a base case. There are $O(s)$ stages and
$2^{O(s^3)}$ tree nodes. Summing the per-node costs gives the claimed
time bound.
\end{proof}

\begin{remark}[Deterministic $\poly(T)$ time on explicit tables]
Remove repetitions using binary tries. Treat constant tables and a
single remaining row or column as in Section~\ref{sec:models}. Otherwise,
let $w\ge2$ be the smaller remaining dimension. Try $s=1,2,\ldots$
in order. While $2^{Cs^3}\le\sqrt w$, with $C$ bounding the exponent
in Lemma~\ref{lem:rank-halving}, exact elimination tests $\rank M\le2^s$
and gives factors if the test passes. Thus elimination and the lemma
take polynomial time. Above this cutoff use the index protocol, which
costs $1+\ceil{\log w}=O(s^3)$ bits. A failure at a smaller threshold
certified that the optimum was larger, so the returned depth is
$O(D(M)^3)$.
\end{remark}

\subsection{Basis cleaning and the randomized rank-refined algorithm}
\label{sec:rand-algo}

To turn an almost-zero rectangle into a zero rectangle, it suffices
to choose a basis among rows with few ones and remove every column
with a one in a basis row. We call this \emph{basis cleaning}.
\begin{lemma}[Basis cleaning of sparse conflict sets]\label{lem:sparse-clean}
Let $R\in\{0,1\}^{X\times Y}$ be given by normalized factor
lists~\eqref{eq:norm-factor} of width $r_1\ge1$. Set $\delta=1/(32r_1)$.
\begin{enumerate}
\item \emph{Two distributions.} Let $\nu_1$ on $X$ and $\nu_2$ on $Y$
be probability distributions. Suppose
\[
  \sum_{x\in X,y\in Y}\nu_1(x)\nu_2(y)R_{xy}\le 2\delta.
\]
In $O((|X|+|Y|)r_1^3)$ arithmetic operations one can find
$U'\subseteq X$ and $V'\subseteq Y$ with $\nu_1(U')\ge 3/4$,
$\nu_2(V')\ge 3/4$, and $R_{xy}=0$ for every $(x,y)\in U'\times V'$.
\item \emph{A list of entries.} Let $(x_1,y_1),\ldots,(x_q,y_q)\in X\times Y$
be a list of $q\ge1$ entries with $q^{-2}\sum_{i,j=1}^q R_{x_i y_j}\le 2\delta$.
In $O(q r_1^3)$ arithmetic operations one can find $I\subseteq[q]$ of size
$|I|\ge q/2$ such that $\{x_i:i\in I\}\times\{y_j:j\in I\}$ is a
$0$-rectangle of $R$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1) compute $b_{\rm avg}=\sum_y\nu_2(y)b_y\in\RR^{r_1}$ and keep
the rows $U'$ with $a_x^{\mathsf T}b_{\rm avg}\le8\delta$. By Markov's
inequality their mass is at least $3/4$. Choose a basis among the
remaining $a_x$ by elimination. Discard each column having a one in
some basis row. At most $8r_1\delta=1/4$ of the column mass is lost.
The surviving columns vanish on the basis, hence on all of $U'$.

For (2) apply (1) to the empirical row and column distributions,
counting repetitions. At least $3q/4$ positions survive on each side.
Their intersection gives the required $q/2$ positions.
\end{proof}

We apply this lemma to a sample after using the following result to
find a set with few conflicts.
\begin{lemma}[Song's sparse-subgraph lemma {\cite[Lemma 4.5, eq.\ (16)]{song26}}]
\label{lem:song}
Let $A\ge 2$ and $t,h\ge 1$ be integers. Let $G$ be a simple undirected
graph on $A$ vertices with independence number $\alpha(G)\ge 2^{-t}A$.
In time $A^{O(t)}+O(\log h)$ a deterministic algorithm finds a nonempty
set $U\subseteq V(G)$ such that
\[
  |U| \ge 2^{-(8h+27)(t+2)} A
  \qquad\text{and}\qquad
  \frac{2|E(G[U])|}{|U|^2} \le 2^{-h}.
\]
\end{lemma}

\begin{proposition}[Randomized rank-refined protocol construction]
\label{prop:rand-refined}
Given an explicit $m\times n$ Boolean matrix $M$ ($T=mn$, $N=m+n$)
and an integer $s\ge 1$, a randomized algorithm uses $O(T)$ word-RAM
operations plus $N\,2^{O(s^2\log\rank M)}\polylog T$ bit operations.
It either returns a deterministic protocol for $M$ of depth
$O(s\log^2\rank M)$ or reports failure. If $D(M)\le s$, it returns a
protocol with probability at least $2/3$. It never returns an invalid
protocol.
\end{proposition}

\begin{proof}
Scan $M$ and remove repetitions as above, retaining the representative
maps. Write $M'$ for the reduced $m'\times n'$ table, $T'=m'n'$ and
$N'=m'+n'$. Return immediately for constant or one-dimensional tables.
Let $r_0=\rank M'=\rank M\ge1$, unknown to the algorithm.

\paragraph{Step 1. Learning the factors.}
Set $b=2^{\ceil{\log(100(2^s+1)^2)}}$. If $n'\le b$, use exact
elimination on $M'$ up to rank $2^s$. Otherwise choose independently
for each column $y$ a uniform bucket in $[b]$ and a uniform sign.
Let $S$ be the $n'\times b$ matrix whose row $y$ has this sign in
the chosen bucket and zeros elsewhere. Compute $M'S$ by adding each
signed entry to its bucket, using $O(T')$ word operations. In this
case perform elimination on $M'S$.

Report failure if the rank found exceeds $2^s$. Otherwise the $v$
basis rows found index independent rows $I$ of $M'$, since right
multiplication preserves dependence. Choose pivot columns $J$ for
these rows and form the candidate
$\widehat M=M'[\cdot,J]M'[I,J]^{-1}M'[I,\cdot]$.
Report failure if $v<\log\max(m',n')$ or if the candidate is not
Boolean. For the latter test compute
$\sum_y(\widehat M_{xy}^2-\widehat M_{xy})^2$ for each $x$ by summing
the column tensor powers of degrees $2,3,4$ once and contracting them
with each row. Every sum must vanish. The work after the scan,
including elimination, is $N'\poly(b,\log T)=N'2^{O(s)}\polylog T$
bit operations.

If $D(M)\le s$, then $r_0\le2^s$. Exact elimination recovers $M'$.
In the case $n'>b$, let $U$ have orthonormal columns spanning the row
space of $M'$ and write $u_y$ for its rows. In the squared Frobenius
norm below, independence of the signs leaves only coincident and
reversed pairs, each with collision probability $1/b$. Hence
\[
 \E\|U^{\mathsf T}SS^{\mathsf T}U-I_{r_0}\|_F^2
  =\frac1b\sum_{y\ne y'}\big(\|u_y\|_2^2\|u_{y'}\|_2^2
                         +(u_y^{\mathsf T}u_{y'})^2\big)
  \le\frac{r_0^2+r_0}{b}\le0.02.
\]
Rank loss forces the norm to be at least one. Thus with probability
at least $0.98$, $v=r_0$, interpolation recovers $M'$ and both checks
pass by Section~\ref{sec:models}.

\paragraph{Step 2. Finding rectangles in samples.}
Run the following procedure on $\widehat M$. We analyze success when
$\widehat M=M'$ and $D(M)\le s$. On every execution $v\le r_0$ and
the size check gives $\ln T'\le 2v\ln 2$. Put $r_1=v+1$ and
$\ell=\ceil{\log(v+2)}\in[2,s+1]$. Normalize both colors to width
$r_1\le2^\ell$ and use the rank reduction of Lemma~\ref{lem:rank-halving}.
Number proposals consecutively across the whole tree. For proposal
$j\ge1$ put
\[
  \zeta = 2^{-2-(8\ell+67)(s+2)},
  \qquad
  a_j = \ceil{16\zeta^{-2}\big(r_1(r_1+1)+\ceil{\log(100(j+1)^2)}\big)}.
\]
From the remaining rows and columns draw $a_j$ of each, independently
and uniformly with replacement. Use fresh bits and rejection sampling
from the next power of two. Allow $\ceil{\log(200a_j(j+1)^2)}$ attempts
per draw, for total timeout probability at most $(100(j+1)^2)^{-1}$.

Choose a majority color $b$ in the sampled grid of $\widehat M$. Form
the conflict graph $G$ on the $A\ge a_j^2/2$ positions of that color,
keeping repetitions as distinct positions. If $D(\widehat M)\le s$,
a protocol partitions them into at most $2^s$ independent sets.
Apply Lemma~\ref{lem:song} with $t=s$ and $h=\ell+5$. Fail if the call
exceeds its $a_j^{O(s)}$ time bound or the returned set $U$ fails
either guarantee. Put $R=\widehat M$ for $b=0$ and
$R=\overline{\widehat M}$ for $b=1$. Each conflict contributes at
most twice, so
\[
 |U|^{-2}\sum_{u,u'\in U}R_{x_u y_{u'}}
 \le 2|E(G[U])|/|U|^2\le2^{-(\ell+5)}\le1/(32r_1).
\]
By Lemma~\ref{lem:sparse-clean}(2), at least $|U|/2\ge\zeta a_j^2$
positions lie in one $b$-rectangle. Enlarge it to a maximal such
rectangle in the remaining table by taking all common $b$-columns
of these rows, then all common $b$-rows of those columns. Each step
takes a basis of one side and a scan of the other. Each side now
contains at least $\zeta a_j$ sampled labels, counting multiplicity.

A nonempty maximal rectangle is determined by a basis of at most $r_1$
row factors for the chosen color. They determine all common columns,
which in turn determine all rows. Since $m'\le2^v$, there are at
most $2^{r_1(r_1+1)}$ choices per color. Condition on the history
before proposal $j$. A fixed side of relative size less than $\zeta/2$
gets at least $\zeta a_j$ hits with probability at most
$e^{-a_j\zeta^2/2}$ by Hoeffding's inequality for the uncapped draws.
Check the actual fractions on both sides and fail if either is less
than $\zeta/2$. A union bound over both colors and both sides gives
failure probability at most
$4\cdot2^{r_1(r_1+1)}e^{-a_j\zeta^2/2}\le(100(j+1)^2)^{-1}$.

Summing the two sampling error bounds over all $j\ge1$ gives less than
$1/12$. Each accepted proposal reduces the area by a factor at most
$1-\zeta/2$, so a stage uses at most
$1+2\zeta^{-1}\ln T'=2^{O(s\ell)}$ proposals and $O(s\ell)$ bits.
There are $O(\ell)$ stages since the candidate has rank at most $v$.
The depth is $O(s\ell^2)$ and the entire tree uses
$2^{O(s\ell^2)}\le2^{O(s^2\ell)}$ proposals, even off the promise.
Thus $a_j=2^{O(s\ell)}$, Song's algorithm takes $2^{O(s^2\ell)}$
time, and the other work per proposal costs at most
$N'2^{O(s^2\ell)}\polylog T$ bit operations. Since $v\le r_0$,
$\ell=O(\log r_0)$ on every run.

Finally check the protocol against all $T'$ entries of $M'$ in one
$O(T')$-word scan of the leaf rectangles, as in
Proposition~\ref{prop:online-pivots} below. When $s^2\ell\le\log T$,
$O(\log T)$-bit words suffice to address the protocol. Otherwise
$T<2^{s^2\ell}$ and the bit bound absorbs the entire scan.
Report failure on any disagreement.
This check rules out an incorrect output on every input.
Under the promise the total failure probability is below $0.02+1/12<1/3$.
\end{proof}

\subsection{Projected second moments and odd-power separation}
\label{sec:search-setup}

We return to Lemma~\ref{lem:two-sided-search}. We can afford only
linear dependence on the number of labels, so we cannot even write
down all pairwise correlations. Instead we project them onto the
space of the factors in~\eqref{eq:norm-factor}. Each trial either
finds a rectangle by basis cleaning or moves our estimates closer
to every rectangle of the required mass. To choose a direction we
will search recursively with larger mass targets.

Write $W=W_1\sqcup W_2=X\sqcup Y$, $N_0=|W|$ and $d=1+2r$,
where $r=2^s+1$. Embed the factors in $\QQ^d$ as
$\phi_x=(0,a_x,0)$ and $\phi_y=(0,0,b_y)$, so
$\|\phi_i\|_\infty\le2$. Reserve the first coordinate, with unit
vector $e$, for marginal probabilities. Let $J$ exchange the two
$r$-blocks and kill $e$. Then $J$ is symmetric with trace zero and
operator norm one. The conflict indicator
$H_{ij}=\phi_i^{\mathsf T}J\phi_j$ vanishes within either side and
equals $R_{xy}$ on a cross pair $x,y$.

A call specifies distributions $\mu_c$ on $W_c$ and required masses
$\alpha_c\ge2^{-s}$, initially $2^{-s}$ on both sides. A \emph{valid
target} $z\in\{0,1\}^W$ selects a conflict-free set of mass at least
$\alpha_c$ under each $\mu_c$, equivalently a zero rectangle with
these side masses. If either target exceeds one, return failure.
Otherwise set
\[
  a_c = 0.99\alpha_c,
  \quad
  a = \min(a_1,a_2),
  \quad
  \delta = \frac{1}{32r},
  \quad
  \lambda = \frac{\delta a^2}{1000 d},
  \quad
  \eta = \frac{\lambda}{2d},
  \quad
  K = \frac{64 d}{\lambda a^2},
\]
where $\lambda$ regularizes a matrix inverse, $\eta$ sets the
separation margin, and $K$ bounds the correlations below. The
assumption $\alpha_1,\alpha_2\ge 2^{-s}$ gives $K=2^{O(s)}$ and
$\eta^{-1}=2^{O(s)}$. Give the two sides equal mass by setting
$\omega_i=\mu_c(i)/2$ for $i\in W_c$.

\paragraph{Measuring progress.}
Start the estimates $(m^{\mathrm{raw}},P)$ of $(z,zz^{\mathsf T})$
at zero. Measure squared distance on the support of $\omega$ using
\[
 \|(\Delta,V)\|^2=\sum_i\omega_i\Delta_i^2+
                 \sum_{i,j}\omega_i\omega_j V_{ij}^2 .
\]
The initial squared distance is at most two. Each update to $P$ has
rank at most $d$, so we store only the two $N_0\times d$ factors of
each increment.

Round $m^{\mathrm{raw}}\in[0,1]^W$ to $m$ on a dyadic mesh of step
at most $\eta/(10\sqrt d\,B_{\max})$. We use the coefficient bound
$B_{\max}=K^{24k_0+16}=2^{O(s^2)}$ proved in
Section~\ref{sec:averaging}, with $k_0$ specified before
Lemma~\ref{lem:even-moments}. If $\sum_{i\in W_c}\mu_c(i)m_i
<0.995\alpha_c$ on either side, set $\Delta_i=-2\indic{i\in W_c}$
and $V=0$. For every valid $z$ the inner product of this direction
with the error $(m^{\mathrm{raw}}-z,P-zz^{\mathsf T})$ is at least
$0.005\alpha_c-\eta/10\ge\eta/2$, allowing for rounding.
If both tests pass, keep $U_c=\{i\in W_c : m_i\ge a_c\}$ on each
side. Since $m_i\le 1$ and $a_c=0.99\alpha_c$, the tests give
$\mu_c(U_c)\ge 0.005\alpha_c$. Let $p$ be the equally weighted
mixture of the conditional distributions $\mu_1|_{U_1}$ and
$\mu_2|_{U_2}$. For $i\in W_c$ this means
\[
  e'_i=\frac{\indic{i\in U_c}}{\mu_c(U_c)},\qquad
  p_i=\omega_i e'_i=\frac{\mu_c(i)\indic{i\in U_c}}{2\mu_c(U_c)}.
\]
On $\supp(p)$ we have $m_i\ge a$. With $\bar\phi=\sum_i p_i\phi_i$,
one scan gives the conflict density
\[
 \sum_{i,j}p_ip_j H_{ij}=\bar\phi^{\mathsf T}J\bar\phi
   =\tfrac12\E_{\mu_1|_{U_1}\times\mu_2|_{U_2}}[R].
\]
If this is at most $\delta$, Lemma~\ref{lem:sparse-clean}(1)
returns a zero rectangle with mass at least
$3\mu_c(U_c)/4\ge(0.005/2)\alpha_c$ on each side. Stop in this case.

\paragraph{Separating the trial from valid targets.}
Suppose the density exceeds $\delta$. Project the target and the
trial onto the factors using
\[
 y(z)=e+\sum_jp_j\phi_jz_j,\quad
 C_i^*(z)=z_i y(z),\quad
 C_i^{\mathrm{raw}}=m_i^{\mathrm{raw}}e+\sum_jp_jP_{ij}\phi_j.
\]
The last expression gives $C_i^*(z)$ at $(z,zz^{\mathsf T})$.
Contract the second factor of each increment of $P$ against
$p_j\phi_j$ in a single scan. Every $C_i^*(z)$ lies in $[-2,2]^d$,
so clip the raw vectors to this box, then round to the preceding
mesh to obtain $C_i$ with $C_{i0}=m_i$. Unless a recursive call
finds a rectangle, we will construct an affine functional
$\mathcal L(C')=\gamma_0+\sum_i p_i L_i^{\mathsf T}C'_i$ with
$\|L_i\|_2\le B_{\max}$ such that
\begin{equation}\label{eq:trial-sep}
  \mathcal L(C^*(z)) \le 0\quad\text{for every valid target }z,
  \qquad\text{and}\qquad
  \mathcal L(C) \ge \eta.
\end{equation}
Undoing the rounding loses at most $\eta/10$ by Cauchy--Schwarz.
To undo clipping, discard any coefficient whose contribution
decreases on restoring the raw coordinate. For instance, if the raw
coordinate exceeds $2$, such a coefficient is negative. Since the
target coordinate is at most $2$, the discarded term contributed
nonpositively to the separation. The lower endpoint is symmetric.
The remaining coefficients $\wt L_i$ therefore give
$\sum_i p_i\wt L_i^{\mathsf T}(C_i^{\mathrm{raw}}-C_i^*(z))\ge0.9\eta$.
Expanding with $p_i=\omega_i e'_i$ gives the direction
\begin{equation}\label{eq:descent-dir}
  \Delta_i = e'_i \wt L_{i0},
  \qquad
  V_{ij} = e'_i e'_j \wt L_i^{\mathsf T}\phi_j
\end{equation}
of rank at most $d$ in the matrix component. Its inner product with
the error in the fixed $\omega$-norm is at least $\eta/2$, even
though $p$ changes between trials.

For either direction let $B_{\mathrm{tr}}=2^{O(s^2)}$ bound its
norm as in Section~\ref{sec:averaging}. Subtract $\tau(\Delta,V)$,
where $\tau=\eta/(2B_{\mathrm{tr}}^2)$, then project the marginals
back to $[0,1]^W$. The squared distance to each valid target drops
by at least $\tau\eta-\tau^2 B_{\mathrm{tr}}^2=\eta^2/(4B_{\mathrm{tr}}^2)$.
After more than $8B_{\mathrm{tr}}^2/\eta^2$ such steps the total
drop exceeds two, certifying that no valid target exists.

\paragraph{The projected second-moment matrix and correlation kernel.}
For a first set of separating inequalities, consider the affine matrix
\[
  Q(C') = e\left(e + \sum_i p_i\phi_i C'_{i0}\right)^{\!\mathsf T}
        + \sum_i p_i \phi_i (C'_i)^{\mathsf T}.
\]
At a valid target $Q(C^*(z))=y(z)y(z)^{\mathsf T}$, a symmetric
positive semidefinite matrix. Its product with $J$ has trace
$\sum_{i,j}p_i p_j z_i z_j H_{ij}=0$. Thus for $Q=Q(C)$ and
$G=(Q+Q^{\mathsf T})/2+\lambda I_d$ we test
\begin{equation}\label{eq:elem-checks}
  \max_{a,b\in\{0,\ldots,d-1\}} |Q_{ab}-Q_{ba}| \le \frac{\lambda}{d},
  \qquad
  |\tr(JQ)| \le \lambda,
  \qquad
  G \succeq \frac{\lambda}{2} I_d.
\end{equation}
A violation of symmetry or the trace bound, with the appropriate
sign, gives~\eqref{eq:trial-sep} with margin at least $\lambda/d$.
For the last test use symmetric elimination on $G-\lambda I_d/2$.
Eliminate positive diagonal pivots by Schur complements. A negative
diagonal gives a negative direction, as does a nonzero off-diagonal
between zero diagonals, using a signed sum of two unit vectors. Lift
the direction through each pivot by minimizing in the eliminated
coordinate. On failure we thus obtain rational $v$ with
$\|v\|_\infty=1$ and $v^{\mathsf T}Gv<(\lambda/2)\|v\|_2^2$.
Take $\mathcal L(C')=-v^{\mathsf T}Q(C')v$, nonpositive at every
target and greater than $\lambda/2$ at $C$.

If the tests pass, define on $\supp(p)$
\[
  u_i = \frac{C_i}{m_i},
  \qquad
  v_i = (1+\lambda) G^{-1} u_i,
  \qquad
  t_{ij} = u_i^{\mathsf T} v_j = (1+\lambda) u_i^{\mathsf T} G^{-1} u_j.
\]
Put $\hat e=G^{1/2}e/\sqrt{1+\lambda}$ and
$\tilde u_i=\sqrt{1+\lambda}\,G^{-1/2}u_i$. Since
$e^{\mathsf T}Ge=1+\lambda$ and $e^{\mathsf T}u_i=1$, $\hat e$
is a unit vector and $\tilde u_i$ projects to $\hat e$ on its line.
Writing $\tilde u_i=\hat e+\tilde u_i^\perp$ gives
\begin{equation}\label{eq:gram-decomp}
  t_{ij} = \tilde u_i^{\mathsf T}\tilde u_j = 1 + (\tilde u_i^\perp)^{\mathsf T}\tilde u_j^\perp.
\end{equation}
Thus $(t_{ij})$ and $(D'_{ij}):=(t_{ij}-1)$ are both Gram matrices.
By Schur's product theorem, their entrywise powers $(t_{ij}^h)$ and
$((D'_{ij})^h)$ are positive semidefinite for $h\in\NN$.

\begin{lemma}[Projected conflict trace bound]\label{lem:proj-conflict}
If the three tests in~\eqref{eq:elem-checks} pass, then
\[
  \sum_{i,j} p_i p_j m_i m_j H_{ij} t_{ij}
  = (1+\lambda)\tr\!\big(J Q G^{-1} Q^{\mathsf T}\big)
  \le 18 d\lambda.
\]
\end{lemma}

\begin{proof}
Expand the trace using $Je=0$ and
$m_i m_j t_{ij}=(1+\lambda)C_i^{\mathsf T}G^{-1}C_j$ to get the
identity. Write $E=Q-G=(Q-Q^{\mathsf T})/2-\lambda I_d$.
By~\eqref{eq:elem-checks}, $\|Q-Q^{\mathsf T}\|_F\le\lambda$,
so $\|E\|_{\op}\le1.5\lambda$ and $\|G^{-1}\|_{\op}\le2/\lambda$.
It follows that
\[
 \|QG^{-1}Q^{\mathsf T}-G\|_{\op}
 =\|E+E^{\mathsf T}+EG^{-1}E^{\mathsf T}\|_{\op}
 \le 3\lambda+(1.5\lambda)^2(2/\lambda)=7.5\lambda.
\]
Since $|\tr(JG)|=|\tr(JQ)|\le\lambda$ and $\|J\|_{\op}=1$,
the trace expression is at most
$(1+\lambda)(\lambda+7.5d\lambda)\le18d\lambda$.
\end{proof}

The trace bound makes the average correlation on conflicting pairs
small. After centering at one, this forces large even moments.
Write $\beta=\sum_i p_i m_i\ge a$ and
$A_h=\sum_{i,j}p_i p_j m_i m_j t_{ij}^h$.
We will use degrees starting at $k_0=16\ceil{\log(2/(\delta a^2))}=O(s)$.

\begin{lemma}[Growth of even correlation moments]\label{lem:even-moments}
Suppose $\sum_{i,j}p_i p_j H_{ij}>\delta$ and the tests
in~\eqref{eq:elem-checks} pass. Then $A_h\ge\beta^2\ge a^2$ for every
even $h\ge0$. For even $k\ge k_0$, the ratios
$L_k:=\sqrt{A_k/A_{k-2}}$ are nondecreasing in $k$ and satisfy
$1.6\le L_k\le K$.
\end{lemma}

\begin{proof}
Draw $i,j$ independently with probabilities $p_i m_i/\beta$.
Write $H,t,D'$ for the entries drawn. For $\sigma=\Pr(H=1)$
we have $\beta^2\sigma>\delta a^2$, since $m_i\ge a$ on $\supp(p)$.
By Lemma~\ref{lem:proj-conflict},
$\E[D'\mid H=1]\le18d\lambda/(\beta^2\sigma)-1<-0.9$.
For even $j$, Jensen's inequality gives
$\E[(D')^j]\ge\sigma(0.9)^j$. For odd $j$ the expectation is
nonnegative by~\eqref{eq:gram-decomp}.

Expand $A_h/\beta^2=\E[(1+D')^h]$. The constant term gives the
first bound. Keeping all even terms for $k\ge k_0$ gives
\[
  A_k/\beta^2\ge\frac12\sigma\big((1.9)^k+(0.1)^k\big)
  \ge\frac12\delta a^2(1.9)^k\ge 2^{-k/16}(1.9)^k\ge 1.6^k.
\]
By Cauchy--Schwarz, $A_{k-2}^2\le A_{k-4}A_k$ for even $k\ge4$.
Thus consecutive even-moment ratios are nondecreasing. Their product
telescopes from $A_0=\beta^2$, so $L_k\ge(A_k/\beta^2)^{1/k}\ge 1.6$.
Finally $\|u_i\|_2\le 2\sqrt{d}/a$ and $\|G^{-1}\|_{\op}\le 2/\lambda$
give $|t_{ij}|\le(1+\lambda)(4d/a^2)(2/\lambda)\le 64d/(\lambda a^2)=K$.
Hence $L_k\le K$.
\end{proof}

\paragraph{Separating with an odd power.}
Fix even $k\ge k_0$ and put $\ell=k-1$. Suppose the searches in
Section~\ref{sec:averaging} show, for $h=k-2,k$ and every valid $z$,
\begin{equation}\label{eq:two-even-bounds}
  \sum_{i,j} p_i p_j z_i z_j t_{ij}^h \le 1.2 L_k^{1/2+1/64} A_h.
\end{equation}
Since $t_{ij}^{\ell}=t_{ij}^{(k-2)/2}t_{ij}^{k/2}$, Cauchy--Schwarz
and $L_k\ge 1.6$ give
\[
  \sum_{i,j} p_i p_j z_i z_j t_{ij}^{\ell}
  \le 1.2 L_k^{1/2+1/64}\sqrt{A_{k-2}A_k}
  = 1.2 L_k^{-31/64} A_k < 0.96 A_k.
\]
To compare this bound to the trial, keep $G$ and the correlations
fixed and write $b_i=G^{-1}C_i\in\QQ^d$ locally in this argument.
Consider the affine functional
\[
  F(C') = \sum_{i,j} p_i p_j t_{ij}^{\ell}
          \Big(2(C'_i)^{\mathsf T}b_j - b_i^{\mathsf T}Q(C')b_j\Big).
\]
At $C^*(z)$ the odd moment exceeds $F(C^*(z))$ by
\[
 \sum_{i,j}p_i p_j t_{ij}^{\ell}
  (z_i-b_i^{\mathsf T}y(z))(z_j-b_j^{\mathsf T}y(z))\ge0
\]
because $(t_{ij}^{\ell})$ is positive semidefinite. Thus
$F(C^*(z))<0.96A_k$. At $C$ the skew part of $Q$ cancels.
Using $(Q+Q^{\mathsf T})/2=G-\lambda I_d$ gives
\[
  F(C) = \sum_{i,j} p_i p_j t_{ij}^{\ell}
         \Big(C_i^{\mathsf T}G^{-1}C_j + \lambda b_i^{\mathsf T}b_j\Big)
       \ge \frac{1}{1+\lambda}\sum_{i,j} p_i p_j m_i m_j t_{ij}^{\ell+1}
       = \frac{A_k}{1+\lambda} > 0.999 A_k
\]
because $\lambda<10^{-3}$ and $(t_{ij}^{\ell}\cdot b_i^{\mathsf T}b_j)$
is positive semidefinite. Therefore $\mathcal L(C')=F(C')-0.97 A_k$
satisfies $\mathcal L(C^*(z))<0$ and
$\mathcal L(C)\ge 0.029 A_k\ge 0.029 a^2>\eta$.
This proves~\eqref{eq:trial-sep} subject to the two bounds
in~\eqref{eq:two-even-bounds}.

\subsection{Selecting the recursive calls by two stages of averaging}
\label{sec:averaging}

To prove~\eqref{eq:two-even-bounds}, fix an even degree
$h\in\{k-2,k\}$. Each index $j$ gives a new set of nonnegative
weights $p_i t_{ij}^h$ on the labels $i$. A recursive call can test
how much of this weight a valid target might contain. Testing every
$j$ would introduce a factor of $N_0$ at each level. We will choose
the degree to control large weights and approximate the relevant
average twice, making at most $2^{O(s^2)}$ recursive calls per trial
at depth $O(s)$ along each branch.

\paragraph{Step 1. Choosing a degree with controlled moment growth.}
For even $j\ge k_0$, put $q_j=1+\floor{\log L_j}\in[1,1+\log K]$.
We want an interval of degrees on which $q_j$ grows by at most a
factor of two. Start at $k=k_0$ and set $u=2\ceil{k_0/(8q_k)}$.
While $q_{k+u}>2q_k$, replace $k\leftarrow k+u$ and recompute $u$.

Each change more than doubles $q_k\le 1+\log K$. Substituting
$d=1+2r$, $\delta=1/(32r)$, and $a\le 1$ gives
$\log K\le 8\log(2/(\delta a^2))\le k_0/2$.
Summing the increments $u$ over these doublings gives at most
$k_0/2+2(1+\log(1+\log K))\le 2k_0$. Thus $k\le 3k_0=O(s)$ at
termination. With $q=q_k$ we have
\begin{equation}\label{eq:deg-stable}
  q_{k+u} \le 2q
  \qquad\text{and}\qquad
  q u \ge \frac{k_0}{4}.
\end{equation}
In each recursive call we will multiply one side's target by
$\theta=1.01\cdot 2^{\floor{(q-1)/4}}$. This choice gives
$\theta\le 1.01 L_k^{1/4}$ and $\log\theta\ge q/400$ for all
$q\ge 1$. The latter bound follows from the factor $1.01$ for
$1\le q\le4$ and from the integer exponent for $q\ge5$.

\paragraph{Step 2. Discarding little weight and truncating large correlations.}
For each $h\in\{k-2,k\}$ we make a separate selection. For
$j\in\supp(p)$, compare the weight assigned to the trial marginals
with that assigned to a target $z$ by setting
\[
  M_j=\sum_i p_i m_i t_{ij}^h,\qquad
  F_z(j)=\sum_i p_i z_i t_{ij}^h,\qquad
  w_j=p_j m_j M_j,\qquad f_z(j)=F_z(j)/M_j.
\]
Use the value $0$ for the ratio if $M_j=0$. Since $h$ is even and
$m_i\ge a$ on the support, $f_z(j)\in[0,1/a]$ and
$\sum_j w_j=A_h$. All $M_j$ can be computed in linear scans by using
$t_{ij}^h=(u_i^{\otimes h})^{\mathsf T}v_j^{\otimes h}$ and summing
over $i$ first. Here $u_i^{\otimes h}$ lists the ordered products of
$h$ coordinates of $u_i$, allowing repetitions.

We discard indices with a small denominator or a large higher moment.
Put $\rho=a^4/1000$ and retain $j$ if
\[
  M_j \ge \rho
  \qquad\text{and}\qquad
  \sum_i p_i m_i t_{ij}^{h+u} \le \frac{1000}{a^2}\,2^{2qu} M_j.
\]
The first test discards weight at most
$\rho\sum_j p_j m_j\le\rho\le 0.001 a^2 A_h$. For the second test,
monotonicity of the ratios and~\eqref{eq:deg-stable} give
\[
  A_{h+u}/A_h=\prod_{t=1}^{u/2}L_{h+2t}^2
  \le(2^{q_{k+u}})^u\le 2^{2qu}.
\]
Multiplying the failed inequality by $p_j m_j$ and summing over $j$
bounds the discarded weight by another $0.001 a^2 A_h$. The omitted
indices thus have total weight at most $0.002 a^2 A_h$.

To limit the change of distribution in each recursive call, we keep
only correlations with absolute value at most $\Lambda=2^{6q}$. For
every retained $j$ the loss is bounded by
\begin{equation}\label{eq:trunc-loss}
  \sum_{i : |t_{ij}|>\Lambda} p_i m_i t_{ij}^h
  \le \Lambda^{-u}\sum_i p_i m_i t_{ij}^{h+u}
  \le \frac{1000}{a^2}\,2^{-4qu} M_j
  \le \frac{a}{1000}\,M_j
\end{equation}
because $4qu\ge k_0\ge 16\log(2/(\delta a^2))$. Since
$z_i\le m_i/a$ on $\supp(p)$, removing terms with $|t_{ij}|>\Lambda$
from the numerator of $f_z(j)$ changes the ratio by at most $0.001$.

\paragraph{Step 3. Approximating the average by two lists.}
Let $\nu$ assign probabilities proportional to $w_j$ on the retained
indices. Put $b=64\ceil{\log(2/a)/q}=O(s/q)$, using $q=O(s)$.
We need to control $\E_{j\sim\nu}[f_z(j)^b]$ simultaneously for all
$\{0,1\}$-vectors $z$. The first list will let us compute the inner
products needed after truncation. The second, shorter list will
determine the recursive calls. Both use the following form of
approximate Carath\'eodory averaging.

\begin{lemma}[Deterministic Carath\'eodory mean approximation]\label{lem:cara-mean}
Let $\pi$ be a probability distribution on a finite index set.
Suppose vectors $(X_j)$ and $(\wt X_j)$ in a real inner-product space
satisfy $\|X_j\|\le V$ for some $V\ge 1$ and
$\|\wt X_j-X_j\|\le 10^{-3}$ for all $j$. Given only the weights
$\pi$ and the pairwise inner products of the vectors $(\wt X_j)$,
a deterministic greedy algorithm selects a multiset $\mathcal J$ of
size $\ceil{10^6 V^2}$ such that, with uniform averaging over positions,
\[
  \Big\|\E_{j\in\mathcal J}[X_j] - \E_{j\sim\pi}[X_j]\Big\| \le 0.006.
\]
\end{lemma}

\begin{proof}
Let $\overline X=\E_\pi\wt X_j$. Starting with $D=0$, repeatedly
add a vector $\wt X_j-\overline X$ having nonpositive inner product
with $D$. Such a choice exists by averaging and needs only the given
inner products. Each step increases $\|D\|^2$ by at most
$4(V+10^{-3})^2\le16V^2$. After $m=\ceil{10^6V^2}$ steps the two
means differ by $\|D\|/m\le4V/\sqrt m\le0.004$. Restoring the
original vectors costs at most $0.001$ in each mean.
\end{proof}

\emph{The first list $\mathcal J$.}
Consider the functions
$X_j(i_1,\ldots,i_b)=M_j^{-b}\prod_{l=1}^b t_{i_l j}^h$ in
$L^2(p^{\otimes b})$. They encode all the desired tests, since
$\langle X_j,z^{\otimes b}\rangle_{L^2(p^{\otimes b})}=f_z(j)^b$
and $\|z^{\otimes b}\|_{L^2(p^{\otimes b})}\le 1$. We have
$\|X_j\|_{L^2(p^{\otimes b})}\le(K^h/\rho)^b=:V_1=2^{O(s^3)}$,
using $h=O(s)$ and $b=O(s)$.

There is no need to store a table indexed by tuples of labels.
From $t_{ij}^h=(u_i^{\otimes h})^{\mathsf T}v_j^{\otimes h}$,
the function $X_j$ is represented by $M_j^{-b}v_j^{\otimes hb}$
with inner products given by the Gram matrix
\[
  \Big(\sum_i p_i u_i^{\otimes h}(u_i^{\otimes h})^{\mathsf T}\Big)^{\otimes b}.
\]
Indeed the product expands separately at each of the $b$ positions.
The dimension is $d^{hb}=2^{O(s^3)}$.

Before averaging, round $M_j^{-b}v_j^{\otimes hb}$ to dyadics with
coordinate error $\le 10^{-3}(a/(2d))^{hb}$. Multiplying this error
by $\sqrt{d^{hb}}$ bounds the Euclidean error, and contracting against
the $b$ tensor factors costs at most another $(2\sqrt d/a)^{hb}$ by
the bound on $\|u_i\|_2$. Thus the $L^2(p^{\otimes b})$ error is
$\le 10^{-3}$. This rounding avoids taking a common denominator over
all the distinct reciprocals $M_j^{-b}$.

Compute the weighted mean once and scan the list for each greedy
choice. Lemma~\ref{lem:cara-mean} with weights $\nu$ selects a
multiset $\mathcal J$ of retained indices with
$|\mathcal J|\le\ceil{10^6 V_1^2}=2^{O(s^3)}$.
By Cauchy--Schwarz, simultaneously for all $z$,
\[
  |\E_{j\in\mathcal J}[f_z(j)^b]-\E_{j\sim\nu}[f_z(j)^b]|\le 0.01.
\]
No recursive calls have been made.

\emph{The second list $\mathcal J'$.}
Truncate the kernel by putting $c_{ij}=t_{ij}^h\indic{|t_{ij}|\le\Lambda}$
and $\widehat f_z(j)=M_j^{-1}\sum_i p_i z_i c_{ij}$.
The denominator stays fixed, so~\eqref{eq:trunc-loss} gives
$0\le f_z(j)-\widehat f_z(j)\le 0.001$. Put
$\widehat X_j(i_1,\ldots,i_b)=M_j^{-b}\prod_{l=1}^b c_{i_l j}$.
Since $\log\Lambda=6q$ and $b=O(s/q)$, truncation gives the smaller
norm bound
\[
  \|\widehat X_j\|_{L^2(p^{\otimes b})}
  \le \left(\frac{\Lambda^h}{\rho}\right)^b =: V_2
  = 2^{O((qh+s)\cdot(s/q))} = 2^{O(s^2)}.
\]
Truncation can destroy the tensor factorization of dimension
$d^{hb}$. At this point, however, we need only the pairs of positions
$(j,j')\in\mathcal J\times\mathcal J$. Their number is $2^{O(s^3)}$
independently of $N_0$. One linear scan per pair gives the exact
inner product
\[
  \langle\widehat X_j,\widehat X_{j'}\rangle_{L^2(p^{\otimes b})}
  =\Big((M_j M_{j'})^{-1}\sum_i p_i c_{ij}c_{ij'}\Big)^b.
\]
Apply Lemma~\ref{lem:cara-mean} without rounding, using uniform weights
on positions in $\mathcal J$. It selects, with repetition, a second
multiset $\mathcal J'$ from these positions with
$|\mathcal J'|\le\ceil{10^6 V_2^2}=2^{O(s^2)}$. Again, for every $z$,
\[
  |\E_{j\in\mathcal J'}[\widehat f_z(j)^b]-\E_{j\in\mathcal J}[\widehat f_z(j)^b]|
  \le 0.01.
\]

\paragraph{Step 4. Testing each side and recovering the two moment bounds.}
For each $j\in\mathcal J'$ and each side $c\in\{1,2\}$, compute
$D_c(j)=\sum_{i\in W_c : |t_{ij}|\le\Lambda} p_i t_{ij}^h$.
Skip $(j,c)$ if $D_c(j)<M_j/1000$. Otherwise normalize
$(p_i t_{ij}^h)_{i\in W_c,|t_{ij}|\le\Lambda}$ to a probability
distribution $\pi$ on $W_c$, with zeros elsewhere on that side.

Round each coordinate down to a multiple of $2^{-b_0}$, where
$b_0=\ceil{\log(1000 N_0/a)}$, and renormalize to obtain $\wt\pi$.
The mass lost before renormalization is at most $a/1000$. Thus
$\|\wt\pi-\pi\|_{\mathrm{TV}}\le a/100$ and $\wt\pi_i\le 2\pi_i$,
where total variation is half the sum of absolute differences.
Recurse with $(\mu_c,\alpha_c)$ replaced by $(\wt\pi,\theta\alpha_c)$,
leaving the other side unchanged. Run these tests for both degrees.
Return immediately if any child finds a $0$-rectangle.

Suppose all the calls for $h\in\{k-2,k\}$ give negative answers.
A valid target $z$ at the parent already meets the unchanged target.
It must therefore miss the increased target in every child, so
$\sum_{i\in W_c}\pi_i z_i\le\theta\alpha_c+a/100$ for each called
pair $(j,c)$. Multiply by $D_c(j)$ and sum over the called sides.
Since $m_i\ge 0.99\alpha_c$ there, we have
$\sum_c 0.99\alpha_c D_c(j)\le M_j$ and $a\sum_c D_c(j)\le M_j$.
The skipped sides contribute at most $2M_j/1000$ to $F_z(j)$, and
the terms with $|t_{ij}|>\Lambda$ contribute at most $M_j/1000$
by~\eqref{eq:trunc-loss}. Dividing by $M_j$ now gives
\[
  f_z(j)\le\theta/0.99+0.01+0.003\le 1.04 L_k^{1/4}=:x
  \qquad (j\in\mathcal J').
\]

Pass back through the lists in reverse order. Since
$\widehat f_z\le f_z$, the second approximation gives
$(\E_{\mathcal J}\widehat f_z^b)^{1/b}\le(x^b+0.01)^{1/b}$.
After taking this root we can use the $L^b$ triangle inequality to
restore the omitted terms at cost at most $0.001$. Applying the first
approximation and using $(y^b+0.01)^{1/b}\le y+0.01/b$ for $y\ge1$
and $b\ge 64$ gives
\[
  (\E_\nu[f_z^b])^{1/b}\le x+0.001+0.02/b\le 1.05 L_k^{1/4}.
\]

It remains to account for indices discarded in Step~2. Let $\E_w$
denote expectation over all indices under $w_j/A_h$, write
$I_{\mathrm{ret}}$ for the indicator of retained indices, and put
$g'_j=z_j/m_j\in[0,1/a]$. Symmetry of $t_{ij}^h$ gives
$\E_w[g']=\E_w[f_z]$ by exchanging the two indices. Since the omitted
fraction of the weight is at most $0.002a^2$ and both functions are
bounded by $1/a$,
\[
  \E_w[g']=\E_w[f_z]\le 1.05 L_k^{1/4}+0.002 a,\qquad
  \E_w[(1-I_{\mathrm{ret}})g'f_z]\le(0.002a^2)(1/a)^2=0.002.
\]
For the retained terms, $\E_w[I_{\mathrm{ret}}f_z^b]\le\E_\nu[f_z^b]$
and $a^{-1/b}\le 2^{q/64}\le(2L_k)^{1/64}$. H\"older's inequality
and $g'_j\le 1/a$ give
\begin{align*}
  \frac{1}{A_h}\sum_{i,j} p_i p_j z_i z_j t_{ij}^h
  &= \E_w[g' f_z]\\
  &\le \big(\E_w[I_{\mathrm{ret}}f_z^b]\big)^{1/b} a^{-1/b}
        \big(\E_w[g']\big)^{1-1/b} + 0.002\\
  &\le 1.05 L_k^{1/4}(2L_k)^{1/64}
        (1.05L_k^{1/4}+0.002a)^{1-1/b}+0.002\\
  &\le 1.2 L_k^{1/2+1/64}.
\end{align*}
This proves~\eqref{eq:two-even-bounds} for both degrees and supplies
the separation required in~\eqref{eq:trial-sep}.

\begin{proof}[Completion of the proof of Lemma~\ref{lem:two-sided-search}]
Each recursive step increases one of $\alpha_1,\alpha_2$ by a factor
$\theta$ with $\log\theta\ge q/400$. Both targets start at $2^{-s}$,
so along any branch with targets at most one we have $\sum q\le 800s$.
An immediate failure when a target exceeds $1$ adds at most $O(s)$ to
this sum. Since $q\ge1$, the depth is $O(s)$. Starting with the
terminal calls, induction now justifies the negative answers used
in Step~4. At each node the distance argument justifies a negative
answer once the guaranteed decreases exceed two.

\emph{Mass at the root.}
Conditioning, the bound $D_c(j)\ge M_j/1000\ge\rho/1000$,
truncation, and rounding increase any point weight on the updated
side by a factor of at most
\[
  (400/\alpha_c)(1000/\rho)\Lambda^k=2^{O(s+kq)}.
\]
Zero weights stay zero. At a successful leaf,
Lemma~\ref{lem:sparse-clean}(1) gives mass $\ge 0.0025\alpha_c$
on each side. Since $k=O(s)$, the mass on each side at the root
is at least $2^{-O(s\sum(1+q))}=2^{-O(s^2)}$.

For an explicit choice of $b_s$, use $a\ge 2^{-(s+1)}$ and
$\delta\ge 2^{-(s+6)}$. Then $k\le 3k_0\le 48(3s+9)$ and
$\log((400/\alpha_c)(1000/\rho))\le 33+5s$. The logarithmic loss
per step is at most $(33+5s+288(3s+9))q$. A successful leaf has
mass at least $2^{-(s+9)}$ on each side, so we may take
\[
  b_s=s+9+800s\big(33+5s+288(3s+9)\big).
\]

\emph{Number of trials and calls.}
The quantities $|t_{ij}|$, $\|u_i\|_2$, $\|v_i\|_2$, and $\|b_i\|_2$
are bounded by $K$. In $F(C')$ the matrix coefficient of $Q(C')$
has operator norm at most $K^{\ell+2}$. Substituting the formula for
$Q(C')$ contributes at most $4\sqrt d K^{\ell+2}$ to each
$\|L_i\|_2$, and the direct term contributes at most $2K^{\ell+1}$.
The three elementary tests have smaller bounds. Thus
$\|L_i\|_2\le K^{8k+16}\le K^{24k_0+16}=B_{\max}$ suffices.
Because $e'_i\le 200/\min(\alpha_1,\alpha_2)\le 200/a$,
both~\eqref{eq:descent-dir} and the marginal direction have norm at
most $B_{\mathrm{tr}}=(200/a)^2(1+2d)B_{\max}=2^{O(s^2)}$.
Each node therefore completes at most
$1+8B_{\mathrm{tr}}^2/\eta^2=2^{O(s^2)}$ trials, with at most one
additional trial ending in success. For the two degrees and two sides
there are at most $4|\mathcal J'|=2^{O(s^2)}$ children per trial,
using the larger list size. With depth $O(s)$ this gives at most
$2^{O(s^3)}$ nodes.

\emph{Time and precision.}
For sums against $t_{ij}^h=(u_i^{\otimes h})^{\mathsf T}v_j^{\otimes h}$,
aggregate one side first. For example, a single sum
$\sum_j p_j v_j^{\otimes\ell}b_j^{\mathsf T}$ gives
$\sum_j p_j t_{ij}^{\ell}b_j$ for every $i$ by contraction.
Each first-list choice, each inner product on the first list after
truncation, and each child distribution takes at most a linear
scan over $N_0$ labels. The number of scans and the dimensions of all
tensors and Gram matrices are bounded by $2^{O(s^3)}$.

We give the precision details because summing unrelated denominators
over all labels could cost an extra factor of $N_0$.
Rounding a child distribution down to multiples of $2^{-b_0}$ and
renormalizing gives a common denominator at most $2^{b_0}$, namely
the sum of the rounded integer numerators. The probability
denominators thus have $O(s+\log T)$ bits, including after conditioning.
The trial coordinates use a dyadic mesh with $O(s^3)$ fractional bits.
There are at most $2^{O(s^3)}$ distinct positive numerators on this
mesh, so the reciprocals $1/m_i$ on the support have a common
denominator of at most $2^{O(s^3)}$ bits.

The matrices $Q,G,G^{-1}$ and tensor aggregates of degree $O(s^2)$
have common denominators of $2^{O(s^3)}\polylog T$ bits. For
inversion and symmetric elimination this follows by clearing
denominators and bounding minors of matrices of order $d$. In the
first selection we round the representing vectors before averaging,
so divisions by $M_j^b$ are local to individual labels. Exact
divisions in the second selection involve only the $2^{O(s^3)}$
positions of $\mathcal J$, and taking products of their denominators
and numerators remains within the same bit bound.

Finally, the rounded trial determines the coefficients $L_i$. The
clipping rule only sets some of them to zero, so the denominators
of new increments do not depend on those of the stored iterates.
Even the sum of denominator bit lengths over all trials at a node
is at most $2^{O(s^3)}\polylog T$. Degree and mesh choices can be
made by rational comparisons, squaring positive quantities when
necessary. Thus a node takes $N_0\,2^{O(s^3)}\polylog T$ bit operations
excluding its children. Multiplying by the $2^{O(s^3)}$ nodes proves
Lemma~\ref{lem:two-sided-search}.
\end{proof}

\subsection{Failed-search compression and deterministic linear word time}
\label{sec:linear-time}

On an explicit table we can avoid a full rank computation by learning
pivot rows $I$ and columns $J$ as we go. Run the factored algorithm on
the interpolant $\widehat M=M[\cdot,J]M[I,J]^{-1}M[I,\cdot]$.
A protocol can be checked against $M$ at its leaves. But a conclusion
$D(\widehat M)>s$ says little about $D(M)$ unless we know where to
check for disagreements. We show that a small submatrix suffices.

\begin{lemma}[Compressing a failed search onto $2^{O(s^3)}$ labels]
\label{lem:failed-witness}
Let $\widehat M$ be a Boolean matrix on $X_0\times Y_0$ with
$|X_0||Y_0|\le T$. Suppose the searches of Lemma~\ref{lem:two-sided-search}
for $R=\widehat M$ and $R=\overline{\widehat M}$ use the same uniform
row and column distributions and both certify that no $0$-rectangle
of $R$ meets the target $2^{-s}$ on each side. Given the normalized
factor lists on $X_0,Y_0$, a deterministic algorithm finds
$X_{\mathrm{wit}}\subseteq X_0$ and $Y_{\mathrm{wit}}\subseteq Y_0$
such that
\[
  |X_{\mathrm{wit}}|,|Y_{\mathrm{wit}}|\le 2^{O(s^3)},\qquad
  D(\widehat M[X_{\mathrm{wit}},Y_{\mathrm{wit}}])>s.
\]
It uses $(|X_0|+|Y_0|)\,2^{O(s^3)}\polylog T$ bit operations.
\end{lemma}

\begin{proof}
Record both failed searches. Use the same nonnegative multipliers
$\xi_i$ on $W_0=X_0\sqcup Y_0$ for both colors, replacing
$\mu_c(i),p_i$ throughout by $\xi_i\mu_c(i),\xi_i p_i$.
On $W_{\mathrm{wit}}=\{i:\xi_i>0\}$ keep the original factors.
To preserve a sum $\sum_i d_i$ impose the linear equation
$\sum_i\xi_i d_i=\sum_i d_i$ in each coordinate. The all-ones
vector satisfies all such equations.

For every recorded node and trial impose the following constraints.
\begin{enumerate}
\item Preserve $\sum_{i\in W_c}\mu_c(i)$, $\sum_{i\in W_c}\mu_c(i)m_i$,
$\mu_c(U_c)$, and $\sum_i p_i\phi_i$. This keeps the distributions
normalized, the marginal tests unchanged, and the conditional weights
proportional to the same multipliers. The last sum preserves the
conflict density.
\item For every previous increment $A^{(t)}(B^{(t)})^{\mathsf T}$ of
$P$, preserve $\sum_j p_j B_j^{(t)}\phi_j^{\mathsf T}$. Preserve also
the sums defining $Q$. Given the previous increments on the surviving
labels, these contractions recover the same
$C_i^{\mathrm{raw}},C_i,Q,G,u_i,v_i,b_i$ there.
\item Preserve $\sum_i p_i m_i u_i^{\otimes h}$ and
$\sum_i p_i m_i v_i^{\otimes h}$ for every degree used in a moment
comparison, including both $h$ and $h+u$ in the retention tests.
This preserves $A_h$, each surviving $M_j$, and all retention tests
on surviving labels. Keep the sums defining the first tensor Gram
matrix and the two sums
$\sum_i p_i u_i^{\otimes\ell}b_i^{\mathsf T}$ and
$\sum_i p_i v_i^{\otimes\ell}b_i^{\mathsf T}$.
Their contraction determines the coefficient of $Q(C')$ in $F$,
and the second sum gives the direct terms in the coefficients $L_i$.
\item Preserve $\sum_{j\text{ ret}}w_j$ and the $w_j$-weighted sum of
rounded representing vectors. Impose the singleton equation $\xi_j=1$
for every selected $j\in\mathcal J$. The first list is then available
with the same mean and Gram matrix, so its approximation bound holds
for every target on the surviving labels.
\item For each pair $(j,j')\in\mathcal J\times\mathcal J$, preserve
$\sum_i p_i c_{ij}c_{ij'}$. Since the $M_j$ on this list are fixed,
the exact Gram matrix after truncation is unchanged. Thus the same
second list $\mathcal J'$ gives its approximation bound.
\item For each $j\in\mathcal J'$ preserve $D_c(j)$ on both sides.
For each child preserve $\sum_i\pi_i$, $\sum_i\wt\pi_i$, and
$\sum_i|\pi_i-\wt\pi_i|$. The new unrounded distribution is
$\xi_i\pi_i$, since its normalizer is fixed. The child can use
$\xi_i\wt\pi_i$ without rounding again. The preserved sums give
normalization and total variation distance $\le a/100$, and
$\xi_i\wt\pi_i\le 2\xi_i\pi_i$ holds pointwise.
\end{enumerate}

Check the nodes from the leaves up and the trials at each node in
order. The initial state is zero. Given the previous increments on
surviving labels, the contractions reproduce the raw vectors and hence
their clipped and rounded values. The tests, degrees, lists and child
weights are preserved. The unchanged side in a child has the same
multipliers as in its parent. Thus the children's failures still
give~\eqref{eq:two-even-bounds} for every valid target under the new
weights. This reproduces the directions in~\eqref{eq:descent-dir}
and step sizes. The pointwise bounds still control the weighted norms,
so the same total decrease excludes every valid target. We need only
validate the recorded choices, even if a new run would choose differently.

Write $W_{\mathrm{wit}}=X_{\mathrm{wit}}\sqcup Y_{\mathrm{wit}}$.
Under the common root product measure a depth-$s$ protocol on these
labels would have a leaf of mass at least $2^{-s}$, contradicting
the recorded failure for its color.

There are $M_{\mathrm{eq}}=2^{O(s^3)}$ scalar equations, with a
common denominator per equation of $2^{O(s^3)}\polylog T$ bits.
View each label as a column of coefficients. Maintain the sum of
columns seen so far as a nonnegative combination of independent
columns. Insert the next with weight one. If a dependence appears,
subtract a signed multiple of it until the first weight vanishes.
The dependence space has dimension one, so removing all zero weights
restores independence. The final support has size at most
$M_{\mathrm{eq}}$. The independent weights are uniquely determined
by each partial sum. Cramer's rule after clearing denominators
bounds them and the intermediate reductions by
$2^{O(s^3)}\polylog T$ bits. The total cost is
$|W_0|\,2^{O(s^3)}\polylog T$ bit operations.
\end{proof}

\begin{proposition}[Learning pivots while verifying rows]
\label{prop:online-pivots}
Given an explicit $m\times n$ Boolean matrix $M$ ($T=mn$, $N=m+n$)
and an integer $s\ge 1$, a deterministic algorithm either constructs
a protocol for $M$ of depth $O(s^3)$ or certifies that $D(M)>s$.
It uses $O(T)+N\,2^{O(s^3)}\polylog T$ word-RAM operations and
$(T+N\,2^{O(s^3)})\polylog T$ bit operations. After certified failure
the algorithm can reuse its pivots and the verified prefix of rows
when it runs at any larger threshold.
\end{proposition}

\begin{proof}
Maintain lists $I,J$ of $v$ pivots with $A=M[I,J]$ invertible
and a prefix of $x_{\mathrm{ver}}$ rows in the span of $M[I,\cdot]$.
Start with empty lists and prefix and $\widehat M=0$. Interpolation
on $J$ recovers every verified row, even after enlarging the lists,
because the row span can only grow.

If $v>2^s$, rank certifies $D(M)>s$. Otherwise form the factors of
$\widehat M$ from the pivot rows and columns. Whenever we find a
disagreement $(x,y)$ with $M$, append $x,y$ to the lists and repeat.
This preserves invertibility since the enlarged determinant is
$\det(A)(M_{xy}-\widehat M_{xy})$ by the Schur complement.
There are three checks.

\begin{enumerate}
\item Test Booleanity as in Proposition~\ref{prop:rand-refined} by
summing column tensors of degrees $2,3,4$. If a row fails, evaluate
that row to find a non-Boolean entry. These operations cost
$N\poly(2^s,\log T)$ bits of work, including the row scan, since
$A^{-1}$ has a common denominator of $O(2^s(s+1))$ bits.

\item Run Lemma~\ref{lem:rank-halving} on the Boolean candidate.
On failure compare $M$ and $\widehat M$ on the $2^{O(s^3)}$
entries supplied by Lemma~\ref{lem:failed-witness}. Agreement there
proves $D(M)>s$ by restriction.

\item On success compute each nonempty leaf rectangle
$X_\ell\times Y_\ell$ by intersecting the restrictions along its path.
For each row $x$ list the leaves with $x\in X_\ell$. Their column
sets partition $[n]$. This takes $N2^{O(s^3)}\polylog T$ bit operations
over all rows and leaves.

Starting at $x_{\mathrm{ver}}+1$, check each row by visiting those
column sets and comparing the entries of $M$ with the leaf outputs
in constant word time per entry. A complete match puts the row in
the pivot span and extends the verified prefix. An interrupted row
lies outside the prefix. Once all rows pass, return the protocol.
\end{enumerate}

Completed rows cost $O(T)$ word operations in total. At most $2^s+1$
interrupted scans cost $O(n2^s)$ more. Over at most $2^s+1$ candidates
the remaining work is $N2^{O(s^3)}\polylog T$ bit operations.
For $s^3\le\log T$, words of $O(\log T)$ bits suffice. Otherwise
$T<2^{s^3}$ and the second term absorbs the scans even with
$O(\log T+s^3)$-bit words. Both invariants survive any increase in $s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intro-algo}]
Remove repetitions by binary tries, retaining the representative maps,
and copy the reduced $m'\times n'$ table $M'$ in $O(T)$ word operations.
Handle constant and one-dimensional tables as in Section~\ref{sec:models}.
Put $T'=m'n'$, $N'=m'+n'$ and $w=\min(m',n')\ge2$.

For threshold $s\ge1$ use the index protocol if
$\log w\le2(C+1)s^3$, with $C$ fixed below. Its depth is $O(s^3)$
and construction costs $O(T')$. One can first compare $s$ with the
index depth to avoid large powers. Otherwise, if
$\log\max(m',n')>2^s$, rank certifies $D(M)>s$.

In the remaining case $\log T'\le2^{s+1}$. Using representative
indices, absorb all powers of $\log T'$ in
Proposition~\ref{prop:online-pivots} into $2^{O(s)}$. Thus for a
fixed integer $C\ge1$ the cost is $O(T')+N'2^{Cs^3}$ word operations.
Here $2^{(C+1)s^3}<\sqrt w$, so $O(\log T)$-bit words suffice and
$N'2^{Cs^3}\le N'\sqrt w\le2T'$. This proves the threshold bound.

For unknown depth try $s=1,2,\ldots$, keeping the pivots and verified
prefix across calls. Failures certify $D(M)>s$, so the first success
occurs by $s=D(M)$. Each completed row is charged once. The other
costs sum geometrically to $O(N'\sqrt w)=O(T')$, apart from
$\polylog T$ for dimension tests and at most one index protocol.
We obtain depth $O(D(M)^3)$ in $O(T)$ word operations, hence
$T\polylog T$ bit operations.
\end{proof}

\section{Limits on polynomial-time reductions from SAT}\label{sec:limit}

Why does Theorem~\ref{thm:intro-fixed} use a different polynomial
for each fixed ratio? If a reduction prints $T\le n^C$ entries,
then $D(M)\le\tfrac12\log T+2=O(\log n)$. A growing ratio forces
the smaller threshold to be $o(\log n)$ on unsatisfiable inputs.
At that scale we can encode a protocol on a sample by a formula
shorter than the original one. We show how to use these samples
first to certify unsatisfiability and then to decide satisfiability.

\subsection{Extending a protocol by affine spans}

Remove repetitions, keeping $T$ for the original area. For the
remaining label sets $X,Y$ put
\[
 r=\rank_{\FF_2}M,\qquad h=1+\ceil{\log\max\{|X|,|Y|\}},\qquad
 U(M)=1+\ceil{\log\min\{|X|,|Y|\}}.
\]
A label or blank takes $h$ bits, and the index protocol has depth
$U(M)$. If $D(M)\le s$ then $r\le m_s:=2^s$. By elimination write
$M(x,y)=u_x\cdot v_y$ over $\FF_2^r$ in time polynomial in $T$.
The vectors on each side are distinct, so $h\le r+1$.

Write $\aff(S)$ for the affine span over $\FF_2$, taking
$\aff(\varnothing)=\varnothing$. In dimension $t$ an affine basis
has at most $t+1$ elements. The coefficients in an affine combination
sum to one, so both constant bits are preserved.

\begin{lemma}[Extension from a sample]\label{lem:sample-ext}
Suppose $s\ge0$ is an integer and $r\le m_s$. Let
$X_{\mathrm{samp}}$ and $Y_{\mathrm{samp}}$ be nonempty lists of row and
column labels, possibly with repetitions. Given a protocol of depth at
most $s$ on their product, one can find a rectangle
$A_{\mathrm{root}}\times B_{\mathrm{root}}$ containing that product and
a protocol of depth at most $s$ for the restriction of $M$ to this
rectangle. The construction takes time polynomial in
$T+m_s+|X_{\mathrm{samp}}|+|Y_{\mathrm{samp}}|$.

Put $R_0=(2s+8)m_s$ and $H(w)=6m_s+R_0w$. The rectangle has two
descriptions.
\begin{enumerate}
\item With access to $M$, we can describe the rectangle using at most
$H(h)$ bits, with labels identifying the basis elements.
\item Using vectors instead of labels takes at most $H(r+1)$ bits.
Given this description, $s$ and $r$, membership on the row side can
be tested from $u_x$ alone, and membership on the column side from
$v_y$ alone, in time polynomial in $H(r+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Keep one occurrence per sampled label and bypass nodes with unused
children. Each remaining node $v$ at depth $j$ receives a nonempty
sample rectangle $X_v\times Y_v$. Its submatrix has binary rank at
most $2^{s-j}$ by the subtree protocol. Record indices
$I_v\subseteq X_v$ and $J_v\subseteq Y_v$ of affine bases of its
rows and columns, each of size at most $2^{s-j}+1$. Also record
affine bases of the two sets of sampled factor vectors at the root,
each of size at most $m_s+1$.
\paragraph{Enlarging sets down the tree.}
At the root take all row labels whose vectors lie in the affine span
of the sampled row vectors, and do the same for columns. At a general
node let $A_v,B_v$ denote the enlarged sets. They contain $X_v,Y_v$,
respectively. We maintain coefficients $\lambda_x\in\FF_2^{X_v}$ for
each $x\in A_v$ and $\mu_y\in\FF_2^{Y_v}$ for each $y\in B_v$ such that
each coefficient vector sums to $1$ and
\begin{equation}\label{eq:aff-bilinear}
           M(x,y)=\lambda_x^{\mathsf T}M[X_v,Y_v]\,\mu_y
           \qquad(x\in A_v,\ y\in B_v).
\end{equation}
We take the coordinate vectors for labels in $X_v$ and $Y_v$.
At the root this follows by expanding $u_x\cdot v_y$.

Suppose Alice speaks at $v$ and $w$ is a child. Then $Y_w=Y_v$.
Set $B_w=B_v$ and
\[
 A_w=\{x\in A_v\mid
   M[x,J_v]\in\aff\{M[i,J_v]\mid i\in I_w\}\}.
\]
This includes every row of $X_w$. For $x\in A_w$ choose an affine
combination of rows in $I_w$ agreeing with $M[x,J_v]$. Both this
combination, evaluated on $Y_v$, and $M[x,Y_v]$ lie in the row space
of $M[X_v,Y_v]$, the latter by~\eqref{eq:aff-bilinear}. Since the
columns indexed by $J_v$ span the column space, agreement on $J_v$
implies agreement on $Y_v$. Multiplication by $\mu_y$ gives the
identity on all of $B_w$. This supplies the new row coefficients, and
we can still use coordinate vectors on $X_w$. At a Bob node exchange
rows and columns.

\paragraph{Building a protocol up the tree.}
At each leaf, \eqref{eq:aff-bilinear} extends the constant color to
the enlarged rectangle. Enlarged children need not partition their
parent. Combine their rectangles $P_i\times Q_i$ as
in~\cite[Lemma 6.2]{lc26}. At an Alice node take
$(P_0\cup P_1)\times(Q_0\cap Q_1)$. Alice chooses the first child
containing her row. Both children contain Bob's column, and the new
rectangle contains $X_v\times Y_v$ since both original child column
sets equal $Y_v$. Reverse the roles at a Bob node. Induction gives
the required protocol and rectangle.

\paragraph{Encoding.}
Use three bits per node for the tree with fewer than $2m_s$ nodes.
Padding the basis lists by depth takes
$2(m_s+1)+2\sum_{j=0}^s2^j(2^{s-j}+1)=(2s+8)m_s$ slots of $h$ or
$r+1$ bits, including blanks. With vectors, membership on either
side uses only dot products with stored vectors, affine-span tests
and Boolean operations on that side. These and the basis computations
take the stated polynomial time.
\end{proof}

\begin{corollary}[An exact test at very small depth]\label{cor:exact-small}
Let $L_0=\ceil{\log(n+2)}$ and $q=\floor{\tfrac13\log L_0}$.
For $T\le n^{O(1)}$ and $0\le s\le q$, one can decide $D(M)\le s$ in
deterministic time polynomial in $n$.
\end{corollary}

\begin{proof}
Reject if $r>2^s$. Otherwise
$H(r+1)=O((s+1)2^{2s})=O(L_0^{2/3}\log L_0)=o(\log n)$.
Enumerate the $2^{H(r+1)}=n^{o(1)}$ padded vector descriptions.
Discard malformed trees and check the prescribed color on every
enlarged leaf rectangle. Accept if some remaining description gives
the entire table at the root. The upward construction proves soundness
even for guessed descriptions. Applying Lemma~\ref{lem:sample-ext} to
the whole table proves completeness.
\end{proof}

\subsection{Covering the table and encoding a sample}

Assume $T\le n^C$ for a fixed $C\ge1$, so $h\le CL_0+2$.
For a fixed integer $p_1\ge16$ and $L_0\ge p_1$, put
\[
 S=E=\floor{L_0/p_1},\qquad
 \epsilon=2^{-E},\qquad b=\ceil{2h/E},\qquad c=2\ceil{\log b}.
\]
For fixed $C,p_1$, both $b$ and $c$ are bounded. Eventually
$\log b\le E/2$, so $2^h\epsilon^b\le2^{-h}$ and
$2^h(b\epsilon)^b\le2^{h-bE/2}\le1$.

\begin{lemma}[Covering in groups]\label{lem:group-cover}
Suppose that for every nonempty $X'\subseteq X$ and $Y'\subseteq Y$
a procedure does one of the following.
\begin{itemize}
\item It finds a sampled square $Q$ with $D(Q)>s$.
\item It gives a rectangle $A\times B$ with a protocol of depth at
most $s$ on it, where $|X'\setminus A|\le\epsilon|X'|$ and
$|Y'\setminus B|\le\epsilon|Y'|$.
\end{itemize}
At most $b^2$ calls suffice to find such a square or construct a protocol
of depth at most $s+c$ for $M$.
\end{lemma}

\begin{proof}
Stop at any hard square. Otherwise fix the uncovered columns $Y'$,
initially $Y$, and start with $X'=X$. Delete the rows in $A$ after
each call. At most $b$ calls exhaust the rows since
$|X|\epsilon^b<1$. Assign to this group the columns of $Y'$ in
every returned $B$. At most $b\epsilon|Y'|$ columns remain by a
union bound. Repeat with these columns and all rows. At most $b$
groups suffice since $|Y|(b\epsilon)^b<1$.

Bob names the group of his column. Alice names a rectangle in it
containing her row. These two indices cost at most $c$ bits, and
the players can now use that rectangle's protocol.
\end{proof}

Call a list drawn from $X'$ \emph{$\epsilon$-representative} if every
row set described as in Lemma~\ref{lem:sample-ext}(1) that contains
every label on the list misses at most $\epsilon|X'|$ labels of $X'$.
Define representative column lists in the same way. A sampled square
is indexed by positions on two lists of the same length. Repeated
labels are allowed.

\begin{lemma}[Small samples and short formulas]\label{lem:sample-3cnf}
The first assertion gives a witness to high depth. The second
encodes the low-depth test on that witness.
\begin{enumerate}
\item Suppose $q<s\le S$ and $r\le2^s$. Each nonempty $X'\subseteq X$
and $Y'\subseteq Y$ admits an $\epsilon$-representative list of
length $K_0=4\cdot2^E(H(h)+\ceil{L_0^2})$. If $D(M)>s+c$,
some $K_0\times K_0$ sampled square $Q$ has $D(Q)>s$.
\item For any $K\times K$ Boolean matrix $Q$ and integer
$1\le s\le\log K$, one can construct in deterministic $\poly(K)$
time a $3$-CNF $\Phi_{Q,s}$ of bit length $O(K^2\log^4 K)$.
It is satisfiable exactly when $D(Q)\le s$. In that case a protocol of
depth at most $s$ can be recovered with $\poly(K)$ queries to $3$-SAT
of the same asymptotic bit length.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), pad $X'$ to the next power of two by repeating each label
at most once. Draw $K_0$ independent uniform positions. Each label has
mass at least $1/(2|X'|)$, so the chance that any described set
missing more than $\epsilon|X'|$ labels contains the list is at most
$2^{H(h)}e^{-\epsilon K_0/2}\le2^{-L_0^2}<1$. The same holds for
columns. If all sampled squares had depth at most $s$, extending
their protocols on representative lists by Lemma~\ref{lem:sample-ext}
would give the second outcome of Lemma~\ref{lem:group-cover}
on every call, implying $D(M)\le s+c$.

For (2), pad the protocol to depth $s$. Guess the transcript and
speaker sequence of each cell. At turn $t$ sort the cells by the
first $t-1$ bits, breaking ties by the current speaker's input index.
Check neighbors for agreement on the speaker at equal prefixes and
on the next bit at equal prefixes and indices. Finally sort by full
transcript and check agreement on the table entry at equal keys.
These checks specify a speaker and consistent local responses at
each reached prefix. Extend arbitrarily to unused inputs. Induction
recovers the guessed transcripts, and the final check gives consistent
leaf labels. Conversely any protocol supplies valid guesses.

To implement a sort, pad to $P=2^{\ceil{\log(K^2)}}<2K^2$ records
using marked dummy records that sort last. Guess the switch settings
of a Bene\v{s} permutation network and verify that the output keys are
nondecreasing. Each switch preserves the two input records, possibly
swapping them, so the output is a permutation. To see that any desired
permutation is attainable, pair the inputs and pair the outputs.
The wires of the permutation form a degree-two bipartite multigraph
between pairs. Alternating the colors on each even cycle sends one
wire of every pair to each of two subnetworks of size $P/2$.
Recursion gives $O(P\log P)$ switches.

There are $s+1$ sorts with $O(\log K)$ bits per record. The switches
and comparisons together use $O(K^2\log^3 K)$ bounded-fan-in gates.
Introduce one variable per gate and clauses enforcing its truth table,
and require acceptance. Encoding variable indices costs another
$O(\log K)$ factor. Fixing the guessed bits one at a time with unit
clauses and retaining a satisfiable choice recovers the protocol within
the same length bound per query.
\end{proof}

\subsection{Two recursions for satisfiability}\label{sec:limit-collapse}

\begin{proof}[Proof of Theorem~\ref{thm:intro-limit}]
Fix the reduction and $C$ with $T\le n^C$ for large $n$. Solve
bounded lengths by exhaustive search. For each fixed $p_1$ we have
$q<S$ eventually. We will use tests that decide $D(M)\le s$ exactly
for $s\le q$ by Corollary~\ref{cor:exact-small}, and for $q<s\le S$
return either $D(M)\le s+c$ or $D(M)>s$. Either true answer suffices
in the overlap.

\paragraph{When the reduction supplies the threshold.}
On unsatisfiable inputs with $s>q$, all sufficiently large $n$ satisfy
\begin{equation}\label{eq:poly-hard}
                   s\le S\qquad\text{and}\qquad D(M)>s+c .
\end{equation}
Indeed, $D(M)>s>q$ forces $T\to\infty$ along such a sequence.
In the additive variant the assertion now follows from $s=o(\log n)$,
$D(M)-s\to\infty$ and $c=O(1)$. In the ratio variant,
$D(M)=O(\log n)$ and $D(M)/s\to\infty$ imply the same two estimates.
This reasoning also works for a ratio tending to infinity with $T$,
provided strict separation holds on every unsatisfiable input.

Consequently, if $s>S$ we may accept immediately. Otherwise we run the
test and accept for the low-depth conclusion. A satisfiable input can
never give the high-depth conclusion. Equation~\eqref{eq:poly-hard}
and the exact test for $s\le q$ exclude an erroneous acceptance.

\paragraph{When the reduction supplies only a table.}
Test $s=0,\ldots,S$ in order. At the first low answer return $s$
if $s\le q$, and $\min\{U(M),s+c\}$ otherwise. If all answers
are high, return $U(M)$. This estimate never understates $D(M)$.
It is exact up to $q$ and errs by at most $c$ up to $S$, since
the first low answer must then occur by $s=D(M)$.

Fix variables one at a time, comparing the estimates for the two
choices. Use one length $n\le m=O(n\log n)$ throughout. Number
variables consecutively and use fixed-width indices and signs.
Reserve a clause per variable, writing a repeated unit literal when
assigned and a tautology otherwise. Pad with tautologies as needed.
This uses $O(n)$ clauses. Evaluate the reduction and tests at length $m$.

If both kinds of formula occur at length $m$, let $d_+$ be the largest
satisfiable depth and $d_-$ the smallest unsatisfiable depth. Then
$d_->d_+$ and $d_-/\max\{1,d_+\}\to\infty$. Since $d_-=O(\log m)$,
eventually $d_+\le S(m)$. If $d_+\le q(m)$ exactness suffices.
Otherwise $d_--d_+$ eventually exceeds the constant bound on $c$.
Thus the lower estimate always preserves satisfiability when only
one branch is satisfiable. Follow a minimum estimate and check the
final assignment. The algorithm does not need $d_+$ or $d_-$.

\paragraph{First recursion. Certifying unsatisfiability.}
Take $p_1=16$. Certify a low answer for $q<s\le S$ by a protocol
of depth at most $s+c$, including its response tables. The size is
polynomial in $n$. Check it on every entry. For a high answer, either
verify $r>2^s$ or supply two lists of $K_0$ labels and recursively
certify unsatisfiability of $\Phi_{Q,s}$ for their sampled square.
This is sound since a sample inherits every protocol on $M$.
If no low certificate exists and $r\le2^s$,
Lemma~\ref{lem:sample-3cnf}(1) supplies the square and $K_0\ge2^s$
allows part~(2).
Here both $2^E$ and the factor $2^s$ in $H(h)$ contribute to the sample
size. With $s\le E$ and $h=O(L_0)$ we obtain
\[
 K_0=O(2^{E+s}L_0^2)\le n^{1/8+o(1)},\qquad
 |\Phi_{Q,s}|=O(K_0^2\log^4 K_0)\le n^{1/4+o(1)}.
\]
For a comparison at length $m=O(n\log n)$ the latter bound is still
$n^{1/4+o(1)}$, hence at most $\sqrt n$ for large $n$.

With a threshold, certify rejection directly. Without one, guess and
check the test answers along the chosen path and require the final
assignment to fail. On a satisfiable input all valid answers lead to
success. On an unsatisfiable input valid answers exist at each step
and every assignment fails. This proves correctness by induction on
length. The worst-case work up to length $n$ satisfies
$W(n)\le n^{O(1)}(1+W(\floor{\sqrt n}))$. The exponents sum
geometrically, so $3\text{-UNSAT}\in\NP$.

\paragraph{Second recursion. Finding representative lists.}
Fix this polynomial-time verifier for $3$-UNSAT before choosing
a new $p_1$. We now find the lists deterministically. Assume $q<s\le S$
and $r\le2^s$, since the other tests are direct.

Let $\mathcal F$ consist of both membership predicates from every
padded vector description in Lemma~\ref{lem:sample-ext}(2), treating
malformed descriptions as zero. The extra bit selects a side, so
$|\mathcal F|\le2^{H_*}$, where we set
\[
 H_*=H(r+1)+1,\qquad \tau=\frac{\epsilon}{2h},\qquad
 K=\ceil{8(H_*+1)h^2/\epsilon^2}.
\]
To merge two lists of $K$ vectors, select $K$ positions in their
concatenation, allowing repetition. We want each $f\in\mathcal F$
to have mean on the selection within $\tau$ of its mean on the
concatenation. Independent uniform draws fail with probability at
most $2^{H_*+1}e^{-2K\tau^2}\le2^{H_*+1}e^{-4(H_*+1)}<1$ by
Hoeffding's inequality and a union bound.

Can a given prefix of positions be completed to such a selection?
The input consists of $s,r$, unary $K$, rational $\tau$, the two
lists and the prefix. Check $s\le\log K$ and $H_*\le K$ before
forming large powers. These hold here and ensure polynomial lengths
for the descriptions. The problem is independent of $p_1$.

Guess a completion. A violating predicate has a short description
and its means can be compared exactly in polynomial time. Encode
existence of a violation as a $3$-CNF. The fixed $3$-UNSAT verifier
certifies that no violation exists. This gives a nondeterministic
polynomial-time algorithm for the prefix problem. By Cook--Levin
we can encode it in $3$-CNF in time and length at most $z^{C_0}$
for inputs of length $z$, fixing $C_0\ge1$ before $p_1$.

A prefix query contains no table. Since $r\le2^s$, $s\le E$ and
$h=O(L_0)$, its length $z$ is polynomial in $2^E$ and $L_0$,
including $O(E+\log h)$ bits for the denominator of $\tau$.
The same bound holds for the sample formula and protocol recovery
queries. Thus $\log z\le a'E+O(\log L_0)$ for some fixed
integer $a'\ge1$. Take $p_1=\max\{16,\ceil{4a'C_0}\}$.
Then $C_0\log z\le L_0/4+O(\log L_0)$, so all recursive
queries have length at most $n^{1/4+o(1)}\le\sqrt n$ even with
the comparison padding.

To build a representative list for a current label set, pad it by
repetitions to a power of two as in Lemma~\ref{lem:sample-3cnf}.
Place $K$ copies of each leaf's vector at the leaves of a balanced
binary tree, retaining the labels locally. At each node, merge the two
child lists by extending a feasible prefix one position at a time.
At most $2K^2$ recursive decisions suffice per merge. Since the two
subtrees have equal size, averaging their empirical means adds at
most $\tau$ to the larger child error. At the root the error on every
predicate is at most $h\tau=\epsilon/2$.

Every label description that arises by extension has an equivalent
vector description. If its set contains the output list, its empirical
mean there is one. Its missing mass on the padded set is at most
$\epsilon/2$, hence it misses at most an $\epsilon$ fraction of the
original labels. Thus both lists are representative. Test the resulting
$K\times K$ sample by Lemma~\ref{lem:sample-3cnf}(2). If the sample
has depth greater than $s$, so does $M$. Otherwise recover its protocol
and extend it. Lemma~\ref{lem:group-cover} now implements the full test.

All recursive calls are correct by induction on length. The balanced
trees, the number of tests and the work outside recursive calls are
polynomial in $n$, so the same recurrence as before gives deterministic
polynomial time for $3$-SAT. This proves $\PP=\NP$.
\end{proof}

\begin{remark}[Quasipolynomial reductions]
Let $1\le B\le A$. Suppose a deterministic reduction in time
$2^{O((\log n)^A)}$ outputs $M,s$ with $\log T=O((\log n)^B)$,
$D(M)\le s$ on satisfiable inputs and $D(M)>s$ otherwise.
If $D(M)/(s+1)^3\to\infty$ on unsatisfiable inputs,
Theorem~\ref{thm:intro-algo} decides the resulting promise in
$T\polylog T$ bit operations for sufficiently large inputs.
This excludes the time to produce the table.

Independently, if $D(M)\ge g(s)$ on unsatisfiable inputs with
$g(t)/t^{AB}\to\infty$, then $3$-SAT is decidable in
$2^{O((\log n)^A)}$ time. Here is how to adapt the two recursions.
Accept if $s\ge U(M)$ and test $s\le q$ exactly. Otherwise use
$E=S=s+\ceil{\log(L_0+1)}^2$. Now $h=O(L_0^B)$, $\log b\le E/2$
eventually and $c=O(\log L_0)$. On unsatisfiable inputs
$g(s)\le D(M)=O(L_0^B)$ forces $s=o(L_0^{1/A})$. Moreover
$s>q$ and $g(s)/s\to\infty$ give $D(M)>s+c$ eventually.

In the first recursion only the high certificate is needed.
On unsatisfiable inputs the sample formula has log length
$O(E+\log L_0)=o(L_0^{1/A})$. Reject oversized certificates by
requiring recursive formulas of length at most $\sqrt n$.
This gives a $3$-UNSAT verifier in time $2^{O(L_0^A)}$, since
$E=O(L_0^B)$ on every remaining input.

In the second recursion the prefix verifier now takes
$2^{O((\log z)^A)}$ steps. On unsatisfiable inputs
$\log z=O(E+\log L_0)=o(L_0^{1/A})$, so this is $n^{o(1)}$.
Run it for at most $\floor{n^{1/C}}$ steps in the Cook--Levin
encoding, choosing a fixed $C$ large enough to keep the formula
within $\sqrt n$. Accept if a query is oversized or no feasible
extension is found. These exceptions cannot occur on large
unsatisfiable inputs. Rejection still requires high rank or a
sample of depth greater than $s$, impossible on satisfiable inputs.
At each level the work and number of calls are $2^{O(L_0^A)}$.
The logarithms sum geometrically as the input length falls to
$\sqrt n$ at each call.
\end{remark}

\section{A growing gap for matrices of equal rank}\label{sec:growing-gap}

We now allow quasipolynomial time. To prove
Theorem~\ref{thm:intro-growing} we first turn a graph with a shallow
coloring circuit into a communication problem. We then construct the
graph and use restricted interlacing to fix the rank. On satisfiable
inputs the resulting protocol attains the rank lower bound. On
unsatisfiable inputs the fractional zero-cover bound forces nearly
maximum depth. We finish with Corollary~\ref{cor:intro-char}.

Take $\eta,p$ rational. This loses no generality, since we can
slightly decrease $\eta$ and then $p$ while keeping
$p>1/(2\eta)$. Write $\gamma=1/2-\eta\in(0,1/2)$, so
$p>1/(1-2\gamma)$.

\subsection{Polynomial evaluations and search in shallow coloring circuits}

In Section~\ref{sec:fixed-gap} the players exchanged colors for
$b^2$ vertices. For growing $b$ this is too expensive. We use fewer
vertices per block and recover a disagreement by searching a circuit
for a differing color bit.

Let $H$ be a simple graph on $\{0,1\}^A$ with independence number
$\alpha$. Fix integers $b\ge2$ and $t,R,h\ge1$ with $2^R\ge2b$,
$B=tA=bR$ and $L=bB$. Read each of the $b$ blocks in two ways.
As a tuple $v=(v_1,\ldots,v_t)$ of vertices it defines the adjacency
test $K(v,v')=\indic{\exists\ell\in[t]\colon\{v_\ell,v'_\ell\}\in E(H)}$.
As $b$ coefficients over $\FF_{2^R}$ it specifies a polynomial of
degree below $b$. Write $a_u(v)$ for its value at the $u$th of
$2b$ fixed distinct points. Any $b$ values recover $v$ by
interpolation, an $\FF_2$-linear map of circuit depth $O(\log B)$.
Trial division finds an irreducible polynomial defining this field
in time $2^{O(R)}$.

\begin{proposition}[Communication bounds from a graph coloring]
\label{prop:poly-comm}
Given $H$ and $b,t,R,h$ as above, one can construct a symmetric
$2^L\times 2^L$ Boolean matrix $F$ with zero diagonal and a partition
of $F^{-1}(1)$ into disjoint $1$-rectangles in deterministic time
$\poly(2^L,\log h)$. Set
\[
 M_0=16b,\qquad E_0=b\ceil{\log(4b)}+\floor{M_0/h}R,\qquad
 P_0=2b+\floor{M_0/h}R.
\]
Let $e_*\le h M_0$ be the integer defined below in~\eqref{eq:e-star}.
\begin{enumerate}
\item Suppose $H$ has a proper coloring by $c$-bit strings and each
color bit is computed from the vertex name by a fan-in-two Boolean circuit
of depth at most $d$. Then
\begin{equation}\label{eq:poly-comm-upper}
  D(F) \le R e_* + O\big(b(tc+d+\log B) + B\log b\big),
\end{equation}
even under strict alternation with either player starting.
\item For every $H$,
\begin{equation}\label{eq:poly-comm-lower}
  \log C_0^*(F) \ge L - b\log\Big(t\,2^{A+E_0} + (2^{P_0}\alpha)^t\Big),
  \qquad
  \Pi_1(F) \le b\,2^{B+2b+R e_*}.
\end{equation}
If $E(H)\ne\varnothing$, then over every field $\FF$,
$(b-1)\min(h,b)R\le R e_*\le\log\rank_{\FF}F\le\log\Pi_1(F)$.
\end{enumerate}
\end{proposition}

For $i\ne j$ we order the evaluation points of block $i$ by a
permutation $\pi_{ij}$. We need the following bound on first ranks.

\begin{lemma}[Permutations with small subset minima]\label{lem:poly-orders}
In deterministic time $2^{O(b)}$, one can construct bijections
$\pi_{ij}:[2b]\to[2b]$ for all distinct $i,j\in[b]$ such that, for every
$i\in[b]$ and every $S\subseteq[2b]$ with $|S|\ge b$,
\[
  \sum_{j\ne i}m_{ij}(S)\le M_0=16b,
  \qquad m_{ij}(S)=\min_{u\in S}\pi_{ij}(u).
\]
\end{lemma}

\begin{proof}
Use the greedy construction from the proof of~\eqref{eq:min-sum}
with $m=2b$, $k=b$ and $\tau=1/2$. For each fixed $i$ the total
weight after $b-1$ orders is at most
$\binom{2b}{b}2^{b-1}<8^b<(5/4)^{16b}$. Since $z=5/4$, each
$b$-set satisfies the bound, hence so does every larger set.
The exponents in the weights are at most $2b^2$, so dyadic sums
over at most $4^b$ sets have $O(b^2)$ bits. Scanning all sets for
each choice takes $2^{O(b)}$ time in total.
\end{proof}

As in Section~\ref{sec:fixed-gap}, a set $S$ of disagreements in block $i$
determines which positions in the other blocks must agree. For
$1\le i<j\le b$ and nonempty $S,S'\subseteq[2b]$, define
\[
  W_{ij}(S) = \{u\in[2b] : h\,\pi_{ji}(u) < m_{ij}(S)\},
  \qquad
  W_{ji}(S') = \{u\in[2b] : \pi_{ij}(u) \le h\,m_{ji}(S')\},
\]
and put $W_i(S)=\bigcup_{j\ne i}(\{j\}\times W_{ij}(S))$.
Comparing $m_{ij}(S)$ and $h\,m_{ji}(S')$ shows that exactly one
of $W_{ij}(S)\cap S'$ and $W_{ji}(S')\cap S$ is nonempty.
For $|S|\ge b$, Lemma~\ref{lem:poly-orders} bounds $|W_i(S)|$
by $hM_0$, with at most $\floor{M_0/h}$ positions in later blocks.

For $x=(x^{(1)},\ldots,x^{(b)})$ and $y=(y^{(1)},\ldots,y^{(b)})$, let
$S_i(x,y)=\{u\in[2b] : a_u(x^{(i)})\ne a_u(y^{(i)})\}$.
Define $F(x,y)=1$ if and only if some block $i\in[b]$ passes the test
\begin{equation}\label{eq:poly-entry}
  K(x^{(i)},y^{(i)}) = 1
  \qquad\text{and}\qquad
  a_u(x^{(j)}) = a_u(y^{(j)})\quad\text{for all }(j,u)\in W_i(S_i(x,y)).
\end{equation}
Thus $F$ is symmetric with zero diagonal. When $K=1$, the polynomials
differ, so $|S_i|\ge b+1$. Shrinking $S_i$ only adds checks. The
comparison of minima prevents two blocks from passing. As $b$
evaluations in a block determine the rest, the number of symbols
needed for the equality checks is
\begin{equation}\label{eq:e-star}
  e(i,S) = \sum_{j\ne i}\min\big(b,|W_{ij}(S)|\big),
  \qquad
  e_* = \max\big\{e(i,S(v,v')) : i\in[b],\ K(v,v')=1\big\} \le h M_0,
\end{equation}
where $S(v,v')=\{u:a_u(v)\ne a_u(v')\}$ and $e_*=0$ if
$E(H)=\varnothing$. Record the unique passing block $i$, row label
$x^{(i)}$, disagreement set $S_i$ and common values of the $e(i,S_i)$
selected symbols in a fixed order. Once $x^{(i)}$ is fixed, $K$ and
$S_i$ constrain only the column, and the recorded symbols constrain
the two inputs separately. Grouping the entries by record thus
partitions the ones into at most $b\,2^{B+2b+R e_*}$ rectangles
in time polynomial in $2^L$ and $\log h$.

For the zero-cover bound we count diagonal entries by exposing
one block at a time.

\begin{lemma}[Restricting a large fiber in a zero rectangle]\label{lem:diag-filter}
Suppose $\mathcal A\subseteq(\{0,1\}^B)^b$ satisfies $F(x,y)=0$ for all
$x,y\in\mathcal A$. Fix $i\in[b]$ and a prefix of blocks $1,\ldots,i-1$
that occurs in $\mathcal A$. Let $X$ be the set of labels in block $i$
that extend this prefix. For each $v\in X$, choose one $x(v)\in\mathcal A$
with the given prefix and block $i$ equal to $v$.

Fix $\ell\in[t]$ and $z\in\{0,1\}^A$. If the fiber
$X_z=\{v\in X:v_\ell=z\}$ has size $|X_z|>2^{E_0}$, then there exist a
nonempty $Y_z\subseteq X_z$ and $S\subseteq[2b]$ with $|S|\ge b$ satisfying
both of the following conditions.
\begin{enumerate}
\item The representatives $x(v)$, $v\in Y_z$, agree on every symbol
$(j,u)\in W_i(S)$ with $j>i$.
\item For every $u\in S$ and $\alpha_0\in\FF_{2^R}$, fewer than
$|Y_z|/(4b)$ labels $v\in Y_z$ satisfy $a_u(v)=\alpha_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Start with $X_z$ and $S=[2b]$. Fix a most frequent tuple of values
on the later positions of $W_i(S)$. Whenever some $u\in S$ has an
evaluation value occurring on at least a $1/(4b)$ fraction of the
remaining labels, keep that class and delete $u$ from $S$. Fix a
most frequent tuple on any newly required later positions.

Through $b$ deletions the later positions are nested and number at
most $\floor{M_0/h}$ altogether. Thus at least a fraction
$2^{-R\floor{M_0/h}}(4b)^{-b}\ge2^{-E_0}$ would remain. This gives
more than one label agreeing on $b$ evaluations, impossible by
interpolation. The process stops earlier with the desired $Y_z$.
\end{proof}

\begin{lemma}[Rank from column differences]\label{lem:col-diff-rank}
If $E(H)\ne\varnothing$, then over every field $\FF$,
$\log\rank_{\FF}F\ge R e_* \ge(b-1)\min(h,b)R$.
\end{lemma}

\begin{proof}
Choose $(i,v,v')$ attaining $e_*$ and put $S=S(v,v')$. In block
$j\ne i$ fix one label per tuple of values on $W_{ij}(S)$.
Interpolation gives $2^{R\min(b,|W_{ij}(S)|)}$ tuples, hence
$2^{R e_*}$ profiles across the other blocks.

Use the rows with these profiles and $v$ in block $i$. For each
profile subtract the column with $v$ from the one with $v'$ in that
block. On the matching row the difference is $1-0=1$. On a different
row, block $i$ fails in both columns, by a failed equality or by
$K(v,v)=0$. Any competing block $j$ with $K=1$ has different labels,
hence different tuples on $W_{ij}(S)$ by our choice of representatives.
Thus $S_j$ meets $W_{ij}(S)$ and $W_{ji}(S_j)$ misses $S$.
All its checks give the same result in both columns. The differences
therefore restrict to the identity over every field.
Finally $i=b$ gives the lower bound on $e_*$ since every
$W_{bj}(S)$ contains at least $\min(h,b)$ positions.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:poly-comm}]
\emph{The protocol.}
Fix a proper $c$-bit coloring of $H$ with circuits of depth at most $d$.
Alice and Bob exchange all $bt$ vertex colors in $2btc$ alternating bits.
They retain the blocks whose $tc$-bit color tuples differ. Every block
with $K=1$ survives, and every surviving block has $x^{(i)}\ne y^{(i)}$.

While $p\ge 2$ candidates remain, let $i$ be the smallest candidate and
set $a_0=\ceil{M_0/(p-1)}$. For each other candidate $j>i$, take the first
$\min(a_0,2b)$ positions of block $i$ in the order $\pi_{ij}$. The union
contains at least $b$ positions. Otherwise its complement would contain
a $b$-subset $S$ with $\sum_{j\ne i}m_{ij}(S)>(p-1)a_0\ge M_0$,
contradicting Lemma~\ref{lem:poly-orders}.

Choose publicly $b$ positions from the union and a differing color
bit of block $i$. Composing interpolation with the circuit for this
bit gives depth $d+O(\log B)$. Starting at the output, the players
exchange values on the incoming wires and follow one where the values
differ~\cite{kw88}. In $O(d+\log B)$ bits they reach a differing
input and thus an unequal symbol at a selected position $u^*$.

Choose a candidate $j>i$ with $\pi_{ij}(u^*)\le a_0$. Comparing the first
$\min(a_0,2b)$ symbols of block $i$ in this order determines the first
mismatch $m=m_{ij}(S_i)\le a_0$ in $O(a_0(R+1))$ bits. Now compare the
first $\floor{(m-1)/h}<a_0$ symbols of block $j$ in the order $\pi_{ji}$.
A mismatch rules out $i$. Otherwise $m\le h\,m_{ji}(S_j)$, and the
mismatch at rank $m$ in block $i$ rules out $j$.

Summing over $p$ costs $O(b(R+1)\log b)$ bits for the comparisons.
With no candidate return zero. For a sole candidate $i$ the players
exchange their block labels in $2B$ bits to compute $K$ and $S_i$.
If $K=1$, split the $R e(i,S_i)$ bits to be compared into halves,
padding by a bit if needed. Alice sends one half, Bob the other,
in alternation. Two agreement bits finish the test at a cost of
at most $R e_*+3$ bits. Since $B=bR$, this gives~\eqref{eq:poly-comm-upper}.

\emph{The fractional cover bound.}
For a zero rectangle $U\times V$ take $\mathcal A=U\cap V$ in
Lemma~\ref{lem:diag-filter}. At a fixed prefix and coordinate call
$z$ large if $|X_z|>2^{E_0}$. Record its set $S$ and common later
values from the lemma. There are at most
$2^{2b+R\floor{M_0/h}}=2^{P_0}$ records.

Two large vertices $z,z'$ with the same record are nonadjacent.
Indeed, fix $v\in Y_z$ and draw $v'\in Y_{z'}$ uniformly. The chance
of any agreement on $S$ is less than $|S|/(4b)\le1/2$. Thus we can
arrange $S\subseteq S_i(x(v),x(v'))$. The representatives agree on
$W_i(S)$ by their common prefix and record. An edge would make
block $i$ pass~\eqref{eq:poly-entry}, contradicting the zero rectangle.

There are at most $2^{P_0}\alpha$ large vertices per coordinate and
at most $t2^{A+E_0}$ labels with a small coordinate fiber. Thus at
most $t2^{A+E_0}+(2^{P_0}\alpha)^t$ labels extend any prefix.
Raise this bound to the $b$th power to bound $|U\cap V|$. Assign
its reciprocal as weight to each diagonal zero and zero elsewhere.
Every zero rectangle has weight at most one, proving the cover bound
in~\eqref{eq:poly-comm-lower}. The partition above and
Lemmas~\ref{lem:col-diff-rank} and~\ref{lem:basic-bounds} give the rest.
\end{proof}

\subsection{A verifier with several lists of queries and a Gowers norm bound}

We build the graph for Proposition~\ref{prop:poly-comm} from a graph
$J$ of local answers to a verifier. From $s$ lists of $m$ queries
each, the verifier tests all $m^s$ tuples, one query per list.
Sharing queries keeps the colors short but makes the tests dependent.
We first analyze independent draws within the lists. The next
subsection reduces the randomness and constructs $J$ and $H$.

Fix integers $s\ge 3$, $a\ge 1$, and $\kappa\ge 1$. For a $3$-SAT formula
of sufficiently large bit length $n$, set
\begin{equation}\label{eq:qp-scales}
  w = \ceil{(\log n)^{1/\kappa}},
  \quad
  k = \ceil{\log w},
  \quad
  m = w^a,
  \quad
  M = m^s,
  \quad
  u = M w^9,
  \quad
  g = M w^{\kappa+9} k^2.
\end{equation}
Here $M$ counts the tests, $u$ is the number of equations used in each
test, and $g$ is the length of a vertex name in $J$.

\paragraph{The prime field and noisy $3$-LIN equations.}
We need a fixed prime field with a nontrivial $j$th root of unity
for each $2\le j<s$. Put $l=\operatorname{lcm}(6,2,\ldots,s-1)$.
Take a prime divisor $q$ of the cyclotomic value $\Phi_l(l)>1$.
Since $\Phi_l(0)=1$, $q\nmid l$, so $l\bmod q$ has order $l$.
Hence $q\ge l+1\ge7$ and $\rho_j=l^{l/j}\in\FF_q^\times$ has
order $j$. Write $e(t)=\exp(2\pi\mathrm i t/q)$ and
$\widehat f(\xi)=\E_x[f(x)e(-\xi\cdot x)]$.

In a projection game the questions and one player's answer determine
the required answer of the other. By Dinur and
Steurer~\cite[Corollary 1.2, Theorem 4.7]{ds14}, if the value is at
most $1-\eta_1$, the probability of winning all $t_0$ independent
copies is at most $(1-\eta_1^2/16)^{t_0}$ even when each player sees
all their questions at once.

\begin{lemma}[A $3$-LIN system with a guarantee for each equation]
\label{lem:noisy-3lin}
Set $\epsilon_0=2^{-(2sa+10)}$ and $\Delta=16^{-k}$. In deterministic time
$2^{O(k\log n)}=2^{O(w^\kappa\log w)}$, one can map a length-$n$ $3$-SAT
formula $\varphi$ to a list of $N_{\mathrm{row}}=2^{O(w^\kappa\log w)}$
linear equations over $\FF_q$. Each row $W$ has the form
\[
 h_1 z_{v_1}+h_2 z_{v_2}+h_3 z_{v_3}=d_W,\qquad
 v_1<v_2<v_3,\qquad h_1,h_2,h_3\in\FF_q^\times.
\]
\begin{itemize}
\item If $\varphi$ is satisfiable, there is a distribution on assignments
$z$ such that each individual equation fails with probability at most
$\epsilon_0^k\le (M u w)^{-1}$.
\item If $\varphi$ is unsatisfiable, every assignment $z$ violates at least
a $\Delta$ fraction of the equations, where $u\Delta^2\ge M w/256$.
\end{itemize}
\end{lemma}

\begin{proof}
Following Khot~\cite[Section 10.7]{khot03}, we first obtain a
polynomial-size system with individual error $\epsilon_0$ in the
$\YES$ case and violation fraction at least $1/4$ in the $\NO$ case.

Apply Dinur's gap theorem~\cite[Corollary 4.2]{dinur07}. Replace
tautologies by satisfiable clauses on fresh variables, remove
duplicate literals and pad short clauses with fresh variables in all
sign patterns. This gives three distinct variables per clause and
preserves satisfiability. In the $\NO$ case every assignment still
violates a constant fraction $\eta_0>0$ of clauses since each failed
clause gives at least one failure among at most eight replacements.

Ask one player for a satisfying assignment to a uniform clause and the
other for the bit of a uniform variable in it. In the $\NO$ case they
disagree with probability at least $\eta_0/3$. Put $\theta=\epsilon_0/4$
and $\nu=\theta/64$. Repeat $t_0=O(1)$ times for value at most $\nu$.
Append a label in $[D_1]$ to each answer and require agreement on it.
For variable and clause questions $(v,w')$ the projection
$\pi:Y_0=[7]^{t_0}\times[D_1]\to X_0=\{0,1\}^{t_0}\times[D_1]$
reads the requested bits and copies the label.

Use tables $A_v:\FF_q^{X_0}\to\FF_q$ and
$B_{w'}:\FF_q^{Y_0}\to\FF_q$ folded under constant shifts, meaning
$A_v(f+c\mathbf1)=A_v(f)+c$ and similarly for $B_{w'}$. Store one
variable per orbit. Draw the questions, independent uniform inputs
$f,g'$ to the two tables, and independent noise $\mu$ on $Y_0$.
Each coordinate is uniform in $\FF_q$ with probability $\theta$
and zero otherwise. Impose
\[
 A_v(f)+B_{w'}(g')-B_{w'}(g'+f\circ\pi+\mu)=0 .
\]
For each $y\in[7]^{t_0}$ require at most $2\theta D_1$ nonzero
entries among $\mu(y,j)$, $j\in[D_1]$. Each count has mean and
variance at most $\theta D_1$. Chebyshev's inequality and a union
bound retain at least $3/4$ of the draws for a large constant $D_1$.

In the $\YES$ case evaluate each input at the answer supplied by a
satisfying assignment with a common uniform label $j$. For each
retained equation only the chosen noise entry can cause failure,
with probability at most $2\theta<\epsilon_0$.
In the $\NO$ case fix the tables and first allow all noise vectors.
For $c\in\FF_q^\times$ let $\phi=e(c A_v)$ and $\psi=e(c B_{w'})$
pointwise. For fixed questions, the expectation of $e(c\,\cdot)$ applied
to the left side of the equation is
\[
 \sum_\beta |\widehat\psi(\beta)|^2\widehat\phi(\pi_*\beta)
            (1-\theta)^{|\supp\beta|},
 \qquad
 (\pi_*\beta)_x=\sum_{y:\pi(y)=x}\beta_y.
\]
Averaging over $g'$ equates the two frequencies of $\psi$, averaging
over $f$ gives the coefficient of $\phi$, and each nonzero noise
frequency contributes $1-\theta$. Folding forces each frequency
with nonzero coefficient to have coordinate sum $c\ne0$.

By Parseval the players can independently draw $\alpha,\beta$ from
$|\widehat\phi|^2,|\widehat\psi|^2$ and answer uniformly from their
supports. If $\alpha=\pi_*\beta$, each element of $\supp\alpha$
has a preimage in $\supp\beta$, so they win with probability at
least $1/j$ for $j=|\supp\beta|$. Thus
$\E_{v,w',\beta}[|\widehat\phi(\pi_*\beta)|^2/j]\le\nu$.
Cauchy--Schwarz bounds the absolute character expectation by
$\sqrt{\nu\max_{j\ge1}j(1-\theta)^{2j}}\le\sqrt{\nu/\theta}=1/8$.
Character expansion gives acceptance at most
$(1+(q-1)/8)/q\le1/4$ before pruning and at most $1/3$ afterward.

Clear denominators by multiplicities. After folding, a row has
three distinct variables unless its two $B_{w'}$ entries cancel
up to a constant. Replace a resulting $\alpha x=d$ by
$\alpha x+y+z=d$ and $-\alpha x+y+z=-d$ with fresh $y,z$.
Setting $y=z=0$ preserves the individual error. Subtraction recovers
the original equation since $q$ is odd. Each failed row therefore
still forces a failure. At least $2/3$ failed before splitting, and
the length at most doubles, leaving violation fraction at least
$1/3\ge1/4$.

Tensor the base system $A_{\mathrm{base}}z=b$ as
in~\cite[Section 4.4]{pon08}. Let $a_0=b$ and $a_1,\ldots,a_t$
be the columns of $A_{\mathrm{base}}$. Use right side $b^{\otimes k}$
and all columns $a_{i_1}\otimes\cdots\otimes a_{i_k}$ except the
one indexed by $0^k$. In the $\YES$ case draw $k$ independent base
assignments $z^{(j)}$. Expand the residual
$\bigotimes_{j=1}^k(b-A_{\mathrm{base}}z^{(j)})$ by assigning
$(-1)^{|\{j:i_j\ne0\}|+1}\prod_{j:i_j\ne0}z_{i_j}^{(j)}$
to variable $(i_1,\ldots,i_k)$. A row fails only if all its
factors fail, with probability at most $\epsilon_0^k$.

In the $\NO$ case, grouping by $i_1$ writes any residual as
$b\otimes U+\sum_{i=1}^t a_i\otimes U_i$, where $U$ is a residual of
order $k-1$. At each nonzero coordinate of $U$, divide the corresponding
fiber in the first factor by that coordinate. The result is a residual
of the base system, with relative Hamming weight at least $1/4$.
Induction gives relative weight at least $4^{-k}$.

Each tensor row has between $3^k$ and $4^k$ nonzero variable terms.
Replace a row of length $r'>3$ by a chain of $r'-2\le 4^k$ three-variable
equations using private variables for successive partial sums. Assigning
the actual partial sums preserves the individual failure bound.
A failed row forces a failure somewhere in its chain, so the violation
fraction is at least $4^{-k}/4^k=16^{-k}=\Delta$ in the $\NO$ case.
Taking $k$-th powers of polynomial sizes and expanding the chains takes
$2^{O(k\log n)}$ time. Finally, $k=\ceil{\log w}$ gives
$\epsilon_0^k\le (M u w)^{-1}$ and $\Delta\ge w^{-4}/16$, proving both
numerical bounds.
\end{proof}

\paragraph{Four questions per equation.}
Two variable values determine the third. We compare an answer about
a pair with one about a single variable, revealing only its name
in the latter question.

Choose a uniform row $W$ with multiplicities, then a uniform slot
$i\in\{0,1,2,3\}$. The labels are $p^{(0)}(W)=(v_1,v_2)$ and
$p^{(j)}(W)=(v_j,\star)$ for $j=1,2,3$ with a common dummy $\star$.
Embed $\FF_q^2$ in $\FF_q^4$ by $\iota_0(a,b)=a e_1+b e_2$ and
$\iota_j(a,b)=a e_j+b e_4$. Set $h_W=(h_1,h_2,h_3,0)$.
Composing $\iota_i$ with the quotient by $\langle h_W\rangle$
gives an injection $L_i$ since all three coefficients are nonzero.
The images of slots $0,j$ meet along $L_0(a_j(t))=L_j(t,0)$, since
\begin{equation}\label{eq:slot-axis}
  \iota_0(a_j(t)) - t e_j = \lambda_j(t) h_W,
  \quad
  a_1(t)=(t,0),\ a_2(t)=(0,t),\ a_3(t)=(-h_1 t/h_3,-h_2 t/h_3),
\end{equation}
where $\lambda_1(t)=\lambda_2(t)=0$ and $\lambda_3(t)=-t/h_3$.

Take $u$ independent copies, writing $W,p$ for the lists of rows
and labels. Append a tail of $\ell=2sm$ coordinates on which every
map acts as the identity. This gives the blockwise embedding
$\iota_{W,p}:V=(\FF_q^2)^u\oplus\FF_q^\ell\to
Y=(\FF_q^4)^u\oplus\FF_q^\ell$. Let $H_i$ equal $h_{W_i}$ in
block $i$ and zero elsewhere. Write $L_{W,p}$ for this embedding
modulo the span of the $H_i$. A proof consists of arbitrary tables
$F_p:V\to\FF_q$ and tables $G_W:Y\to\FF_q$ folded by
\begin{equation}\label{eq:coset-fold}
  G_W(y + t H_i) = G_W(y) + t d_{W_i}
  \qquad (y\in Y,\ t\in\FF_q,\ i\in[u]).
\end{equation}
For each coset we store just the value at its unique representative
with third coordinate zero in every block. The rule determines all
other values in that coset.

In the \emph{independent experiment}, draw $p$ from its marginal and draw
$s$ lists of $m$ independent uniform vectors $x_{r,i}\in V$, with
$r\in[s]$ and $i\in[m]$. For each tuple $I=(i_1,\ldots,i_s)\in[m]^s$,
independently draw $W_I$ from the conditional law of $W$ given $p$ and test
\begin{equation}\label{eq:tuple-test}
  G_{W_I}\!\left(\iota_{W_I,p}\sum_{r=1}^s x_{r,i_r}\right)
  = \sum_{r=1}^s F_p(x_{r,i_r}).
\end{equation}
For fixed proof $(F,G)$, labels $p$, and queries $(x_{r,i})$, let $P_I$
be the probability over $W_I$ that test~\eqref{eq:tuple-test} passes.
For $c\in\FF_q^\times$ set
$H_{p,c}(x)=\E_{W\mid p}[e(c G_W(\iota_{W,p}x))]$.

Every other tuple omits at least one of the $s$ vectors in a given
sum. This lets us use repeated Cauchy--Schwarz to bound correlations
by the Gowers $U^s$ norm. For $f:V\to\CC$ and $k'\ge2$, recall
\[
  \|f\|_{U^{k'}}^{2^{k'}}
  = \E_{x,t_1,\ldots,t_{k'}\in V}
    \prod_{S\subseteq[k']} \mathcal C^{|S|} f\!\left(x+\sum_{i\in S}t_i\right) \ge 0,
\]
where $\mathcal C$ denotes complex conjugation. We will reduce the order
of the norm one step at a time, keeping the same row list $W$ in each
pair of evaluations so that~\eqref{eq:coset-fold} still applies.

\begin{lemma}[Reducing the order of the Gowers norm]
\label{lem:gowers-step}
Fix $2\le k'<s$ and let $\rho=\rho_{k'}$, so $\rho\ne 1$ and
$\rho^{k'}=1$. Let $W$ have any finite distribution. For functions
$f_W:V\to\CC$ bounded in modulus by $1$, set
\[
 H_0(x)=\E_W[f_W(x)],\qquad
 B_b(x)=\E_W[f_W(x)\overline{f_W(\rho x+b)}].
\]
There is a constant $\gamma_{k'}\in(0,1]$ depending only on $(q,k',\rho)$
such that
\[
 \|H_0\|_{U^{k'+1}}\le
     \big(\E_{b\in V}\|B_b\|_{U^{k'}}\big)^{\gamma_{k'}}.
\]
\end{lemma}

\begin{proof}
Write $t=(t_1,\ldots,t_{k'})$, $t_S=\sum_{i\in S}t_i$, and
$K(x,t)=\prod_{\varnothing\ne S\subseteq[k']}\mathcal C^{|S|}H_0(x+t_S)$.
Split the cube into two opposite faces. Applying Jensen's inequality
in $W$ before expanding the square keeps the same $W$ in both factors.
We write the second independent point as $\rho x+b$ with $b$ uniform
and independent of $x,t$. This gives
\begin{align*}
  \|H_0\|_{U^{k'+1}}^{2^{k'+1}}
  &= \E_t\big|\E_x H_0(x)K(x,t)\big|^2\\
  &\le \E_{t,W}\big|\E_x f_W(x)K(x,t)\big|^2\\
  &= \E_{b,x,t}\big[B_b(x)K(x,t)\overline{K(\rho x+b,t)}\big].
\end{align*}

For fixed $b$ absorb the shift into the conjugated functions. The
forms have coefficient vectors $v_0=(1,0)$ and
$v_{r,S}=(r,\mathbf 1_S)$ for $r\in\{1,\rho\}$ and
$\varnothing\ne S\subseteq[k']$. The function at $v_0$ is $B_b$.
To use Manners's theorem we compute each form's true complexity,
the largest $j$ for which its $j$th tensor power lies in the span
of the others. This is one less than the minimum degree of a
homogeneous polynomial separating the vector from the others.
Indeed, tensor coordinates are monomials, and multiplying by a
linear form nonzero at the vector preserves separation.

Write $(U,Z)\in\FF_q\times\FF_q^{k'}$ for the coefficient coordinates.
For a polynomial $P(Z)$ of degree at most $k'$ with $P(0)=0$, let
$P^{[k']}(Z)$ be homogeneous of degree $k'$ and agree with $P$ on
$\{0,1\}^{k'}$. In each monomial one can increase the exponent of a
variable already present to reach degree $k'$. Since $\rho^{k'}=1$,
\[
 U^{k'}-\Big(1-\prod_{i=1}^{k'}(1-Z_i)\Big)^{[k']}
\]
vanishes on every $v_{r,S}$ and equals $1$ at $v_0$. A lower-degree
polynomial cannot separate $v_0$. Restricting to $U=1$ would give a
function on the Boolean cube supported only at zero and nonzero there.
Its alternating sum would be nonzero, whereas every monomial of degree
less than $k'$ omits a variable and has alternating sum zero.
Thus the complexity at $v_0$ is $c_0=k'-1\ge 1$.

For $v_{r,S}$ choose $i\in S$ and let $r'$ be the other element of
$\{1,\rho\}$. The polynomial
\[
 (U-r'Z_i)\Big(\prod_{j\in S}Z_j\prod_{j\notin S}(1-Z_j)\Big)^{[k']}
\]
separates $v_{r,S}$ and has degree $k'+1$. Every complexity is therefore
at most $k'=c_0+1$. Manners's theorem~\cite[Definition 1.1.3, Theorem 1.1.8]{manners21}
bounds the modulus of the inner $(x,t)$-expectation by
$\|B_b\|_{U^{k'}}^\theta$ for some $\theta\in(0,1]$ depending only on the
system of forms. Averaging over $b$ and using concavity gives the result
with $\gamma_{k'}=\theta/2^{k'+1}$.
\end{proof}

\begin{lemma}[Soundness of the simultaneous tuple tests]
\label{lem:tuple-product}
If $\varphi$ is unsatisfiable, then for every proof $(F,G)$ and every
$c\in\FF_q^\times$,
\[
 \E_p\|H_{p,c}\|_{U^s}\le\exp(-\Omega_s(u\Delta^2))\le 2^{-10M}
\]
for all sufficiently large $n$. Consequently, for $\tau=1/16$ the
independent experiment satisfies
\begin{equation}\label{eq:indep-prod}
  \E\prod_{I\in[m]^s}(P_I+\tau)
  \le \left(\frac{1}{q}+\tau\right)^M + (1+\tau)^M 2^{-10M}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{From the Gowers norm to a Fourier coefficient.}
Set $d_0=s-2$ and draw independent uniform shifts
$\mathbf b=(b_1,\ldots,b_{d_0})\in V^{d_0}$ independently of $(p,W)$.
Starting from $f_{p,W}^{(0)}(x)=e(c G_W(\iota_{W,p}x))$, put
\[
 f_{p,W}^{(i)}(x)=
 f_{p,W}^{(i-1)}(x)\overline{f_{p,W}^{(i-1)}(\rho_{s-i}x+b_i)},
 \qquad H_p^{(i)}=\E_{W\mid p}[f_{p,W}^{(i)}].
\]
Both factors use the same earlier shifts. Apply
Lemma~\ref{lem:gowers-step} for each fixed $p$ and each prefix of the
shifts, then average using concavity. With
$\Gamma=\prod_{k'=2}^{s-1}\gamma_{k'}>0$, this gives
\[
 \E_p\|H_{p,c}\|_{U^s}
 \le\big(\E_{p,\mathbf b}\|H_p^{(d_0)}\|_{U^2}\big)^\Gamma
 \le\beta^{\Gamma/2},\qquad
 \beta=\E_{p,\mathbf b}\|\widehat H_p^{(d_0)}\|_\infty.
\]
The second inequality follows from Parseval and
$\|f\|_{U^2}^4=\sum_\xi|\widehat f(\xi)|^4\le\|\widehat f\|_\infty^2$
for $|f|\le 1$.

For each $p,\mathbf b$ choose a maximizing frequency
$\xi_{p,\mathbf b}$ and a unit scalar $\omega_{p,\mathbf b}$
rotating its coefficient to the nonnegative real axis. For
independent uniform $x\in V$ we have
\[
 \beta=|\E_{p,W,\mathbf b,x}Z|,\qquad
 Z=\omega_{p,\mathbf b}f_{p,W}^{(d_0)}(x)e(-\xi_{p,\mathbf b}\cdot x).
\]
We turn a large $\beta$ into a strategy in a repeated projection
game. On a uniform row $W$, one player supplies $z=(z_1,z_2)$,
specifying the satisfying triple
$y=(z_1,z_2,(d_W-h_1z_1-h_2z_2)/h_3)$. The other sees just $v_j$
for uniform $j\in[3]$ and must answer $y_j$. These latter answers
define an assignment, which violates at least a $\Delta$ fraction
of the rows by Lemma~\ref{lem:noisy-3lin}. The value is thus at
most $1-\Delta/3$.

\emph{Coset resampling.}
Condition on $\mathcal Q=(W,L_{W,p}x,L_{W,p}b_1,\ldots,L_{W,p}b_{d_0})$
and draw $(p',x',\mathbf b')$ independently from the same conditional
law, giving $Z'$. Then
$\beta^2\le\E|\E[Z\mid\mathcal Q]|^2=\E[Z\overline{Z'}]$.
This expectation averages over the common cosets. The tails agree.
The joint law factors over blocks because the draws and quotient
maps do.

Given a row in one block, this law contains the following component
of weight $\pi_0=3/(16q^{2d_0+1})$. Take slot $0$ in the first copy,
a uniform $j\in[3]$ in the second, zero shifts in both and main
vectors $a_j(t),(t,0)$ for uniform $t\in\FF_q$. Indeed a specified
first slot and vectors have probability $1/(4q^{2(d_0+1)})$.
By injectivity each compatible second slot uniquely determines its
vectors, so has conditional probability at least $1/4$. Compatibility
follows from~\eqref{eq:slot-axis}. Each of the $3q$ outcomes thus
has mass at least $\pi_0/(3q)$.

Choose the components independently and let $S$ index the blocks
using this one. Then $|S|\sim\mathrm{Bin}(u,\pi_0)$. Since the weight
is independent of the row, conditional on $S$ the selected questions
are independent copies of the game.

\emph{Reading the answers from the frequencies.}
For compatible vectors $v,v'$, meaning $L_{W,p}v=L_{W,p'}v'$, write
\[
 \iota_{W,p}v-\iota_{W,p'}v'=\sum_i\alpha_i H_i,\qquad
 T(v,v')=\sum_i\alpha_i d_{W_i}.
\]
The coefficients are unique, and $T$ is linear on compatible pairs.
By~\eqref{eq:coset-fold} it equals the difference between the two
$G_W$ values. The shifts are compatible as well. Hence at each step,
\[
 f_{p,W}^{(i)}(x)\overline{f_{p',W}^{(i)}(x')}
   =e\big(\kappa_i T(x,x')+C_i\big),\qquad
 \kappa_i=c\prod_{j=1}^i(1-\rho_{s-j})\ne 0.
\]
Indeed $C_0=0$, and subtracting the phase at the translated pair
cancels the previous constant and gives $C_i=-\kappa_{i-1}T(b_i,b'_i)$.

Fix $S$, the tails and all data outside $S$, then condition on the
selected game questions. This fixes both lists of labels and shifts,
hence both frequencies and phase multipliers. Only the independent
uniform scalars $t$ remain. In a selected block let $z,z'$ be the
corresponding pairs in $\xi_{p,\mathbf b}/\kappa_{d_0}$ and
$\xi_{p',\mathbf b'}/\kappa_{d_0}$. Complete $z$ to $y$ as above.
Taking the inner product of~\eqref{eq:slot-axis} with $(y,0)$ gives
$\lambda_j(t)d_W-z\cdot a_j(t)+z'_1t=(z'_1-y_j)t$.
Multiplied by $\kappa_{d_0}\ne0$, this is the block's contribution
to the phase of $Z\overline{Z'}$. Averaging over $t$ therefore tests
$z'_1=y_j$. The remaining factors have modulus one, so the modulus
of the conditional average is the indicator of winning every
selected game.

Each player can compute their frequency separately. The first forms
$(v_1,v_2)$ from each row, the second forms $(v_j,\star)$ from each
variable name. Selected shifts vanish and outside data are independent
of these questions. By Dinur and Steurer~\cite{ds14} and the triangle
inequality,
\[
 \beta^2\le\E_S[(1-\Delta^2/144)^{|S|}]
          =(1-\pi_0\Delta^2/144)^u.
\]
Combining this with $\E_p\|H_{p,c}\|_{U^s}\le\beta^{\Gamma/2}$ and
$u\Delta^2\ge Mw/256$ gives the stated norm bound.

\emph{The product over tuples.}
For each $I=(i_1,\ldots,i_s)$, character expansion gives
\[
 P_I=\frac1q+\frac1q\sum_{c\in\FF_q^\times}
 H_{p,c}\Big(\sum_{r=1}^s x_{r,i_r}\Big)
 \prod_{r=1}^s e(-c F_p(x_{r,i_r})).
\]
In the expansion of $\prod_{I\in[m]^s}(P_I+\tau)$, the constant choices
give $(1/q+\tau)^M$. In any other term select a tuple $I$ with nonzero
$c$ and put $z_r=x_{r,i_r}$. Fix $p$ and all vectors outside this tuple.
Apart from $H_{p,c}(\sum_r z_r)$, every factor omits some $z_r$.
Group each factor according to one variable it omits. Successively
applying Cauchy--Schwarz $s$ times removes these groups and bounds the
absolute inner expectation by $\|H_{p,c}\|_{U^s}$. Averaging over $p$
costs at most $2^{-10M}$ per such term. The absolute coefficients sum
to $(1+\tau)^M$, proving~\eqref{eq:indep-prod}.
\end{proof}

\subsection{Small-bias walks, point-line incidences, and the choice of parameters}

Independent samples need too many random bits for a $g$-bit vertex.
To save bits we use a stationary walk $X_1,\ldots,X_l$ with uniform
start and symmetric stochastic transition matrix $T_0$. Let $\Pi$
average uniformly and suppose $\|T_0-\Pi\|_{2\to2}\le\rho$.
For $0\le f_i\le1$ of uniform mean $\mu_i$, put
$D_i=\operatorname{diag}(\sqrt{f_i})$. Splitting off $\Pi$ gives
\[
 \|D_i T_0 D_{i+1}\|_{2\to 2}
 \le\sqrt{\mu_i\mu_{i+1}}+\rho
 \le\sqrt{(\mu_i+\rho)(\mu_{i+1}+\rho)}.
\]
Multiplying these bounds along the walk, including the endpoint factors
$\sqrt{\mu_1}$ and $\sqrt{\mu_l}$, gives
\begin{equation}\label{eq:walk-prod}
  \E\prod_{i=1}^l f_i(X_i) \le \prod_{i=1}^l (\mu_i + \rho).
\end{equation}

On $v$ bits use the small-bias walk of Alon, Goldreich, H{\aa}stad
and Peralta~\cite[Construction 3, Proposition 3]{aghp92}. For
$\rho=2^{-z_0}$ put $f_0=z_0+\ceil{\log v}$. Use $2f_0$ fresh
bits per step to draw uniform independent $\xi,\zeta\in\FF_{2^{f_0}}$.
Add $(\phi(\zeta\xi^i))_{i=0}^{v-1}$ by XOR for a fixed nonzero
binary linear functional $\phi$. The parity characters diagonalize
the walk. For a nonconstant parity, averaging over $\zeta$ gives
zero unless $\xi$ is a root of a nonzero polynomial of degree
below $v$. Thus the eigenvalue has modulus at most
$(v-1)/2^{f_0}\le\rho$. Refreshing an independent uniform tail
preserves the bound by projection onto constants.

\begin{proposition}[The graph of conflicting local answers]
\label{prop:local-graph}
With the parameters of~\eqref{eq:qp-scales}, one can construct a simple
graph $J$ on $\{0,1\}^g$ from a length-$n$ $3$-SAT formula $\varphi$ in
deterministic time $2^{O(g)}$.
\begin{itemize}
\item If $\varphi$ is satisfiable, $J$ has a proper coloring by $O(m)$-bit
strings. Each color bit is computed from the vertex name by a fan-in-two
Boolean circuit of depth $O(w^\kappa\log w)$.
\item If $\varphi$ is unsatisfiable, $\alpha(J)\le 2^{g-M/2}$.
\end{itemize}
\end{proposition}

\begin{proof}
\emph{Binary sampling.}
A uniform row and slot among the $4N_{\mathrm{row}}$ occurrences
in Lemma~\ref{lem:noisy-3lin} gives a marginal label $p_i$. A
uniform occurrence with this label gives $W_i\mid p_i$. To sample
either list or a field element outside the tail, reduce a uniform
$K_0$-bit integer modulo the list length, where
$K_0=w+\ceil{\log\max(4N_{\mathrm{row}},q)}=O(w^\kappa\log w)$.
Each probability increases by a factor of at most $1+2^{-w}$.

First keep these seeds independent and the tails uniform in $\FF_q^\ell$.
For fixed labels and queries the rounded pass probability satisfies
$P'_I+\tau\le(1+2^{-w})^u(P_I+\tau)$. Including labels and query
coordinates, the total factor is $(1+2^{-w})^{u(1+M+2sm)}\le2$
eventually. In the $\NO$ case Lemma~\ref{lem:tuple-product} gives
\[
 U_0:=\E\prod_I\frac{P'_I+\tau}{1+\tau}
 \le 2\left(\frac{1/q+\tau}{1+\tau}\right)^M+2\cdot 2^{-10M}.
\]

\emph{Replacing independent seeds by walks.}
Keep $uK_0$ independent bits for $p$. Generate the conditional row
seeds in a fixed tuple order by a length-$M$ walk on $uK_0$ bits
with $z_0=4$, so $\rho=\tau$. Generate the query lists by $s$
independent length-$m$ walks on $2uK_0$ bits with $z_0=10m^{s-1}$
and fresh uniform tails. All walks start independently and uniformly.

Given $p$ and the queries, \eqref{eq:walk-prod} bounds the probability
of passing the row walk by $\prod_I(P'_I+\tau)$. Divide by $(1+\tau)^M$.
Fix $p$ and all but one query list. The normalized product factors
as $\prod_{i=1}^m f_*(X_i)$ for a single $[0,1]$-valued function.
Indeed each position occurs once with each tuple from the other lists.
Writing $\mu$ for its uniform mean, \eqref{eq:walk-prod} gives
\[
 \E\prod_{i=1}^m f_*(X_i)
 \le (\mu+2^{-10m^{s-1}})^m
 \le 2^{m-1}(\mu^m+2^{-10M}).
\]
Replacing one list at a time by independent states gives $\mu^m$
for each corresponding independent mean. Thus the pass probability
is at most $(1+\tau)^M 2^{sm}(U_0+s2^{-10M})\le2^{-M}$ since
$1/q+\tau<1/4$ and $sm=o(M)$.

Now fix the $sm$ tails to distinct standard basis vectors
$e_1,\ldots,e_{sm}$ of $\FF_q^\ell$ in order. Fixing them earlier
could make $f_*$ depend on the position. This event has probability
$q^{-sm\ell}=2^{-O(m^2)}=2^{-o(M)}$ since $s\ge3$, leaving the
binary seeds uniform. Each fixed proof therefore passes on at most
a $2^{-M/2}$ fraction of the seeds.

\emph{The graph.}
Use the complement of the consistency graph of Feige et
al.~\cite[Definitions 3.3--3.4, Lemma 3.5]{fglss96}. A vertex gives
the seed and $sm$ free answers $a_{r,i}$ for $F_p(x_{r,i})$, each
in $\ceil{\log q}$ bits reduced modulo $q$. The starts use
$(2+2s)uK_0$ bits and the transitions
$O(M\log w+sm(m^{s-1}+\log w))$. Including answers the length is
$O(Mw^{\kappa+9}\log w)\le g$ eventually. Ignore any padding bits.

The basis tails distinguish the queries and all $M$ tuple sums,
since distinct tuples use different subsets of basis vectors.
Embeddings and coset representatives preserve tails. Thus
\eqref{eq:tuple-test} prescribes $M$ distinct stored $G$ entries
after subtracting the offsets in~\eqref{eq:coset-fold}. Join vertices
whose answers disagree at a common stored entry in either family.
An independent set gives consistent partial tables. Extending unused
entries arbitrarily gives a proof passing on every represented seed.
A uniform vertex has a uniform seed, so $\alpha(J)/2^g\le2^{-M/2}$
in the $\NO$ case.

\emph{The coloring.}
In the $\YES$ case a random assignment satisfies all $Mu$ sampled
equations of a fixed vertex with probability at least
$1-Mu\epsilon_0^k\ge1-1/w\ge1/2$ by Lemma~\ref{lem:noisy-3lin}.
Some list of $g+1$ assignments therefore covers all vertices by
a union bound. Use the index of the first successful assignment
$z$ and the $sm$ differences
$\delta_{r,i}=a_{r,i}-z_p\cdot x_{r,i}^{\mathrm{init}}$ as the
color. Here $z_p$ gives the values on the labels with zero at
$\star$, and the superscript denotes the first $2u$ coordinates.
The length is $\ceil{\log(g+1)}+sm\ceil{\log q}=O(m)$ bits.

For each color construct one proof. Use the differences as the
first $sm$ tail coefficients and zeros thereafter in all tables.
Take $F_p$ linear with remaining coefficients $z_p$. For $G_W$
use the three assigned values per row followed by zero. Replace
the triple on each violated row by a fixed satisfying triple to
ensure~\eqref{eq:coset-fold}. No tested row of a vertex of this color
requires replacement. The basis tails give the free answers and
linearity gives the prescribed $G$ answers, proving consistency.

\emph{Circuit depth and construction time.}
Each bit of field multiplication is a parity of pairwise products.
Repeated squaring and balanced prefix XORs compute all walk states in
parallel at depth $O(\log^2 w)$. Occurrence and assignment lookups
take constantly many successive multiplexer trees on
$O(w^\kappa\log w)$-bit addresses. Parallel equation tests, prefix
conjunctions selecting the first successful assignment and field
sums add $O(\log w)$ depth. The assignment list is needed only to
show the circuits exist. Enumerating local answers and conflicts
constructs $J$ in $2^{O(g)}$ time.
\end{proof}

The bound on $\log\alpha(J)$ is close to $g$. To use
\eqref{eq:poly-comm-lower} we need $\log\alpha(H)<A/k$ for a graph on
$A$-bit names. We map each name to a tree of walk seeds. A large set
of names produces too many seeds at some node for every walk to stay
in independent sets of $J$.

\begin{proposition}[The source graph from a tree of point-line incidences]
\label{prop:source-H}
With the parameters of~\eqref{eq:qp-scales}, set $A=M w^{\kappa+10}$
and $j_*=\ceil{\sqrt{\log w}}$. In deterministic time $2^{O(A)}$ one can
construct from $\varphi$ a simple graph $H$ on $\{0,1\}^A$.
\begin{itemize}
\item If $\varphi$ is satisfiable, $H$ has a proper coloring by
$c=O(m\,2^{j_*}w^{\kappa+10})$-bit strings. Each color bit is computed
from the vertex name by a fan-in-two Boolean circuit of depth
$d=O(w^\kappa\log w)$.
\item If $\varphi$ is unsatisfiable, $\log\alpha(H)<A/k$.
\end{itemize}
\end{proposition}

\begin{proof}
\emph{The tree.}
Following Zuckerman~\cite[Section 8.1]{zuckerman07}, pad each
$v$-bit string to three $l=\ceil{v/3}$-bit integers $(a_1,b_1,c_1)$.
Choose a prime $p_*\in(2^l,2^{l+1})$ by Bertrand's postulate.
The children, each of length $v'=2(l+1)$, encode the point
$(b_1,a_1b_1+c_1)$ and line $y=a_1x+c_1$ over $\FF_{p_*}$.
They recover all three integers, so the incidences are distinct.

For $Z\subseteq\{0,1\}^v$ with $|Z|>1$, let $N_*$ be the larger size
of its two child images. If $N_*<2^{3v'/5}$, then
$N_*\le 2^{6(l+1)/5}\le p_*^{5/4}$ for large $v$. Pad the smaller image
to obtain $N_*$ points and $N_*$ lines. Since $N_*>1$, we have
$N_*^{7/8}<N_*<N_*^{8/7}$, and
$N_*^{11}\le p_*^{55/4}=o(p_*^{15})$. The incidence bound of Stevens
and de Zeeuw~\cite[Theorem 3]{sdz17} therefore gives
$|Z|\le C N_*^{22/15}$ for an absolute constant $C\ge 1$. Hence
\[
 \frac{\log N_*}{v'}\ge
 \frac{15v}{22v'}\left(1-\frac{\log C}{\log|Z|}\right)
 \frac{\log|Z|}{v}.
\]

Split through depth $j_*$ from a root of length $A$. At every node
$v\ge(2/3)^{j_*}A$, so $g/v\le(3/2)^{j_*}k^2/w=o(1)$ uniformly.
While $(\log|Z|)/v\ge1/k$, the first two factors on the right have
product tending uniformly to $45/44>1.01$. Starting with $2^{A/k}$
or more strings and following the larger image, we must reach a node
with at least $2^{3v/5}$ strings. Otherwise the ratio at depth $j_*$
would exceed $(1.01)^{j_*}/k>1$ eventually.

\emph{The walks and the graph.}
Read each node string as a walk seed on the $g$-bit vertices of $J$.
Use $g$ bits for the start and $2f_v$ per step with
$z_v=\floor{M/4}$, $f_v=z_v+\ceil{\log g}$.
Keep $D_v=1+\floor{(v-g)/(2f_v)}$ states and ignore leftover bits.
Join two names in $H$ if their states at some common node and step
are adjacent in $J$.

An independent set in $H$ projects at each step of each node to an
independent set in $J$. In the $\NO$ case, Proposition~\ref{prop:local-graph}
bounds the density of each projected set by $2^{-M/2}$. By~\eqref{eq:walk-prod},
the number of $v$-bit strings whose walks stay in the prescribed sets
at every step is at most
\[
 2^v(2^{-M/2}+2^{-z_v})^{D_v}
 \le 2^{v-(z_v-1)D_v}<2^{3v/5}.
\]
Indeed, $(z_v-1)D_v/v\ge ((z_v-1)/(2f_v))(1-g/v)$ and the right side
tends uniformly to $1/2$. This counts distinct strings regardless of
the distribution of the image at the node. The preceding tree argument
now forces $\alpha(H)<2^{A/k}$.

In the $\YES$ case concatenate the $J$ colors at all
$2^{j_*+1}O(A/M)$ or fewer positions. Each bit uses just one path
and walk state. For $x=a_1b_1+c_1<2^{2l+1}$, the estimate
$\floor{x\floor{2^{2l+1}/p_*}/2^{2l+1}}$ is at most one below
$\floor{x/p_*}$, so one correction suffices. Balanced sums of
partial products give depth $O(\log^2 v)$. The path and walk
therefore add $O(j_*\log^2 A)=O(w^\kappa\log w)$ depth.
Trial division for primes and field representations and enumeration
of all pairs take $2^{O(A)}$ time.
\end{proof}

\begin{theorem}[The symmetric reduction before fixing the rank]
\label{thm:unrefined-growing}
For any constants $\eta\in(0,1/2)$ and $p>1/(2\eta)$, there is a
deterministic $2^{O((\log n)^p)}$-time reduction mapping each $3$-SAT
formula $\varphi$ of length $n$ to a symmetric $2^{L_0}\times 2^{L_0}$
Boolean matrix $F$ with zero diagonal, where $L_0=L_0(n)\to\infty$.
The reduction also outputs a partition of $F^{-1}(1)$ into disjoint
$1$-rectangles.
\begin{itemize}
\item If $\varphi$ is satisfiable, then $D(F)\le L_0^{1/2+\eta}$, even
under strict alternation with either player starting.
\item If $\varphi$ is unsatisfiable, then $\log C_0^*(F)\ge(1-o(1))L_0$.
\end{itemize}
\end{theorem}

\begin{proof}
Take rational $1/(1-2\gamma)<p'<p$ and $a=1$. For sufficiently
large fixed $\kappa$, taking $s=\ceil{\kappa(p'-1)/2}\ge3$ gives
\[
 \delta:=\frac{s-3}{2s+\kappa+10}>\gamma,\qquad
 \frac{2s+\kappa+10}{\kappa}<p.
\]
Such a choice exists since the two ratios tend to $(p'-1)/(2p')>\gamma$
and $p'<p$, respectively.

Construct $H$ by Proposition~\ref{prop:source-H}. To ensure an edge,
join every pair differing in the first bit. This cannot increase
$\alpha(H)$, and appending that bit preserves proper coloring.
Apply Proposition~\ref{prop:poly-comm} with $t=w$, $h=w^2$,
$b=m^{s-1}$ and $R=m w^{\kappa+11}$. Then $B=tA=bR=Mw^{\kappa+11}$,
$L_0=bB=w^{2s+\kappa+10}$, and
$hB=M w^{\kappa+13}=L_0^{1-\delta}$. For large $n$, $2^R\ge2b$ and
$h=o(b)$. By Lemma~\ref{lem:col-diff-rank} and the partition bound,
\[
 (1-1/b)hB\le R e_*\le 16hB,\qquad
 R e_*\le\log\rank_{\FF}F\le\log\Pi_1(F)\le R e_*+O(B).
\]
Thus $\log\rank_{\FF}F=(1+o(1))\log\Pi_1(F)=\Theta(L_0^{1-\delta})$.

In the $\YES$ case $bt(c+1)=O(B\,2^{j_*})=o(hB)$ since
$2^{j_*}=w^{o(1)}$. Also $b(d+\log B)=O(bw^\kappa\log w)=o(B)$
and $\log b=O(\log w)$. Thus~\eqref{eq:poly-comm-upper} gives
$D(F)\le(1+o(1))R e_*=O(L_0^{1-\delta})\le L_0^{1/2+\eta}$
eventually, even under strict alternation.

In the $\NO$ case $\log\alpha(H)<A/k$. Applying
$\log(x+y)\le 1+\max(\log x,\log y)$ in~\eqref{eq:poly-comm-lower}
gives
\begin{align*}
 \frac{L_0-\log C_0^*(F)}{L_0}
 &\le \frac1B+\max\left\{\frac{A+E_0+\log t}{B},
                          \frac{P_0+\log\alpha(H)}{A}\right\}\\
 &\le \frac1B+\max\left\{\frac1t+\frac{\ceil{\log(4b)}}R+
              \frac{16}h+\frac{\log t}B,\
              \frac1k+\frac{2t}R+\frac{16t}h\right\}\\
 &\le \frac1k+o(1/k)=o(1).
\end{align*}
The total construction time is $2^{O(L_0)}\le 2^{O((\log n)^p)}$.
\end{proof}

\subsection{Restricted interlacing, fixed rank, and polynomial characterizations}
\label{sec:exact-rank}

The exact rank of $F$ may depend on the formula. We fix it by
two restricted interlacings~\cite{ms24,ghm26}. In the \emph{interlacing}
$I_Q(J)$, Alice holds an address $i\in Q$ and row $x$ of $J$.
Bob holds a tuple of columns $v=(v_q)_{q\in Q}$. The entry is
$J(x,v_i)$. A restriction keeps specified rows and columns.
For symmetric $J$ we interlace twice, transposing in between,
and require a common secondary address $j'$ in the outer tuple.
Then each address selects a symbol of the other player's word,
\[
 I_Q(I_Q(J)^{\mathsf T})\big((i,v),((j',w_t))_{t\in Q}\big)
 =J(v_{j'},w_i).
\]

\begin{lemma}[Fixing the rank by restricted interlacing]\label{lem:exact-rank-wrap}
Let $F$ be a $2^L\times 2^L$ Boolean matrix supplied with a partition
of its $1$-entries into at most $2^{S-1}$ disjoint rectangles. Suppose
$S\in\NN$, $2^{S-1}\ge 2L+6$, and $2S+22\le L$. Set
\[
 a=S+8,\qquad q_0=2^a,\qquad u_0=15q_0/16,\qquad
 r=2^{S+1}+4+5u_0(u_0-1).
\]
In deterministic time $\poly(2^L)$ one can construct the
$2^{L+2}\times 2^{L+2}$ adjacency matrix $G$ of a connected balanced
bipartite graph of diameter three with distinct neighborhoods. The
matrix is realized by two restricted interlacings and has the following
properties.
\begin{enumerate}
\item Over every field $\FF$,
$\rank_{\FF}G=\Pi_1(G)=C_1(G)=C_1^*(G)=r$.
The construction supplies a rank-$r$ factorization and a partition
into $r$ disjoint $1$-rectangles. Also $C_0^*(G)\ge C_0^*(F)$.
\item If $D(F)\le S$ under strict alternation with either player
starting, then $D(G)=1+\ceil{\log r}=2a+4$, both without restrictions
and under strict alternation with either player starting.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Embedding $F$.}
Write $F=U_0 V_0^{\mathsf T}$ using the side indicators of the
$k'\le2^{S-1}$ rectangles as columns. Pad both factors with zeros
to width $2^S$ and height
$l_0=2^{L+1}-2^S-\tfrac52u_0(u_0-1)-1$.
Since $2S+22\le L$, we have $2^L<l_0<2^{L+1}$.
Reserve a zero row in each. Give every other row a distinct
$(L+3)$-bit tag beginning with $11$. Use disjoint blocks of unused
columns for the two sets of tags, possible since $L+3\le2^{S-2}$.
The new factors $U,V$ satisfy
$UV^{\mathsf T}=\bigl(\begin{smallmatrix}F&0\\0&0\end{smallmatrix}\bigr)$.
Form the biadjacency matrix
\[
 A=\begin{pmatrix}UV^{\mathsf T}&U\\V^{\mathsf T}&I_{2^S}\end{pmatrix}
  =\begin{pmatrix}U\\I_{2^S}\end{pmatrix}
   \begin{pmatrix}V\\I_{2^S}\end{pmatrix}^{\!\mathsf T}.
\]
Call the identity vertices auxiliary. The factorization partitions
the ones into $2^S$ rectangles. Tags distinguish all nonreserved rows
from one another and from the auxiliary rows, and likewise for columns.
Each side has one isolated vertex.

\emph{The additional blocks.}
Let $P=I_5+E_{12}$, with $E_{12}$ supported at $(1,2)$.
Its rows partition the ones into five rectangles. Pad $P$ with
a zero row and column labeled $0$. To evaluate this table in four
alternating bits, Alice tells Bob whether the row is in $\{0,3,4\}$.
If so, Bob tests whether his column is $3$ and Alice tests row $3$
on yes or row $4$ on no. Otherwise Bob tests column $1$ and Alice
tests row $1$ on yes or row $5$ on no. This works since rows $1,2$
agree off column $1$. Bob announces the answer. Swapping $1,2$
on both sides transposes $P$, so either player can start.

Use the $u_0$ addresses of length $a$ whose first four bits are
not all zero. For each $i<j$ add a disjoint copy of $P$ with left
vertices $(i,j,x)$ and right vertices $(j,i,y)$ for $x,y\in[5]$.
Add a universal vertex to each part, adjacent to the entire opposite
part. Each part now has $2^{L+1}$ vertices.

Old neighborhoods within a part remain distinct by disjointness
and uniqueness of the isolated vertex. Every old vertex misses the
formerly isolated vertex opposite it. Across parts the neighborhoods
are disjoint and nonempty. The universal vertices give diameter at
most three, attained by any opposite nonneighbors.

\emph{Rank and covers.}
Cover the universal row and the rest of the universal column by two
rectangles. This gives a partition of the ones of the biadjacency
matrix into $2^S+2+5\binom{u_0}{2}$ rectangles. Take the universal
row and formerly isolated column first, then the identity block of
$A$ and all copies of $P$ in matching order, finally the formerly
isolated row and universal column. This gives a unit upper triangular
minor of that size over every field. No $1$-rectangle contains two
of its diagonal entries.

Permuting columns of $G$ puts the two orientations in disjoint
diagonal blocks. Ranks add and no $1$-rectangle meets both blocks.
Weighting both witness diagonals by one proves $C_1^*(G)\ge r$.
The partition matches this bound and supplies the factors.
Restricting any fractional zero cover to $F$ gives
$C_0^*(G)\ge C_0^*(F)$.

\emph{Realization by interlacing.}
Let $Q$ comprise the $u_0$ addresses above and $0^a$. For $J$
take the disjoint union of the graph of $A$ with its two universal
vertices, a single copy of the graph of $P$, a two-edge matching
and an isolated dummy symbol. On each side the matching has an
ordinary and a universal symbol. Match each universal symbol to
the opposite ordinary symbol.

Represent each vertex by its primary address and a $Q$-indexed word
with unspecified positions set to the dummy. Vertices of $A$ and the
two universal vertices use address $0^a$ and their own symbol at
$0^a$. Each universal vertex also puts its universal matching symbol
at every other position. Vertex $(i,j,x)$ uses address $i$, its
ordinary matching symbol at $0^a$ and its symbol $x$ of $P$ at $j$,
all on its own side. Thus two zero addresses read the enlarged graph
of $A$, a mixed pair uses the matching and nonzero addresses can read
$P$ only for reciprocal pairs. This gives exactly $G$, enumerable
in time $\poly(2^L)$.

\emph{Communication.}
Exchange the four-bit address prefixes in alternation. If both
are nonzero, finish exchanging the addresses. Equal addresses give
zero. Otherwise their order determines the orientation of $P$.
Use label $0$ whenever the other address differs from the local
secondary address. The padded protocol costs four further bits,
giving $2a+4$ in total.

If either prefix is $0000$, send three bits apiece for the side and
class (universal, ordinary in $A$, auxiliary in $A$, or outside).
Only opposite sides in $A$ remain unresolved. An auxiliary vertex
sends its $S$-bit index and receives the answer, with the left one
sending if both are auxiliary. Padding for alternation costs at most
$2S+2$ bits including the reply. With no auxiliary vertex, exchange
one bit each for membership in the original copy of $F$, then use
its protocol or the transposed protocol if both belong. This branch
costs at most $2S+16<2a+4$ bits.

Since $2^{2a+2}<r<2^{2a+3}$, Lemma~\ref{lem:basic-bounds} forces
$D(G)\ge 1+\ceil{\log r}=2a+4$. The protocols attain equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intro-growing} and Corollary~\ref{cor:intro-char}]
Choose rational $\eta'\in(\gamma,\delta)$ in the proof of
Theorem~\ref{thm:unrefined-growing} and set $S=\floor{L_0^{1-\eta'}}$.
Eventually the partition size is at most $2^{S-1}$ and the $\YES$
depth at most $S$. Since $\log L_0=o(S)$ and $S=o(L_0)$,
Lemma~\ref{lem:exact-rank-wrap} applies. Both $L=L_0+2$ and $r$
depend only on $n$. On satisfiable inputs
$D(G)=1+\ceil{\log r}=2S+20\le L^{1/2+\eta}$, while on unsatisfiable
inputs $\log C_0^*(G)\ge\log C_0^*(F)\ge(1-o(1))L$. This proves
Theorem~\ref{thm:intro-growing}, padding bounded lengths if necessary.

The same construction gives a deterministic $\poly(n)$-time version
at fixed rank for any fixed $0<\epsilon<1/2$, separating
$1+\ceil{\log r}\le\epsilon L$ from
$\log C_0^*(G)\ge(1-\epsilon)L$. For clarity, take a rational
$0<\zeta<\epsilon/8$ in Lemma~\ref{lem:ordered-blocks}. To make the length
uniform, take a graph power of its source graph \emph{before} forming the
ordered blocks. If the source names have $R\le C\log n$ bits, put
$R_*=\ceil{C'\log n}$ for $C'>4C/\zeta$. Use tuples of
$\floor{R_*/R}$ vertices, adjacent when some coordinate is adjacent,
and pad each tuple to $R_*$ bits with ignored bits. Product colors do
not increase the ratio of log color count to name length. Projecting
an independent set to each coordinate shows that the corresponding
ratio for independence increases by at most $R/R_*<\zeta/4$.

The bounds in the proof of Lemma~\ref{lem:ordered-blocks} now give, for
$l=b^2 R_*$, a partition of size at most $2^{\zeta l}$, $\YES$ depth at
most $\zeta l$, and $\NO$ independence number at most $2^{\zeta l}$.
The latter bounds the number of diagonal entries per $0$-rectangle.
Allowing twice the depth for strict alternation, take
$S=\ceil{2\zeta l}$ in Lemma~\ref{lem:exact-rank-wrap}. With $L=l+2$,
the bounds $2S+20\le\epsilon L$ and $(1-\zeta)l\ge(1-\epsilon)L$
hold for large $n$.

For Corollary~\ref{cor:intro-char}, suppose $0<c_1\le c_2$ with
$c_2/c_1<2$, and suppose
$K_1 D(M)^{c_1}\le\wt A(M)\le K_2 D(M)^{c_2}$ whenever $D(M)\ge D_0$,
for constants $K_1,K_2>0$ and $D_0\ge 1$. Choose a rational
$\eta\in(0,1/2)$ with $c_2(1/2+\eta)<c_1$, a rational
$c_*=q_1/q_2\in(c_2(1/2+\eta),c_1)$, and any rational $p>1/(2\eta)$.
Theorem~\ref{thm:intro-growing} gives $G$ in time $2^{O((\log n)^p)}$.
Since $1+\ceil{\log r}\to\infty$, the rank bound ensures $D(G)\ge D_0$
in both cases for large $n$. The reduction also supplies the optimal factorization
and partition, so the algorithm may use both. The two promises give
\[
 \begin{array}{ll}
 \YES & \wt A(G)\le K_2 L^{c_2(1/2+\eta)}<L^{c_*},\\[2pt]
 \NO  & \wt A(G)\ge K_1((1-o(1))L)^{c_1}>L^{c_*}.
 \end{array}
\]
Testing $\wt A(G)^{q_2}\le L^{q_1}$ in
$\poly(2^L)=2^{O((\log n)^p)}$ time decides $3$-SAT. This gives
$\NP\subseteq\QP$ for a deterministic algorithm and
$\NP\subseteq\BPQP$ for a bounded-error randomized algorithm.
\end{proof}

\section{What rank and two covers imply}\label{sec:barriers}

A short protocol gives small covers of both colors. We first show how
to recover covers of size $2^{O(s^2)}$ from the promise $D(M)\le s$ in
time $T^{O(s)}$. Together with a rank test, this gives a way to
distinguish some depth gaps without finding a short protocol. We then
prove the three parts of Proposition~\ref{thm:intro-barriers} and
describe the questions they leave open.

\subsection{Constructing covers of both colors}

Fix $b\in\{0,1\}$ and write $\bar b=1-b$. Let $m_{\bar b}(M)$ be the
largest order of an identity submatrix of $\indic{M=\bar b}$, allowing
permutations of the rows and columns. Set it to zero if color $\bar b$
is absent. The diagonal entries of such a submatrix conflict pairwise
in color $\bar b$, so
\[
 m_{\bar b}(M)\le\operatorname{Hall}_{\bar b}(M)
        \le C_{\bar b}^*(M)\le2^{D(M)}.
\]
The following argument of Lov\'asz bounds the number of distinct
rows using information about both colors.

\begin{lemma}[Distinct rows from the Hall ratio]\label{lem:lovasz-rows}
Suppose $M$ is nonconstant. Put $K=\operatorname{Hall}_b(M)$ and
$m_0=m_{\bar b}(M)$. Then $M$ has at most $1+K^{m_0}$ distinct rows
and at most $1+K^{m_0}$ distinct columns.
\end{lemma}

\begin{proof}
Keep one copy of each distinct row. For a row $x$ write
$S_x=\{y\mid M(x,y)=b\}$. If $S_x$ is nonempty, choose an
inclusion-minimal $J_x\subseteq S_x$ such that every row containing
$J_x$ in its $b$-support also contains $S_x$. For each $y\in J_x$,
minimality gives a row containing $J_x\setminus\{y\}$ in its
$b$-support but missing $y$. These rows and the columns of $J_x$
give an identity submatrix for $\bar b$. Thus $|J_x|\le m_0$.
List $J_x$ in any order and fill the remaining positions with elements
of $S_x$, allowing repetitions, to get
$(y_{x,1},\ldots,y_{x,m_0})$.

Start with the set $\mathcal R_0$ of rows of nonempty $b$-support.
In round $t$, consider the entries $(x,y_{x,t})$ for
$x\in\mathcal R_{t-1}$. By the definition of the Hall ratio, some
$b$-rectangle contains at least $|\mathcal R_{t-1}|/K$ of them.
Keep their rows as $\mathcal R_t$.

For any two surviving rows $x,x'\in\mathcal R_{m_0}$, the rectangle
in round $t$ contains $(x,y_{x',t})$ for every $t$. Therefore
$J_{x'}\subseteq S_x$, which implies $S_{x'}\subseteq S_x$.
Reversing the roles gives equality. Since the rows are distinct,
at most one survives, so $|\mathcal R_0|\le K^{m_0}$. There is at
most one additional row with empty $b$-support. Apply the same argument
to the transpose for the column bound.
\end{proof}

\begin{proposition}[A deterministic procedure for both covers]\label{prop:det-two-cover}
Let $s\ge1$ be an integer and $B(s)=8s^2+76s+123+\ceil{\log s}$.
Given an explicit $m\times n$ Boolean matrix $M$ with $m,n\ge2$, a
deterministic algorithm in time $T^{O(s)}$ either constructs covers of
the $0$-entries and the $1$-entries with at most $2^{B(s)}$ rectangles
each, or correctly reports that
$\max_b\operatorname{Hall}_b(M)>2^s$ and hence $D(M)>s$.
\end{proposition}

\begin{proof}
A constant table is immediate. Otherwise delete repeated rows and
columns, obtaining $M'$. Restriction cannot increase either Hall ratio.
For each color $b$, start with $W=(M')^{-1}(b)$ and repeatedly remove
the entries covered by a rectangle. We describe the checks made at
each step. If any check fails, or if entries remain after $2^{B(s)}$
rectangles, report that the Hall ratio bound fails.

For $|W|=1$ take $U=W$. For $|W|\ge2$ apply Lemma~\ref{lem:song} to the
conflict graph $G_W$ with $t=s$ and $h=s+4$. Stop the algorithm at its
stated time bound and check that it returns a nonempty $U\subseteq W$
with
\[
   |U|\ge2^{-(8s+59)(s+2)}|W|,\qquad
   \frac{2|E(G_W[U])|}{|U|^2}\le2^{-(s+4)}.
\]
Both checks must pass if $\operatorname{Hall}_b(M)\le2^s$.

Write $u=(x_u,y_u)$ and put
\[
   B_u=\{v\in U\mid M'(x_u,y_v)=\bar b\},\qquad
   I=\{u\in U\mid |B_u|\le4\cdot2^{-(s+4)}|U|\}.
\]
Every pair counted by $\sum_u|B_u|$ is an ordered conflict, so
$|I|\ge3|U|/4$. Put $B=\bigcup_{u\in I}B_u$ and take a minimal
subfamily indexed by $I'\subseteq I$ with the same union.
Each $u\in I'$ has a private element $v_u$ in its set $B_u$.
The rows $x_u$ and columns $y_{v_u}$ give an identity submatrix
for $\bar b$. In particular, if $\operatorname{Hall}_{\bar b}(M)\le2^s$,
then $|I'|\le2^s$ and
\[
                    |B|\le 2^s\,4\cdot2^{-(s+4)}|U|=|U|/4.
\]
Check this last bound. The rectangle
$\{x_u\mid u\in I\}\times\{y_v\mid v\in U\setminus B\}$ has color $b$
and contains the entries of $I\setminus B$. It covers at least
$|U|/2\ge2^{-J_s}|W|$ of the remaining entries, where
$J_s=1+(8s+59)(s+2)$.

Suppose both Hall ratios are at most $2^s$. All checks pass, and
Lemma~\ref{lem:lovasz-rows} bounds the number $T'$ of entries of $M'$
by $(1+2^{s2^s})^2$. Since the uncovered fraction decreases by a
factor at most $1-2^{-J_s}$ each time, at most
\[
       1+2^{J_s}\ln T'
           \le1+2^{J_s}\,4s2^s
           \le 2^{B(s)}
\]
rectangles suffice for each color. This also proves the correctness
of a failure report. Each successful step removes at least one entry,
so there are at most $T$ such steps, each costing $T^{O(s)}$ time.
Lift the two covers to $M$ by taking inverse images.
\end{proof}

\subsection{The extremal depth and a consequence for decision trees}

Recall that $D_{\max}(s)$ is the largest depth among Boolean matrices
of real rank at most $2^s$ with both cover numbers at most $2^{B(s)}$.
The bound below in particular shows that this maximum is finite.

\begin{proof}[Proof of Proposition~\ref{thm:intro-barriers}]
We first bound the extremal depth, then use it to test a reduction.

\paragraph{Part 1. Extremal depth and reductions.}
For the upper bound only the zero cover is needed. At a current
submatrix $M[X,Y]$ of rank $v\ge1$, restrict the cover rectangles
to this submatrix and omit empty ones. For each surviving zero rectangle
$U\times V$, restrict the row space to the coordinates in $V$. The
rows indexed by $U$ lie in the kernel, so rank-nullity gives
\[
                  \rank M[U,Y]+\rank M[X,V]\le v.
\]
Assign this rectangle to Alice if the first rank is at most
$\floor{v/2}$ and to Bob otherwise. Alice sends one bit saying whether
some rectangle assigned to her contains her row. If so she sends such
an index. Otherwise Bob sends an index assigned to him containing
his column, or a null symbol if none exists. In the null case the
input lies in no zero rectangle, so the output is one. An index
restricts the sending player's side to a strip of rank at most
$\floor{v/2}$. Rank zero gives an all-zero table. Each round costs
at most $1+\ceil{\log(2^{B(s)}+1)}$ bits, and $s+1$ rounds suffice.
Thus $D_{\max}(s)=O(s^3)$.

For the lower bound we need examples at every sufficiently large
scale. Pabbaraju~\cite[Corollary 4.1]{pab26} gives, for every large
integer $k$, a Boolean matrix $H$ of side $2^{3k^2}$ with
$\log\Pi_1(H)\le Ck$ and $\log C_0(H)\ge c k^2$ for constants
$C,c>0$. Choose a constant $\lambda>0$ with $C\lambda\le1$ and
$3\lambda^2\le8$, and put $k=\floor{\lambda s}$. Then
\[
 \rank H\le\Pi_1(H)\le2^s,\qquad
 C_b(H)\le2^{3k^2}\le2^{B(s)},\qquad
 D(H)\ge\log C_0(H)\ge c k^2 .
\]
The bound on each cover follows by using one rectangle per row.
This gives $D_{\max}(s)=\Omega(s^2)$. The examples of
Corollary~\ref{cor:pab-sharp} additionally attain maximum depth
on their sequence of side lengths.

Now suppose we have the reduction in part~(1). Accept constant or
one-dimensional tables immediately, since $s\ge1$. If
$s>\ceil{\log T}$, also accept by the index protocol. Otherwise
test $\rank M\le2^s$ by exact rational elimination and run
Proposition~\ref{prop:det-two-cover}. Accept if the rank test passes
and the algorithm produces both covers. All satisfiable inputs pass.
An accepted table in this last case meets the defining conditions
of $D_{\max}(s)$, so no unsatisfiable input passes. The test takes
$T^{O(s)}\le2^{O(\log^2 T)}$ time, which remains quasipolynomial in
the formula length. Thus $\NP\subseteq\QP$.

\paragraph{Part 2. Extracting rectangles of a specified color.}
Choose $\eta>0$ with $(1/2+\eta)(2-\epsilon)<1$ and choose
$p>1/(2\eta)$. Apply Theorem~\ref{thm:intro-growing} and put
$s=1+\ceil{\log r}\le L^{1/2+\eta}$. On satisfiable inputs $D(G)=s$.
On unsatisfiable inputs $\log C_0^*(G)\ge(1-o(1))L$.
As $c_1s^{2-\epsilon}=o(L)$, a sound procedure that always certified
the proposed upper bound when $D(G)\le s$ would distinguish these
cases for all sufficiently large lengths.

For the second task choose rational $0<\epsilon'<\epsilon$ with
$(1/2+\eta)(2-\epsilon')<1$ and integers $a_i\ge c_i$ for $i=1,2$.
These choices let the algorithm use integer thresholds. Take
$h=\ceil{a_1s^{1-\epsilon'}}$ and $j=\ceil{a_2s^{2-\epsilon'}}$.
Start with all zero entries as $W$. Apply Lemma~\ref{lem:song} with
$t=s$ and this $h$, using $U=W$ for a singleton. Check that the
density is at most $2^{-h}$ and that
$|U|\ge2^{-(8h+27)(s+2)}|W|$. Run the proposed algorithm and verify
that it returns a zero rectangle covering at least $2^{-j}|U|$
entries of $W$. Stop each subroutine at its time bound and reject
if any check fails. Otherwise remove the covered entries and repeat.

On a satisfiable input all checks pass. On any accepted input we
obtain a cover of size at most
\[
       1+2^{(8h+27)(s+2)+j}\ln T .
\]
Its logarithm is $O(s^{2-\epsilon'}+\log\log T)=o(L)$, ruling out
acceptance on unsatisfiable inputs of sufficiently large length. There
are at most $T$ iterations. As $\log T=O((\log n)^p)$, either proposed
algorithm would put $\NP$ in $\QP$.

\paragraph{Part 3. Lifting decision trees.}
Take a Boolean function $f$ on $n\ge2$ variables, of degree at most
$d$, with $C_b(f)\le B_b$. Constant functions and $n=1$ are immediate.
Put $m=n^{20}$ and let $g:[m]\times\{0,1\}^m\to\{0,1\}$ be the indexing
function $g(u,v)=v_u$. Apply $f$ to $n$ independent copies of $g$ to
obtain the $m^n\times2^{mn}$ communication matrix $M=f\circ g^n$.

In the multilinear representation of $f$, substitute
$z_i=\sum_{j=1}^m\indic{u_i=j}v^{(i)}_j$. A monomial on $t$ variables
expands into at most $m^t$ terms, each a row function times a column
function. Hence
\[
                     \rank M\le\sum_{t=0}^d\binom nt m^t\le(nm+1)^d.
\]
For a certificate fixing $z_i=a_i$ on $I\subseteq[n]$ with
$|I|\le B_b$, and for $j\in[m]^I$, form the rectangle
\[
  \{u\mid u_i=j_i\ (i\in I)\}
       \times \{v\mid v^{(i)}_{j_i}=a_i\ (i\in I)\}.
\]
If the certificate forces $b$, the rectangle has color $b$.
Taking every such certificate and choice of $j$ covers all $b$-entries
by at most $(2nm+1)^{B_b}$ rectangles.

The simulation theorem of G\"o\"os, Pitassi, and Watson
\cite[Theorem 1.3 and Section 3]{gpw18} gives
$D(M)=\Theta(\DT(f)\log n)$ for this choice of $m$.
Under $B_0,B_1=O(d^2)$ we have $\log\rank M=O(d\log n)$ and
$\log C_b(M)=O(d^2\log n)$. Substitute in the assumed inequality
and divide by $\log n$ to obtain
\[
       \DT(f)=O\big(d^\beta(\log n)^{\beta-2}+d^2\log n\big)
              =O(d^\beta\log^{\beta-1}d),
\]
using $\beta\ge2$ and $n\le\poly(d)$ in the last step.
\end{proof}

\subsection{What remains open}\label{sec:closing-perspective}

The algorithm and the hardness result leave a gap of one in the
exponent. The two questions at its ends are different.

\paragraph{Can a reduction rule out exponent two?}
A quadratic Log-Rank upper bound would give a quadratic numerical
estimate immediately. A reduction that rules out such an estimate
under $\NP\not\subseteq\QP$ would therefore also rule out this version
of Log-Rank under that assumption. Part~(1) of
Proposition~\ref{thm:intro-barriers} gives a more specific test for
a proposed reduction. If on every unsatisfiable instance the depth
exceeds both $D_{\max}(s)$ and $s+1$, the rank and cover procedure
already decides the gap in quasipolynomial time. Thus, for example,
a gap of order $s^{2+\delta}$ with $s\to\infty$ on unsatisfiable
inputs would, under $\NP\not\subseteq\QP$, require matrices of rank
at most $2^s$ with depth $\Omega(s^{2+\delta})$ for arbitrarily large
$s$. Such matrices would give a superquadratic separation from log
rank. At the other extreme, if the depth on unsatisfiable inputs
grows faster than $(s+1)^3$, the protocol algorithm alone distinguishes
the cases for all large inputs. These statements concern reductions
that explicitly write the table and supply $s$.

\paragraph{Can one construct a protocol with exponent below three?}
The rank-sensitive algorithm in Proposition~\ref{prop:rand-refined}
gives depth $O(s^{3-\delta})$ when $D(M)\le s$ and
$\log\rank M\le s^{1-\delta/2}$. Its running time is polynomial in
$T$ when $s^2\log\rank M=O(\log T)$. This leaves open the case
where log rank is proportional to $s$. Such tables already occur in
Theorem~\ref{thm:intro-growing}. On satisfiable inputs the depth
$s=1+\ceil{\log r}$ gives $s-2<\log r\le s-1$.

Here are three reasons the estimates above do not immediately yield
a smaller exponent.
\begin{itemize}
\item \emph{Factorization norms.} For the sign matrix
$S=\mathbf1\mathbf1^{\mathsf T}-2M$, let $\gamma_2(S)$ be the infimum
of $\max_x\|a_x\|_2\max_y\|b_y\|_2$ over real factorizations
$S_{xy}=\langle a_x,b_y\rangle$. The bound
$\gamma_2(S)\le\sqrt{\rank S}$ of Linial, Mendelson, Schechtman and
Shraibman~\cite[Lemma 4.2]{lmss07} and $\rank S\le\rank M+1$
already give $\gamma_2(S)\le\sqrt{2^s+1}$ throughout the class in
\eqref{eq:intro-dmax}. Thus a bound of order $2^{s/2}$ on this norm
alone conveys little beyond the rank restriction. This observation
leaves open the use of finer norm or discrepancy estimates.

\item \emph{Stopping the search early.} A small fraction of conflicts
does not yet give a monochromatic rectangle. For a factorization of
width $r_1$, Lemma~\ref{lem:sparse-clean} requires conflict mass of
order $1/r_1$. At width exponential in $s$, stopping at conflict
density $2^{-h}$ with $h=o(s)$ need not reach that scale.
Proposition~\ref{thm:intro-barriers}(2) limits a general procedure
for extracting an all-zero rectangle. It still allows a procedure
that can choose either color.

\item \emph{Recovering a split of the protocol.} Suppose $s\ge2$,
$D(M)=s$ and $\rank M=2^{s-1}$. If Alice speaks first, the two row
spans at the children sum to the full row space. Each has dimension
at most $2^{s-2}$, so the sum is direct. The analogous statement holds
for columns if Bob speaks first.

Even equality in $D(M)=1+\ceil{\log\rank M}$ does not force this
property for every optimal split. Let $k=2^{s-2}$ with $s\ge3$, and
take $3k/2$ columns. In the first group of rows use the first $k$
coordinate vectors. In the second use $e_{k+i}$ and $e_i+e_{k+i}$
for $1\le i\le k/2$. The two spans have dimension $k$ each and
intersection of dimension $k/2$. The rank is $3k/2$. Sending the group
bit, the row index within the group and the answer takes exactly $s$
bits, which is optimal by the rank bound.

Looking deeper in a protocol also gives useful rectangles. After
padding the tree, some node at depth $j$ has mass at least $2^{-j}$
under any product distribution, and its rectangle has rank at most
$2^{s-j}$. Each side has mass at least $2^{-j}$. But the rank bound
is on the product of the two sides. We need a rank decrease after
restricting just one side to apply the proposal procedure of
Lemma~\ref{lem:rank-halving}. Selecting a rectangle that contains
both inputs can itself require communication, since each player
knows only which proposals contain their own label.
\end{itemize}

One concrete question is whether, given $D(M)\le s$ and a product
distribution as in Lemma~\ref{lem:two-sided-search}, we can find a
monochromatic rectangle of \emph{either} color with mass at least
$2^{-O(s^{2-\delta})}$ on each side, for a fixed $0<\delta<1$.
A deterministic search taking $\poly(T)\,2^{O(s^{3-\delta})}$ time
would suffice. Indeed, the rank-reduction argument would then spend
$O(s^{2-\delta})$ bits per stage for $O(s)$ stages. Try increasing
thresholds, checking the returned rectangles and imposing the time
bound on each call. Once $s^{3-\delta}$ reaches order $\log T$, the
index protocol suffices. Before that point the total running time
is polynomial in $T$. This would give protocols of depth
$O(D(M)^{3-\delta})$ without requiring the universal inequality in
Proposition~\ref{thm:intro-barriers}(3).

\clearpage
\begingroup
\small
\raggedright
\phantomsection

\endgroup

\end{document}